\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{geometry}
\usepackage{booktabs}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[labelsep=period]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,
  citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\cA}{\mathcal A}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\cS}{\mathcal S}
\newcommand{\cB}{\mathcal B}
\newcommand{\dd}{\mathop{}\!\mathrm{d}}
\newcommand{\e}{\mathrm e}
\newcommand{\wt}{\widetilde}
\newcommand{\ol}{\overline}
\DeclareMathOperator{\supp}{supp}
\newcommand{\cF}{\mathcal F}
\newcommand{\cR}{\mathcal R}
\newcommand{\cD}{\mathcal D}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cX}{\mathcal X}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}
\newcommand{\cE}{\mathcal E}
\newcommand{\cL}{\mathcal L}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\cu}{\mathcal U}
\allowdisplaybreaks[2]
\title{Primes in arithmetic progressions\\
with well-factorable weights and large residues}
\author{Xiangjun Dai\thanks{School of Mathematical Sciences and LPMC,
Nankai University, Tianjin 300071, China.\\
E-mail: \href{mailto:2120230022@mail.nankai.edu.cn}{\texttt{2120230022@mail.nankai.edu.cn}}.}
\and Huixi Li\thanks{School of Mathematical Sciences and LPMC,
Nankai University, Tianjin 300071, China.\\
E-mail: \href{mailto:lihuixi@nankai.edu.cn}{\texttt{lihuixi@nankai.edu.cn}}.}}
\date{}
\hypersetup{pdftitle={Primes in arithmetic progressions with well-factorable weights and large residues},
  pdfauthor={Xiangjun Dai and Huixi Li},pdfsubject={Analytic number theory},
  pdfkeywords={Primes in arithmetic progressions, well-factorable weights, Kloosterman sums, spectral large sieve}}
\begin{document}
\maketitle
\begin{abstract}
We study the distribution of primes in arithmetic progressions
with large residues. For well-factorable weights we raise the
exponent of distribution of Bombieri, Friedlander and Iwaniec
from $4/7$ to $39/67$. We obtain $24/41$ for the full lower linear sieve
weights and $3/5$ for the upper linear sieve. For triply well-factorable
weights we improve Lichtman's unconditional exponent of $153/256$
to $5/8$. The exponents $3/5$ and $5/8$ agree with those obtained
by Pascadi for fixed residues.
We prove a new spectral large sieve inequality for products
of two sums of Hecke eigenvalues and use it to estimate mixed
moments at~two~cusps.
\end{abstract}

{\small
\noindent\textbf{2020 Mathematics Subject Classification.}
Primary 11N13. Secondary 11F30, 11F72, 11N36.\par
\noindent\textbf{Keywords.} Primes in arithmetic progressions,
well-factorable weights, linear sieve, Kloosterman sums, spectral large sieve.\par}

\section{Introduction}

For a nonzero integer $a$ and $(k,a)=1$ put
\begin{equation*}
 \Delta_a(n;k)=\ind_{n\equiv a\bmod k}
         -\frac{\ind_{(n,k)=1}}{\varphi(k)},\qquad
 E(y;k,a)=\sum_{p\le y}\Delta_a(p;k),
\end{equation*}
where $p$ runs over primes. How far beyond $\sqrt x$ can
one average $E(x;k,a)$ if the weight on $k$ admits a
factorization into two sequences of any prescribed lengths?
In 1986 Bombieri, Friedlander and Iwaniec~\cite[Theorem~10]{bfi}
obtained the exponent $4/7$ for fixed $a$. Their
corrections~\cite{bficorr} leave the statements unchanged.
The formulation for primes follows from that for $\psi$ by
removing prime powers and partial summation, with a small
loss in the exponent. We obtain
$39/67=4/7+5/469$ and allow $|a|$ to be as large as
$x^{1+\kappa}$. In particular $|a|$ may be a prime of size $x$.

The first two rows of Table~\ref{tab:levels} concern the absolute
value of a weighted sum. In the third row we estimate
$\sum_b|\sum_s\lambda_b(s)E(y_b;bs,a)|$, even when $b$ is the
longer factor.

\begin{table}[!htb]
\centering
\caption{Exponents of distribution for primes}\label{tab:levels}
\smallskip
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llcc@{}}
\toprule
Weight or sum & Earlier bound for fixed $a$ & Here & Theorem\\
\midrule
Well-factorable & BFI~\cite{bfi}, $4/7$ & $39/67$ & \ref{thm:main}\\
Triply well-factorable & Pascadi~\cite{pascadi}, $5/8$ & $5/8$ & \ref{thm:main}\\
$\sum_b|\sum_s\cdots|$ & See Section~\ref{sec:comparison} & $5/8$ & \ref{thm:many}\\
Upper linear sieve & Pascadi~\cite{pascadi}, $3/5$ for Iwaniec's weights & $3/5$ & \ref{thm:sieve}\\
Lower linear sieve & BFI~\cite{bfi}, $4/7$ for Iwaniec's weights & $24/41$ & \ref{thm:sieve}\\
\bottomrule
\end{tabular*}
\par\smallskip
\begin{minipage}{\linewidth}\footnotesize
All exponents allow a loss of $\eps$. BFI denotes Bombieri, Friedlander
and Iwaniec. For triply well-factorable weights and large residues,
Lichtman~\cite[Theorem~1.7 and footnote~4]{lichtman} obtained
$153/256$ unconditionally and $5/8$ under Selberg's eigenvalue
conjecture and the Ramanujan--Petersson conjecture at the finite
places. Our estimates allow
\eqref{eq:res}. The third row is subject to the support and rank
conditions of Theorem~\ref{thm:many}.
\end{minipage}
\end{table}

The starting point is the theorem of Bombieri~\cite{bombieri}
and Vinogradov~\cite{vinogradov,vinogradovcorr} of 1965.
For any $A>0$ and some $C=C(A)$ it gives
\begin{equation*}
 \sum_{k\le x^{1/2}(\log x)^{-C}}\max_{(a,k)=1}|E(x;k,a)|
                         \ll_A x(\log x)^{-A}.
\end{equation*}
Replacing the principal average by $\pi(x)/\varphi(k)$
costs at most $\omega(k)/\varphi(k)$ per modulus. The total
cost with any fixed divisor power as weight is bounded by
a power of $\log x$.

For fixed $a$, Fouvry and Iwaniec~\cite{fi80} obtained an
estimate beyond $1/2$ for integers without small prime factors.
For primes, Fouvry and Iwaniec~\cite[(1.1)]{fi83} obtained
$9/17$ with well-factorable weights of finite order. Fouvry~\cite[Theorem~5]{fouvry84}
raised this to $17/32$, uniformly for $1\le |a|\le(\log x)^A$
with $A$ fixed. These factorizations arose in
Iwaniec's linear sieve~\cite{iwa80}. Maynard~\cite[Definition~2]{maynard}
subsequently considered factorizations into three sequences.

\subsection{Well-factorable weights}

Let $\tau$ be the divisor function. For $j=2,3$, $D\ge1$
and $B\ge0$, denote by $\cL_j(D,B)$ the complex sequences
$\lambda$ on the positive integers with $|\lambda(d)|\le\tau(d)^B$
and the following property. For every choice of real numbers
$D_i\ge1$ with $D_1\cdots D_j=D$ there are complex sequences
$\lambda_i$ such that
\begin{equation}\label{eq:factor}
  \lambda=\lambda_1*\cdots*\lambda_j,\qquad
               \supp\lambda_i\subset[1,D_i].
\end{equation}
Here $*$ denotes Dirichlet convolution. Taking $D_1=D$
shows that $\lambda$ is supported on $k\le D$. If we also
require $|\lambda_i(n)|\le1$, we have the usual well-factorable
and triply well-factorable weights, respectively, in the
convention of Maynard~\cite{maynard}. We bound the coefficients
of the convolution itself. We impose no bound on the coefficients
of the individual factors.

We describe the variation allowed in the residue. For $x\ge3$
let
\begin{equation*}
 z_*=x^{1/\max(1,\log\log x)},\qquad
 k_*=\prod_{p\le z_*}p^{v_p(k)} .
\end{equation*}
Fix $\sigma>0$. We may also use a short list of prime factors
of $k$. At each step prescribe an ordered subset of the primes
up to $x^\sigma$ and take the first one dividing the remaining
part of $k$, removing one copy of it. Stop if there is no such
prime or as soon as the product taken exceeds $x^\sigma$.
The ordered subset may depend on $k_*$ and the primes already
taken. The rule is fixed for all moduli.

Let $h(k)$ be the product of the primes taken, including the
one that first takes the product above $x^\sigma$, if any.
Thus $h(k)\le x^{2\sigma}$, with the empty product equal to one.
Set
\begin{equation}\label{eq:res}
             a(k)=a_{k_*,h(k)},\qquad 1\le |a_{d,h}|\le x^{1+\kappa}.
\end{equation}
The integers $a_{d,h}$ may be chosen independently. Given
$k_*$ we recover the list by applying the same choices to
the prime factors of $h(k)$. For example, we may take the
smallest prime divisor of $k$ up to $x^\sigma$, then the
largest remaining one in that range, and stop by prescribing
the empty set. Taking a fixed order and ignoring the first excess recovers
the initial segment of product at most $x^\sigma$.
A common residue is also allowed.

\begin{theorem}\label{thm:main}
For each $\eps>0$ there are $\kappa,\sigma>0$ with the following
property. Let $A>0$, $B\ge0$, $j=2,3$ and
$\lambda\in\cL_j(D,B)$. If $1\le D\le x^{\vartheta_j-\eps}$,
where
\begin{equation*}
        \vartheta_2=\frac{39}{67},\qquad
        \vartheta_3=\frac58 ,
\end{equation*}
then uniformly in the rule and in \eqref{eq:res} we have
\begin{equation}\label{eq:main}
 \sup_{0\le y\le x}
 \left|\sum_{(k,a(k))=1}\lambda(k)E(y;k,a(k))\right|
                       \ll_{\eps,A,B}x(\log x)^{-A}.
\end{equation}
\end{theorem}

We make no claim of effectivity for the implied constants in
the main theorems. For $j=2$, Section~\ref{sec:refinements} gives
larger exponents under additional hypotheses on the factors.

\subsection{An absolute value before summing over the longer factor}

The three-factor case follows from an estimate for moduli $bs$,
where $b\le x^u$ and $s\le x^v$. To describe the condition on $b$, put
\begin{equation*}
 \cA_2(D)=\{b\in\N\mid\text{for every }1\le Q\le D
       \text{ there are }q\le Q,\ r\le D/Q\text{ with }b=qr\}.
\end{equation*}
Here $q,r$ are positive integers. This condition is imposed on
each $b$ separately. A weight on these integers need not admit
a common convolution decomposition.
If $b=p_1\cdots p_r$ with $p_1\ge\cdots\ge p_r$ prime, then
$b\in\cA_2(D)$ precisely when $p_1\cdots p_{i-1}p_i^2\le D$
for every $i$, by Lemma~\ref{lem:atoms}. Compare
Lichtman~\cite[(6.1)]{lichtman} with strict inequalities.

\begin{theorem}\label{thm:many}
Let $0<u<1/2$ and $v>0$ satisfy any one of the following
conditions. The examples use $0<\eps<1/24$.
\begin{equation*}
\begin{array}{@{}ll@{\qquad}lc@{}}
\toprule
 & \text{Conditions} & \text{Example }(u,v) & u+v\\
\midrule
{\rm (i)} & u+4v<1 & (1/2-\eps,1/8) & 5/8-\eps\\
{\rm (ii)}& v<4/15,\quad 2u+v<1,\quad u+5v/2<1 & (3/8-\eps,1/4) & 5/8-\eps\\
{\rm (iii)}& v<1/3,\quad 2u+v<5/6 & (5/18-\eps,5/18-\eps) & 5/9-2\eps\\
\bottomrule
\end{array}
\end{equation*}
There are $c,\kappa,\sigma>0$, depending only on $u,v$, with the
following property. Let $A>0$, $B\ge0$ and let $\cV$ be a
complex vector space of sequences on $s\le x^v$ of dimension
at most $x^c$. Put
\begin{equation*}
 \cV_B=\{\lambda\in\cV\mid |\lambda(s)|\le\tau(s)^B
                                     \text{ for all }s\le x^v\}.
\end{equation*}
Uniformly in the rule and in \eqref{eq:res} we have
\begin{equation*}
 \sum_{b\in\cA_2(x^u)}\tau(b)^B
 \max_{\lambda\in\cV_B}\sup_{\substack{0\le y\le x\\0\le z\le x^v}}
 \left|\sum_{\substack{s\le z\\(bs,a(bs))=1}}
       \lambda(s)E(y;bs,a(bs))\right|
               \ll_{u,v,A,B} x(\log x)^{-A}.
\end{equation*}
The same estimate holds with the two sums interchanged.
In this order the outer weight is $\tau(s)^B$ and the space of
sequences and the cutoff $z\le x^u$ refer to $b\in\cA_2(x^u)$.

In {\rm (ii)}, if $1/3<u<2/5$ and $v<1/4$, we may enlarge the
set of $b$ in either order to
\begin{equation}\label{eq:larger}
 \big\{b_0 b_1\mid b_0\le x^\omega,\quad
                       b_1\in\cA_2(x^u/b_0)\big\},
             \qquad 0\le\omega<1/5 .
\end{equation}
Each $b$ is counted once. Here $c,\kappa,\sigma$ and the implied
constant may also depend on $\omega$.
\end{theorem}

In each row we may choose the bound on the primes, the cutoff
on the inner factor and the inner sequence separately. The common
space condition bounds the rank of the matrix of inner weights
by $x^c$ before we apply the cutoffs.
For instance one may choose from a list of at most $x^c$ sequences.
The proof in Sections~\ref{sec:outerproof} and~\ref{sec:counts}
takes the absolute value inside one sum only.

In the example in (ii), a prime $s>x^{5/24}$ already puts $bs$
outside the support of every member of $\cL_3(x^{5/8},B)$,
by taking three equal bounds in \eqref{eq:factor}.
There is also extra freedom in the longer factor.
Take $u=3/8-\eps/2$, $v=1/4-\eps/2$ with $0<\eps<0.01$.
If $p$ is a prime of size $x^{0.19}$ and $d\asymp x^{0.09}$,
then $b=pd$ satisfies \eqref{eq:larger} for $\omega=0.195$,
since $pd^2\le x^u$. Yet $p^2>x^u$ excludes $b$ from
$\cA_2(x^u)$. With $s\asymp x^v$, the modulus has size
$x^{0.53-\eps/2}$.

Figure~\ref{fig:splits} shows the largest total exponent
approached for each $u$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=34cm,y=36cm,font=\small]
 \definecolor{inkcurve}{RGB}{24,72,104}
 \definecolor{jadecurve}{RGB}{12,109,91}
 \definecolor{peakcurve}{RGB}{160,69,29}
 \coordinate (A) at ({1/6},0.5);
 \coordinate (B) at ({1/4},{7/12});
 \coordinate (C) at ({17/60},{11/20});
 \coordinate (D) at ({1/3},{3/5});
 \coordinate (E) at ({3/8},{5/8});
 \coordinate (F) at ({3/7},{4/7});
 \coordinate (G) at (0.5,{5/8});
 \path[fill=inkcurve!6] (A)--(B)--(C)--(D)--(E)--(F)--(G)--(0.5,0.5)--cycle;
 \foreach \y/\lab in {0.5/{1/2},0.55/{11/20},0.583333/{7/12},0.625/{5/8}}{
     \draw[black!28,densely dotted] (0.15,\y)--(0.5,\y);
     \node[left=3pt] at (0.15,\y) {$\lab$};
 }
 \draw[->] (0.15,0.5)--(0.527,0.5) node[right] {$u$};
 \draw[->] (0.15,0.5)--(0.15,0.648) node[above] {$u+v$};
 \foreach \x/\lab in {0.166667/{1/6},0.25/{1/4},0.283333/{17/60},0.333333/{1/3},0.375/{3/8},0.428571/{3/7},0.5/{1/2}}{
     \draw (\x,0.5)--++(0,-0.002) node[below=1pt] {$\lab$};
 }
 \foreach \pt/\x in {B/0.25,C/0.283333,D/0.333333,E/0.375,F/0.428571,G/0.5}
   \draw[black!40,densely dotted] (\pt)--(\x,0.5);
 \draw[inkcurve,very thick,line join=round] (A)--(B)--(C);
 \draw[jadecurve,very thick,line join=round] (C)--(D)--(E)--(F);
 \draw[inkcurve,very thick] (F)--(G);
 \foreach \pt in {A,B,C,D,F}
    \draw[inkcurve,fill=white] (\pt) circle[radius=1.55pt];
 \foreach \pt in {E,G}
    \draw[peakcurve,very thick,fill=white] (\pt) circle[radius=2.2pt];
 \node[above=4pt,peakcurve] at (E) {$(3/8,1/4)$};
 \node[above=4pt,peakcurve] at (G) {$(1/2,1/8)$};
 \node[inkcurve] at (0.236,0.539) {(iii)};
 \node[jadecurve] at (0.362,0.562) {(ii)};
 \node[inkcurve] at (0.471,0.559) {(i)};
\end{tikzpicture}
\caption{For $1/6<u<1/2$ the height is the supremum of $u+v$
in Theorem~\ref{thm:many}. Both endpoints are limiting values.
The labels give the limiting pairs $(u,v)$ at the two peaks.}
\label{fig:splits}
\end{figure}

\subsection{Linear sieve weights}

Write $k=p_1\cdots p_r$ with $p_1\ge\cdots\ge p_r$ prime,
$K_j=p_1\cdots p_j$ and $K_0=1$. Following
Pascadi~\cite[Definition~5.1]{pascadi}, impose
\begin{equation*}
                       K_{j-1}p_j^3\le D
\end{equation*}
at odd $j$ for $\cD^+(D)$ and at even $j$ for $\cD^-(D)$.
For the lower sign require also $p_1^2\le D$ if $r>0$.
Both sets contain one. Put
$\lambda_D^\pm(k)=\mu(k)\ind_{k\in\cD^\pm(D)}$.
We also consider the variants of Iwaniec~\cite{iwa80}
in the form given by Pascadi~\cite[Definition~5.1]{pascadi}.
We recall the precise summands in Section~\ref{sec:sievereduction}.

\begin{theorem}\label{thm:sieve}
Let $\eps>0$. For some $\kappa,\sigma>0$ depending only on
$\eps$, for every $A>0$ and $1\le D\le x^{\vartheta_\pm-\eps}$,
where
\begin{equation*}
           \vartheta_+=\frac35,\qquad \vartheta_-=\frac{24}{41},
\end{equation*}
we have uniformly in the rule and in \eqref{eq:res}
\begin{equation*}
 \sup_{0\le y\le x}\left|\sum_{(k,a(k))=1}
        \lambda_D^\pm(k) E(y;k,a(k))\right|\ll_{A,\eps} x(\log x)^{-A}.
\end{equation*}
The estimate holds also for Iwaniec's variants, with constants
depending on their fixed auxiliary parameters. In either case
one may multiply the weight by $\prod_{j\le r}\zeta_{p_j}$
with $|\zeta_p|\le1$.
\end{theorem}

For $0<\eps<1/100$, if we sum only over moduli with
$x^{1/8-\eps/4}\le p_2\le x^{1/8}$, both signs admit $5/8-\eps$
by Corollary~\ref{cor:window}. This estimates a restricted sum.
The sieve inequalities for the full weights need not survive
the restriction.

\subsection{Larger exponents for some well-factorable weights}\label{sec:refinements}

For a nonzero $\lambda$ we shall also use the following
lengths. Associate to $\lambda$ the polynomial
$\sum_k\lambda(k)\prod_{p\mid k}Z_p^{v_p(k)}$ over $\C$.
For each nonconstant irreducible factor take the largest
integer indexing a monomial with nonzero coefficient.
Write $H_1\ge H_2\ge\cdots$ for these integers, with
multiplicity, appending ones as necessary. These are the
support endpoints of the irreducible factors under convolution.
Put $S=\prod_i H_i$. For nonzero $\lambda$ this is the largest
index in its support, by Section~\ref{sec:factors}. For the zero
sequence put $H_i=S=1$. In either case $S\le D$.

\medskip
\noindent\textit{Refinements of Theorem~\ref{thm:main}.}
Let $j=2$ and retain the notation and uniformity of that theorem.
We may take $D\le x^{24/41-\eps}$ if
\begin{equation}\label{eq:supports}
             H_1^3H_2\le x^{1-\eps}
              \qquad\text{or}\qquad D^8H_2^9\le x^{6-\eps}.
\end{equation}
Put
\begin{equation*}
 Y(S)=x^{-\eps}\max\left\{x^{1/7},\frac x{S^{3/2}},
                          \left(\frac{x^6}{D^7 S}\right)^{1/9}\right\}.
\end{equation*}
We may take $D\le x^{3/5-\eps}$ if
\begin{equation}\label{eq:upperatoms}
 H_3\le Y(S),\qquad
       \big(H_1^3H_2\le x^{1-\eps}\quad\text{or}\quad H_2\le Y(S)\big).
\end{equation}
Finally, for $D\le x^{5/8-\eps}$ it suffices that
$H_1\le x^{1/4}$ and that for each $i\ge2$ we have
\begin{equation}\label{eq:cubic}
   H_i^2\prod_{2\le l<i}H_l\le x^{3/8-\eps/2}
       \qquad\text{or}\qquad H_i^3\prod_{1\le l<i} H_l\le D .
\end{equation}

For $24/41$ it suffices that $H_2\le D^{1/4}$
or $H_1\le D^{29/60}$. Indeed $8+9/4=41/4$, and
Lemma~\ref{lem:atoms} gives $H_1H_2^2\le D$, so in the
second case $H_1^3H_2\le(H_1^5D)^{1/2}\le D^{41/24}$.
The single bound $H_2\le Y(S)$ suffices in \eqref{eq:upperatoms}.
In particular $H_2\le x^{1/7-\eps}$ gives $3/5$.
For $3/5$ one can also take $H_3\le x^{1/7-\eps}$ and
$H_1\le x^{7/25}$, since $H_1^3H_2\le(H_1^5D)^{1/2}
\le x^{1-\eps/2}$. Here and below we may decrease $\eps$.
An example in Section~\ref{sec:uppersieve} shows the gain from keeping $S$.

\medskip
\noindent\textit{One factorization.}
For any $u,v$ in {\rm (i)--(iii)} of Theorem~\ref{thm:many}, the estimate
\eqref{eq:main} holds, with constants depending on $u,v,A,B$,
whenever $|\lambda(k)|\le\tau(k)^B$ and
\begin{equation}\label{eq:onefactor}
 \lambda=\alpha*\beta,\qquad
 \supp\alpha\subset\cA_2(x^u),\qquad \supp\beta\subset[1,x^v].
\end{equation}
Here $\kappa,\sigma$ may be decreased in terms of $u,v$.
We need just one such factorization, with no bound on the
coefficients of either factor. We prove this in
Section~\ref{sec:onefactor}.

\subsection{Comparison with earlier results}\label{sec:comparison}

\noindent\textit{Absolute errors over all moduli.}
For fixed nonzero $a$, Pouly~\cite{poulyfixed} considered the
sum of absolute errors over all moduli coprime to $a$ beyond
the square root. Runbo Li~\cite[Lemma~4.3]{runbofixed} corrected
a multiplicity count in the amplification. Pouly~\cite[p.~8]{poulyfixed}
included a variant of the correction in the second version and
retained it in the third. He subsequently reported the exponent
$1/2+10^{-17}$ in \cite[Theorem~1.2]{poulylinear}.
Following Zhou~\cite[Theorem~1.1]{zhou}, Pouly~\cite[Theorem~1.1]{poulycubic}
states a bound at level $1/2+\eta$ for $0<\eta<1/96000$,
with the maximum over the endpoint inside the sum.
At the same level Pouly~\cite[(1.1) and Theorem~1.1]{poulyheight}
allows the interval and the reduced residue class $r\bmod q$ to
vary with $q$. He requires $br\equiv a\pmod{q/d}$ for some
$d\mid q$ and integers $a,b$ with $(ab,q/d)=1$ and
$1\le d,|a|,b\le x^\delta$, where $\delta=\delta(\eta)>0$.
In Theorem~\ref{thm:main} the absolute value is outside the
weighted sum, and the residue may vary according to \eqref{eq:res}.

\medskip
\noindent\textit{Three factors and large residues.}
Maynard~\cite[Theorem~1.1]{maynard} obtained $3/5$ for
triply well-factorable weights. In 2023 Lichtman~\cite[Theorem~1.7,
(1.5)--(1.7) and footnote~4]{lichtman} obtained $66/107$ for
$1\le |a|<x^\eps$ and $153/256$ for $1\le |a|<x^{1+\eps}$.
To obtain $5/8$, Lichtman needs Selberg's eigenvalue
conjecture~\cite{selberg} in both ranges and, in the second,
the Ramanujan--Petersson conjecture at the finite places.
See his Lemma~9.6 and its proof, following
Assing, Blomer and Junxian Li~\cite[Section~3]{abl}.
For the dependence on the exceptional spectrum see
Drappeau~\cite{drappeau}, Drappeau, Pratt and
Radziwi\l\l~\cite[Proposition~6]{dpr} and the discussion after
Lichtman~\cite[Theorem~1.8]{lichtman}.

In 2025 Pascadi~\cite[Theorem~1.3(i) and p.~4]{pascadi} proved
$5/8$ unconditionally for fixed $a$. He suggested the same
exponent for well-factorable $a$ up to $x^{1+\eps}$. Theorem~\ref{thm:main} gives $5/8$ unconditionally for
$1\le |a|\le x^{1+\kappa}$ with $\kappa=\kappa(\eps)>0$,
without a factorization hypothesis on $a$.

\medskip
\noindent\textit{Prescribed factor lengths.}
For fixed $a$, Runbo Li~\cite[Theorem~11.5]{runboli} showed
that for each $1/2<\vartheta<7/12$ there is a $k$ for which
one may take a convolution of $k$ divisor bounded sequences
of lengths at most $x^{\vartheta/k}$. Here $7/12-39/67=1/804$, but $k$
need not be small. His Theorems~12.3 and~12.5
allow unequal lengths with total exponent tending to $5/8$.
For $k\ge3$ each factor in these two families is at most
$x^{211/811}$ by (104) and (105) there. In his Theorem~14.1
the largest individual exponent in (111)--(113) is $203/762$.

For an example in Theorem~\ref{thm:main}, convolve the prime
indicators on
\begin{equation*}
        x^{\alpha/2^i}<p_i\le x^{\beta/2^i}\quad(1\le i\le10),
        \qquad (\alpha,\beta)=(0.5819,0.582).
\end{equation*}
Since $\sum_{h<i}2^{-h}+2^{1-i}=1$, Lemma~\ref{lem:atoms}
gives well-factorability at level $x^\beta$. Disjointness of the
intervals gives coefficients bounded by one in each group.
For this weight $\lambda$, partial
summation and the prime number theorem give
$\sum_k\lambda(k)/\varphi(k)\to(\log(\beta/\alpha))^{10}>0$.
Each modulus exceeds $x^{0.58133}$ and has a prime divisor
exceeding $x^{0.29095}$. The total exponent in Runbo Li~\cite[Theorems~11.3 and~11.4]{runboli}
is at most $1009349/1745573<0.579$. The large prime cannot occur
in any grouping under the bounds in his Sections~12 and~14
just described, under equal bounds with $k\ge3$ at level
$x^{7/12}$, or under three equal bounds at level $x^{5/8}$.
Taking instead $(\alpha,\beta)=(0.5845,0.585)$ gives moduli
exceeding $x^{7/12}$. Here \eqref{eq:supports} applies since
each prime indicator gives a linear polynomial and $H_2\le x^{\beta/4}$.

The limiting split $3/8+1/4$ in Theorem~\ref{thm:many}(ii)
already occurs in Runbo Li~\cite[Lemma~12.2 and Theorem~12.3]{runboli}.
His grouping uses the Type~II estimate of
Pascadi~\cite[Proposition~4.4]{pascadi}.
Here the coefficient on $b$ may depend jointly on all its
prime factors. The inner weights may vary subject to the rank
condition before truncation.

For fixed $a$ some ranges of Theorem~\ref{thm:many} follow
from earlier work. Maynard~\cite[Theorem~1.1 and Corollary~1.2]{maynardI}
and Runbo Li~\cite[Theorem~1.1(I)]{runboli} take absolute
values in both sums, reaching $11/21$ and $10/19$, respectively,
for different lengths. Both estimates apply, for instance, at
$(u,v)=(0.47,0.05)$ in (i), taking the shorter factor first
in Maynard's theorem. Divisor powers are harmless here by
Cauchy's inequality and the trivial bound for the error.
At $(u,v)=(0.29,0.249)$ in (ii) we have $v<1/4$ and $6u+v<2$.
For a common inner weight one can therefore use
Runbo Li~\cite[Theorem~1.1(IV)]{runboli}, inserting a phase in
the outer coefficient. In both examples one can discretize
the two cutoffs as in Section~\ref{sec:counts}. Theorem~\ref{thm:many}(iii) allows both
exponents to exceed $1/4$, for instance $u=v=5/18-\eps$,
subject to $b\in\cA_2(x^u)$.

For other restrictions on the moduli
and more freedom in the choice of residue see
Maynard~\cite[Theorem~1.2]{maynardIII} and
Pouly~\cite[Theorem~1.1]{pouly}, \cite[Theorem~1.1]{poulyshort}.
For $qr\le x^{1/2+\delta}$, $0<\delta<1/19926$, with $\log_x r$
in a prescribed interval just above $1/10$,
Pouly~\cite[Theorem~1.1]{poulychoice} allows a set of reduced
classes modulo $q$ with few distinct quotients. One may choose
a class from this set and any reduced lift modulo $qr$ for each $r$.
For the related problem of products $\ell p$ with an additional
sum over $\ell\asymp x^\nu$, Yang~\cite[Theorem~1.4]{yang}
obtained $1/4+\nu$ for $3/8\le\nu\le1/2$ with well-factorable weights.

\medskip
\noindent\textit{Linear sieve weights.}
For Iwaniec's upper weight, Maynard~\cite[Theorem~1.2]{maynard}
obtained $7/12$ and Pascadi~\cite[Theorem~1.3(ii)]{pascadi}
obtained $3/5$. For a modified upper sieve with a different
main term, Lichtman~\cite[Theorem~1.1]{lichtmansieve}
obtained $10/17$. For Iwaniec's lower weight, $4/7$ follows from
Bombieri, Friedlander and Iwaniec~\cite[Theorem~10]{bfi},
as noted by Pascadi~\cite[Section~5.2]{pascadi}.
For repeated intervals see Section~\ref{sec:sievereduction} below.
Theorem~\ref{thm:sieve} gives $24/41$ for both this variant and
the standard lower weight. The second cubic test $p_1p_2^3\le D$ implies
$p_2\le D^{1/4}$, the same bound that suffices in \eqref{eq:supports}.

Lichtman~\cite[Proposition~6.6]{lichtman} and
Pascadi~\cite[Theorem~5.4]{pascadi} obtained larger exponents on
parts of the support by exploiting the sizes of the first few
prime factors. Pascadi~\cite[Section~5.2, Lemma~5.6]{pascadi}
corrected a grouping in Lichtman~\cite[Section~6]{lichtman}.
For example, in the full lower sieve with $D=x^{0.585}$ we may
take the first three prime lengths to base $x$ to be
$0.291,0.097,0.096$. Both initial tests give $0.582$.
At the first length Pascadi's bound in (5.7) is $0.5635$,
and the first length exceeds $1/4$, the limit in (5.8).
The total length can approach $0.585$ by appending pairs
just below one third of the length remaining before each pair.

For a comparison of Corollary~\ref{cor:window} with the conditions
in Pascadi~\cite[(5.7)--(5.8)]{pascadi} take
$\eps=0.005$, $D=x^{0.620}$ and the first three limiting prime lengths $0.220,0.124,0.100$
to base $x$ in the lower sieve. The second cubic test gives
$0.220+3(0.124)=0.592<0.620$, and the second length lies in
$[0.12375,0.125]$ as required by Corollary~\ref{cor:window}.
The six arguments of the one-variable function in (5.8)
there are $0.220,0.124,0.344,0.444,0.320,0.224$.
The first four values are $0.610,0.562,0.484,0.334$. The last two,
$0.520$ and $0.612$, are below the respective thresholds $0.568$
and $0.664$ even before adding $2\delta$, so both $\psi$ terms vanish.
The two terms involving $w$ are at most $(5-3(0.100))/8=0.5875$.
Thus (5.8) gives $0.610$ at these lengths. As above, the
total length can approach $0.620$. We are comparing only the
sufficient conditions on the lengths.

Ruiyi Zhang~\cite[Theorem~1.2]{rzhang} treats both signs of
Iwaniec's sieve remainder weights with sifting limit $N^u$,
$0<u\le1/500$. For even $N$ he obtains
$1/2<\vartheta<(5-7/32-3u)/8$ on the interval
$N/(\log N)^B<p<(1-\eps)N$ under the hypotheses there.
The common shift lies in $[N,N\log N/3]$ and is coprime
to every modulus in the support. At $u=1/500$ the upper limit
is $19101/32000>24/41$. In Theorem~\ref{thm:sieve} the lower weight
has no such sifting limit and coprimality is tested separately
for each modulus.

\subsection{Method of proof}

\noindent\textit{A spectral large sieve for products.}
Theorem~\ref{thm:switch} gives a large sieve for the mean square
of a product of two sums of Hecke eigenvalues. We use it to
estimate a mixed moment at two cusps in Proposition~\ref{prop:mixed}.
To go beyond $4/7$ for well-factorable weights we need the
refinement in Proposition~\ref{prop:divmix}. There the change
of level preserves the saving obtained by averaging additive
twists in the first sum.

We adapt the change of level used by Deshouillers and
Iwaniec~\cite[Theorem~6]{di} and Drappeau~\cite[Lemma~4.9]{drappeau}.
For levels $L_1s$ we interchange $s$ with the complementary divisor
of the modulus on the geometric side of Kuznetsov's formula.
The twists in the second sum have a common denominator dividing
$L_1$ and are independent of $s$. For a single such twist,
Proposition~\ref{prop:arb} allows arbitrary bounded coefficients
in the first sum. We apply Vorono\"i summation only to the second,
so that the bound retains the squared norm of the first sequence.

\medskip
\noindent\textit{The diagonal and the off-diagonal terms.}
We reduce the diagonal term by retaining a congruence in
Linnik's dispersion method~\cite{linnik}.
The mixed moment controls the off-diagonal terms at the same
lengths. Write $mn$ for the argument of the
convolution detecting primes and $dqw$ for the modulus, where
$d$ contains the divisors determining the residue. For simplicity
take $d=1$ and omit small powers of $x$. As in
Maynard~\cite{maynardI,maynard}, the two copies of $n$ satisfy
\begin{equation*}
 n_1-n_2=qb_0,\qquad |b_0|\ll F=N/Q,
 \qquad n_i\asymp N,\quad q\asymp Q .
\end{equation*}
From the two copies of $w$ we keep factors of lengths $I,J$
inside a second application of Cauchy's inequality. Put $P=IJ$
and let $H$ denote the length of the Poisson frequency sum.
For $b_0\ne0$ one can drop $n_1\equiv n_2\bmod |b_0|$ by
positivity, as in Bombieri, Friedlander and Iwaniec~\cite[Section~8, (8.2)]{bfi},
Maynard~\cite[Section~2]{maynard} and Runbo Li~\cite[Section~2.2]{runboli}.
The congruence retained in \cite[p.~6]{runboli} is modulo a
different integer. We retain the congruence modulo $D=|b_0|$,
leaving $O(N^2/D)$ pairs. At the upper limit for $H$ this
reduces the normalized diagonal from $FH/P$ in \eqref{eq:standard}
to $H/P$ up to logarithms.

Off the diagonal, completion on the progression introduces a
twist of denominator $D$ and cancels $D$ from $ab_0$, leaving
$\pm a$ in the Kloosterman sum. For each sign we can therefore
sum the twists before applying Cauchy's inequality, provided
the inner coefficients are independent of $b_0$ apart from
coprimality conditions. The averaged coefficients occur in the
first sum of the mixed moment. For $D\asymp D_1$ the additive
large sieve bounds their squared norm on multiples of each
divisor $\sigma$ of the spectral level by $U/(\sigma D_1)+D_1$,
where $U$ is the length of the sum. Thus \eqref{eq:multnorm} gives the hypothesis \eqref{eq:dilnorm}
of Proposition~\ref{prop:divmix}.
For a related average see Pouly~\cite[Section~7]{pouly}.

Put $I=RJ$ and $K=NI$. Consider the following limiting lengths
from Section~\ref{sec:ranges}.
\begin{equation*}
       N=x^{29/67},\qquad F=J=x^{1/67},\qquad
       I=x^{11/67},\qquad H=P=x^{12/67}.
\end{equation*}
The congruence reduces the diagonal from $x^{1/67}$ to one,
but $RP^2=x^{34/67}$ exceeds the bound $\sqrt x$ in \eqref{eq:direct}.
Averaging the twists allows $RP^2=\sqrt{xF}$. Indeed $y_1=xF$
and the two off-diagonal terms in \eqref{eq:directcommon} are
$1$ and $x^{-3/134}$. Lemma~\ref{lem:choice} gives a power
saving below the endpoint.

\medskip
\noindent\textit{Large residues.}
For triply well-factorable weights we obtain $5/8$ uniformly
for $1\le |a|\le x^{1+\kappa}$ without any factorization
hypothesis on $a$. We retain the real exponential from
reciprocity and put the entire exceptional weight on a Hecke
eigenvalue at an index $n$ dividing $|a|$. Taking $V_*$
inversely proportional to $|a|$ in Lemma~\ref{lem:prescribed}
gives a bound for $nV_*$ independent of $a$.
For smooth numbers Jain~\cite[Theorem~1 and Lemmas~6, 9 and~11]{jain}
used a second moment at a fixed index and two fourth moments,
one based on Watt~\cite{watt}. Wenqi Zhu~\cite[Theorem~1.1]{wzhu}
estimated the mean square of a short polynomial times a Hecke
eigenvalue at a prescribed index. See also \cite[Theorem~1.2(ii)]{wzhu}
for an application to arithmetic progressions.

\medskip
\noindent\textit{Grouping the factors of the modulus.}
For both $39/67$ and $24/41$ we group the factors
differently in the two copies of $w$.
Write $x^{A_0}$ for the level and $x^{b_1},x^{b_2}$ for the
two largest support endpoints. If the first test in \eqref{eq:fork}
fails, then $3b_1+b_2\ge1$ up to the margins. In the critical case
we keep all the factors in the first inner sum and omit the factor
of length $x^{b_2}$ in the second, so $I/J=x^{b_2}$. This leads to the
condition $4A_0+9b_2/2<3$. For ordinary weights
$b_1+2b_2\le A_0$ gives $5b_2\le3A_0-1$, whereas for the
lower sieve $4b_2\le A_0$. The limiting equations
$(67A_0-9)/10=3$ and $41A_0/8=3$ give $39/67$ and $24/41$.
Proposition~\ref{prop:obstruction} explains the first limit.
For \eqref{eq:upperatoms} we keep the total length $t$
of the modulus factors after extraction, instead of using
$t\le A_0$ throughout. This gives the condition
$7A_0+t+9b_2<6$ in Section~\ref{sec:uppersieve}.
For an earlier grouping in the upper sieve see
Pascadi~\cite[Section~5.1]{pascadi}.

\medskip
\noindent\textit{An absolute value in the outer sum.}
In Theorem~\ref{thm:many} we reach $5/8$ with a factorization
condition on the longer factor alone. In (i) we keep both copies of
the short factor inside the second application of Cauchy's inequality.
Lichtman~\cite[Lemma~8.1]{lichtmanshift} used this arrangement
with a joint coefficient on the two outer factors. See also
Runbo Li~\cite[Section~11]{runboli}.
In (ii) we keep just one copy, as in the proof of
Pascadi~\cite[Lemma~4.2]{pascadi}.
Thus at the two limiting choices of lengths we have
$P=(x^{1/8})^2$ and $P=x^{1/4}$, respectively.
To let the inner weight vary with $b$, we treat the zero
frequency with the matrix of weights intact and expand in a
basis of rows only when a power saving absorbs the cost.

For (iii) we keep the relation $n_1-n_2=qb_0$ when counting
the rational numbers to which we apply the large sieve of
Young~\cite[Theorems~1.2 and~1.3]{youngrat}. The same fourth moment
handles four equal lengths in Section~\ref{sec:uppersieve} when
the first modulus factor is large. If three long variables
remain in Heath-Brown's identity, we complete one of them
and fix a divisor of $b$ before squaring. This divisor then
occurs only once in the spectral level.

\medskip
After the preliminaries in Sections~\ref{sec:spectral}
and~\ref{sec:voronoi}, we prove the spectral estimates in
Sections~\ref{sec:switch} and~\ref{sec:mixed} and derive the
bilinear estimate in Sections~\ref{sec:fractions}
and~\ref{sec:dispersion}. In Section~\ref{sec:factors} we factor the
polynomial of the whole weight into irreducibles and use
Mahler's inequality~\cite{mahler} to control the coefficients
of the factors.
For Theorem~\ref{thm:main} with $j=2$ we choose the factors in
Section~\ref{sec:ranges}, apply the bilinear estimate in
Section~\ref{sec:twofactors} and finish in Section~\ref{sec:counts}.
We prove Theorem~\ref{thm:many} in Sections~\ref{sec:outerproof}
and~\ref{sec:counts} and deduce Theorem~\ref{thm:main} for $j=3$
from Theorem~\ref{thm:many}(ii) in Section~\ref{sec:onefactor}.
After the reduction in Section~\ref{sec:sievereduction},
Sections~\ref{sec:uppersieve} and~\ref{sec:lowersieve} complete
the proof of Theorem~\ref{thm:sieve} for the upper and lower
weights, respectively. Section~\ref{sec:uppersieve} also
proves \eqref{eq:upperatoms}.

\section{Spectral preliminaries}\label{sec:spectral}

Write $L=\log x$, $\log_x y=(\log y)/L$,
$t_+=\max(t,0)$ and $m\sim M$ for $M\le m<2M$.
Write $\omega(n)$ and $\Omega(n)$ for the number of prime
factors counted without and with multiplicity, respectively.
For the least and greatest prime factors take
$P^-(1)=\infty$ and $P^+(1)=1$.
Put $e(t)=\exp(2\pi i t)$ and $e_k(t)=e(t/k)$.
A bar denotes an inverse in a modular phase and complex
conjugation on a coefficient. We use
$\widehat W(\xi)=\int_\R W(t)e(-t\xi)\dd t$ and
$\widetilde W(s)=\int_0^\infty W(t)t^{s-1}\dd t$.
Write $U\prec V$ if $U\ll_\xi x^\xi V$ for every fixed $\xi>0$.
In estimates involving $\prec$ we suppose that the lengths and
their reciprocals, the conductors, the absolute values of the
indices and the spectral parameters $T,T_0$ are bounded by a
fixed power of $x$. We take $x\ge3$ throughout.
A smooth weight of parameter $Z\ge1$ has fixed compact support
and derivatives of order $i$ bounded by $O_i(Z^i)$.
The powers of $Z$ which occur in our estimates can be taken
independent of the required logarithmic saving.
We allow fixed constant factors in dyadic ranges when indicated.

The change of level in Section~\ref{sec:switch} can introduce
square factors even when the original level is squarefree.
We shall need to pass from an orthonormal basis to primitive
forms and to apply the large sieve at several cusps of the
same width. We keep the dependence on the cusp explicit.

We take trivial nebentypus. A Maass form $u$ of eigenvalue
$1/4+\kappa_u^2$ has nonconstant
Fourier terms at the cusp $\mathfrak a$ of the form
\begin{equation*}
  \rho_{u,\mathfrak a}(n)\sqrt y K_{i\kappa_u}(2\pi |n|y)e(nx).
\end{equation*}
Put $r_{u,\mathfrak a}(n)=\rho_{u,\mathfrak a}(n)/
\sqrt{\cosh(\pi\kappa_u)}$. Use the same convention for Eisenstein
series on $\Re s=1/2$, with $\kappa_u=\Im s$, and integrate against
$\dd\kappa_u$. This gives, up to a fixed constant and a phase
independent of $n$, the coefficient
$|n|^{i\kappa_u}\varphi_{\mathfrak b\mathfrak a}(n,s)$ of
Pascadi~\cite[(3.16)]{pascadi2024} for the series induced at $\mathfrak b$.
For a holomorphic form of weight $j$ we multiply the Fourier
coefficient at $n>0$ by $\sqrt{\Gamma(j)}(4\pi n)^{-(j-1)/2}$
and put $r_{u,\mathfrak a}(n)=0$ for $n<0$.
Write $r_u=r_{u,\infty}$ and take the Petersson measure
$\dd x\dd y/y^2$, with the factor $y^j$ in weight $j$.

We use Kuznetsov's formula~\cite{kuznetsov} in the form of
Deshouillers and Iwaniec~\cite{di}, with the normalization of
Topacogullari~\cite[Theorem~2.3]{topacogullari} in weight zero.
For scaling matrices $\sigma_{\mathfrak a},\sigma_{\mathfrak b}$,
$m,n>0$ and $\varepsilon=\pm1$ we pair
\begin{equation}\label{eq:kuzpair}
 e\left(\frac{mA+\varepsilon nD}{c}\right)
 \quad\text{with}\quad
 \ol{r_{u,\mathfrak a}(m)}\,r_{u,\mathfrak b}(\varepsilon n),
 \qquad
 \begin{pmatrix}A&*\\c&D\end{pmatrix}
 \in\sigma_{\mathfrak a}^{-1}\Gamma_0(q)\sigma_{\mathfrak b},
 \quad c>0 .
\end{equation}
This follows by expanding the Poincar\'e series of index $m$
at $\mathfrak a$ in the spectral basis and taking the
coefficient of index $\varepsilon n$ at $\mathfrak b$.
In particular the same conjugation applies to Eisenstein
series. We choose Maass cusp forms of definite parity. At
$\infty$ and $0$ with the Fricke scaling at $0$, reflection
commutes with dilation and the Fricke involution. Hence a
negative index for such a form contributes just its parity sign.

For $z=4\pi\sqrt{mn}/c$ we use the kernels of Blomer and
Khan~\cite[Section~3.3]{blomer},
\begin{equation*}
 \mathcal J_t(z)=\frac{\pi i}{\sinh(\pi t)}
          \big(J_{2it}(z)-J_{-2it}(z)\big),\qquad
 4\cosh(\pi t)K_{2it}(z),
\end{equation*}
for the two signs respectively, taking limits at $t=0$.
The holomorphic kernel $2\pi i^j J_{j-1}(z)$ occurs only
for the positive sign. For a smooth test of compact support
in $(0,\infty)$ the geometric formula integrates these
kernels against the test with measure $\dd z/z$. With the
above $r$, the spectral measures are $1/2$ times counting
measure on Maass cusp forms, $\dd t/(8\pi)$ for each inducing
cusp and $1/(2\pi^2)$ times counting measure on holomorphic
forms. In fact $W_{0,it}(4\pi y)=2\sqrt y K_{it}(2\pi y)$,
so the product of the two coefficients in
Topacogullari~\cite[Theorem~2.3]{topacogullari} contains
$1/4$ of our normalized product in weight zero, and the two
transforms there are twice ours. In weight $j$ the product
contains $1/(4\pi)$ and the transform is $2/\pi$ times ours.
In inequalities we suppress these absolute constants.

For a Maass cusp form write
$\theta_u=2|\Im\kappa_u|$, with $\theta_u=0$ on the other spectra.
On the exceptional spectrum $X^{\theta_u}$ is the weight $X^{2\theta_j}$ in
the published version of Pascadi~\cite[Section~3.4]{pascadi2024}.
Throughout, $\theta=7/32$. We use
\begin{equation*}
 \theta_u\le\theta,\qquad
 |\lambda_f(n)|\le \tau(n)n^{\theta/2}
\end{equation*}
for primitive cusp forms $f$, by Kim and Sarnak~\cite[Appendix 2]{kim}
and Deligne~\cite{deligne}. Here $\lambda_f(n)$ denotes the
normalized Hecke eigenvalue. At primes dividing the primitive
level $l$, $|\lambda_f(p^i)|\le1$ for $i\ge 1$, and
$|\lambda_f(p)|=p^{-1/2}$ if $p\Vert l$.
We use the newform theory in Iwaniec and Kowalski~\cite[Chapter 14]{ik}.

\subsection{Two choices of basis}

Let $\cB(q,T)$ denote the union of the three spectra at level $q$ in a dyadic
block of parameter $T\ge1$. The parameter is $1+|\kappa_u|$ or
the holomorphic weight. The first block $T=1$ includes
all exceptional eigenvalues. We use the notation also for
one spectrum at a time. In sums up to a given bound we
apply the transforms separately on each dyadic block. A sum over
Eisenstein series always includes integration. At level $l$ let
$\cF(l,T)$ consist of the primitive forms in this block, with
the following convention on the continuous spectrum.
If $l=h^2$ we include one vector for each primitive character
$\chi\bmod h$, at every $t$ in the given block. The eigenvalues
are
\begin{equation}\label{eq:chiconv}
 \lambda_{\chi,t}(n)=\sum_{ab=n}\chi(a)\ol\chi(b)(b/a)^{it}.
\end{equation}
Here $h=1$ is allowed. We obtain these vectors by a unitary
change of basis among the Eisenstein series attached to the
cusps, as described below. Put
\begin{equation*}
 b_f=\sqrt l\, r_f(1),\qquad
 a_{f,\mathfrak a}(n)=r_{f,\mathfrak a}(n)/r_f(1),
 \qquad a_{f,\infty}(n)=\lambda_f(n)\quad(n>0).
\end{equation*}
We may omit isolated zeros of the denominator on the continuous
spectrum. The following comparison explains why we retain the
weight $|b_f|^2$ when passing to primitive forms.

\begin{lemma}\label{lem:oldforms}
For any finite sequence $z_n$ supported on positive integers
of polynomial size,
\begin{equation}\label{eq:oldforms}
 \sum_{u\in\cB(q,T)}\left|\sum_n z_n r_u(n)\right|^2
 \prec \frac1q\sum_{l\mid q}\sum_{\delta\mid q/l}\delta
 \sum_{f\in\cF(l,T)}|b_f|^2
          \left|\sum_n z_{\delta n}\lambda_f(n)\right|^2.
\end{equation}
For $f\in\cF(l,T)$ one has $|b_f|\prec1$ and, for cusp forms, $1/|b_f|\prec1$.
Conversely, restricting both sides to Maass cusp forms, we have
\begin{equation}\label{eq:lift}
 \frac1q\sum_{l\mid q}\sum_{f\in\cF(l,T)}
       \left|\sum_n z_n\lambda_f(n)\right|^2
    \prec\sum_{u\in\cB(q,T)}\left|\sum_n z_n r_u(n)\right|^2 .
\end{equation}
For primitive cusp forms and $V\ge1$ we have
\begin{equation}\label{eq:rankin}
       \sum_{n\le V}|\lambda_f(n)|^2\prec V .
\end{equation}
\end{lemma}
\begin{proof}
For primitive cusp forms, Blomer and Khan~\cite[(3.8), (11.3)]{blomer}
give the bounds for $|b_f|$ by comparison with the inverse
square root of the adjoint $L$-value. See also Hoffstein and
Lockhart~\cite{hoffstein}. The same comparison at $l=q$ and
the estimate of Blomer and Khan~\cite[(3.12)]{blomer} for the
undilated vector give \eqref{eq:rankin}.

We use the oldforms of Blomer and Mili\'cevi\'c~\cite{bm}
in the versions of Humphries~\cite[Lemmas~3.13 and~3.15]{humphries}
and Barrett et al.~\cite[(2.19)--(2.25) and Proposition~2.2]{barrett}.
For the factors after (5.5), in (5.8) and just before
(5.9) of \cite{bm} we use Blomer's corrections~\cite[p.~7]{blomercorr}.
By the same list~\cite[p.~10]{blomercorr}, the function $\beta(c)$ after (3.9) of
Blomer and Khan~\cite{blomer} is
$\sum_{b\mid c,\,(b,l)=1}\mu^2(b)/b$.
Write $f_t$ for the dilate by $t\mid q/l$ normalized at
level $q$. The vector indexed by $m\mid q/l$ is a linear
combination of $f_\delta$ for $\delta\mid m$. Its coefficients
are multiplicative in $(m,\delta)$. Put $\epsilon_p=\ind_{p\nmid l}$.
At $m=p^j$ the vector is a multiple of
\begin{equation*}
 \begin{cases}
 f_p-\dfrac{\lambda_f(p)}{\sqrt p(1+\epsilon_p/p)} f_1,& j=1,\\
 f_{p^j}-\dfrac{\lambda_f(p)}{\sqrt p} f_{p^{j-1}}
          +\dfrac{\epsilon_p}{p} f_{p^{j-2}},& j\ge2 .
 \end{cases}
\end{equation*}
The normalizing factor is
\begin{equation*}
 \left(1-\frac{|\lambda_f(p)|^2}{p(1+\epsilon_p/p)^2}\right)^{-1/2}
 (1-\epsilon_p/p^2)^{-\ind_{j\ge2}/2}.
\end{equation*}
The product of these factors over $p\mid m$ is $\prec1$.
They are $1+O(p^{-1+\theta})$ for large $p$. For $p\nmid l$
write $\lambda_f(p)=\alpha_p+\alpha_p^{-1}$. The Hecke recurrence
and the bounds for all $\lambda_f(p^i)$ give
$p^{-\theta/2}\le|\alpha_p|\le p^{\theta/2}$, whence
$|\lambda_f(p)|\le p^{\theta/2}+p^{-\theta/2}<\sqrt p+1/\sqrt p$.
For $n>0$ and the vector $u$ indexed by $m$ above $f$ we obtain
\begin{equation}\label{eq:bm}
 r_u(n)=\sum_{\delta\mid(m,n)}c_u(\delta)\lambda_f(n/\delta),
 \qquad |c_u(\delta)|\prec |b_f|\sqrt{\delta/q} .
\end{equation}
In fact the coefficient of each normalized dilate in the vector
is $\prec1$ by the preceding formulas. At index $\delta n$ the
dilate $f_\delta$ has coefficient
$\sqrt\delta\,r_f(n)/[\Gamma_0(l):\Gamma_0(q)]^{1/2}$, and
\begin{equation*}
 [\Gamma_0(l):\Gamma_0(q)]
      =\frac ql\prod_{\substack{p\mid q\\p\nmid l}}(1+1/p).
\end{equation*}
Cauchy's inequality in \eqref{eq:bm} and the bound $\tau(q)^2$
for the number of choices of $m,\delta$ give \eqref{eq:oldforms}
on both cusp spectra. Keeping only $m=1$ gives
\eqref{eq:lift} since then $|c_u(1)|^{-1}\prec\sqrt q$.

For the continuous spectrum we use the cusp expansion of
Young~\cite[Proposition 4.1, Section 5.2 and Theorem 6.1]{young}.
In the notation of Blomer and Khan~\cite[Section 3.1]{blomer}
the range is $c_\chi\mid M\mid N/c_\chi$ throughout, as in
Blomer~\cite[p.~10]{blomercorr}.
Write $s=1/2+it$. For $F\mid q$ put $r=(F,q/F)$. Cusps of
denominator type $F$ can be represented by $1/(uF)$ for $u$
running over units modulo $r$, with representatives coprime
to $q$. Since the nebentypus is trivial, Young's two primitive
characters induce the same character modulo $q$, so
$\chi_1=\chi_2=\chi$ of conductor $h\mid r$. The series is
$E_{\chi,\chi}(\delta z,s)$ in Young's notation, where
\begin{equation*}
  \delta=\frac{bF}{a h},\qquad a\mid F,\quad b\mid q/F,\quad
  (ab,h)=1 .
\end{equation*}
Since $a$ and $b$ are coprime to $h$, we have $ah\mid F$
and $bh\mid q/F$. Hence $\delta\mid q/h^2$. For fixed $F,\chi,a,b$
the multiplying coefficient is a character of $u$ times a
number of size
\begin{equation*}
           \prec \frac{\sqrt{r/q}}{\varphi(r)}.
\end{equation*}
Here $F N''=q/r$ in Young's notation, and the quotient of
$L$-functions is bounded in modulus by $\prod_{p\mid q}(1-1/p)^{-1}$.
For $\delta=1$ the normalized coefficient of $E_{\chi,\chi}$
at positive $n$ is $c_{\chi,t}\lambda_{\chi,t}(n)$ with
\begin{equation*}
             |c_{\chi,t}|\asymp |L(1+2it,\chi^2)|^{-1}\prec1 .
\end{equation*}
Use $|\tau(\chi)|=\sqrt h$ and
$|\Gamma(1/2+it)|^2=\pi/\cosh(\pi t)$ in Young's
Proposition~4.1, then Blomer and Khan~\cite[(11.3)]{blomer}
for the primitive character inducing $\chi^2$. Its conductor
divides $h$, so the square of its conductor divides $q$.
The implied constants here may be ineffective.
Removing Euler factors if $\chi^2$ is imprimitive costs at
most $\prod_{p\mid h}(1-1/p)^{-1}\prec1$. Dilation by $\delta$ gives
the additional factor $\sqrt\delta$ and replaces $n$ by $n/\delta$,
with zero coefficient unless $\delta\mid n$.

At $q=h^2$, $F=h$, applying the unitary character transform in
$u$ isolates each primitive $\chi$, since then $a=b=1$.
Its vector is a multiple of $E_{\chi,\chi}$ of modulus
$(h\varphi(h))^{-1/2}$. These are the vectors used in $\cF$.
In particular $|b_f|\asymp (h/\varphi(h))^{1/2}|c_{\chi,t}|$.
At general $q$, distinct primitive characters of conductors
dividing $r$ induce distinct characters modulo $r$. We use
orthogonality in $u$ before applying Cauchy's inequality in
$a,b$. Thus the squared coefficient of each dilate costs at most
\begin{equation*}
       \frac{r}{q\varphi(r)}\,\delta |c_{\chi,t}|^2
             \prec \frac{\delta}{q}|b_f|^2 .
\end{equation*}
This proves \eqref{eq:oldforms} on the continuous spectrum.
\end{proof}

\subsection{The large sieve at a cusp}

Let $\gamma=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)
\in\SL_2(\Z)$ and $\mathfrak a=a/c$. At level $l$ put
\begin{equation*}
  g=(c,l),\qquad k=(g,l/g),\qquad w_0=\frac{l}{g k},\qquad
  \sigma_{\mathfrak a}=\gamma\diag(\sqrt{w_0},1/\sqrt{w_0}).
\end{equation*}
Here $w_0$ is the width of the cusp and $\mu(\mathfrak a)=k/l$
in the notation of Pascadi~\cite[(3.6)]{pascadi2024}.
The $\varphi(k)$ cusps of this type are represented by $u/g$,
where each unit class modulo $k$ is lifted to a $u$ coprime to $g$.
The label of $a/c$ is $a(c/g)\bmod k$. In fact the bottom left entry in
$\gamma_2\left(\begin{smallmatrix}1&j\\0&1\end{smallmatrix}\right)
\gamma_1^{-1}$ is $c_2 d_1-d_2 c_1-jc_1c_2$. For equal $g$ put
$c_i'=c_i/g$. Since $(c_1'c_2',l/g)=1$, the congruence for $j$
is soluble precisely when $c_2'd_1\equiv c_1'd_2\bmod k$.
Multiplying by $a_1a_2$ gives $a_2c_2'\equiv a_1c_1'\bmod k$.
Changing the scaling matrix at a cusp changes the coefficients
by a linear phase.

We use the large sieve of Deshouillers and Iwaniec~\cite{di},
as stated by Pascadi~\cite[Lemma~3.9]{pascadi2024}. For $n\asymp N$
and an arbitrary sequence $z_n$ it gives
\begin{equation}\label{eq:dils}
 \sum_{u\in\cB(l,T)}
       \left|\sum_n z_n r_{u,\mathfrak a}(n)\right|^2
  \prec (T^2+kN/l)\|z\|_2^2 .
\end{equation}
The same holds for negative indices by reflection, allowing
the reflected cusp. On the primitive spectra this gives
\begin{equation}\label{eq:primls}
 \sum_{f\in\cF(l,T)}|b_f|^2
       \left|\sum_n z_n a_{f,\mathfrak a}(n)\right|^2
  \prec (lT^2+kN)\|z\|_2^2 .
\end{equation}
The unitary change of Eisenstein basis acts on the inducing
cusps and hence works at every expansion cusp. At $T=1$ both
estimates allow a factor $X^{\theta_u}$ on the left for
\begin{equation}\label{eq:extra}
                   1\le X\le\max(1,l/(kN)).
\end{equation}
We give the argument for \eqref{eq:extra}, keeping track of
the transform near $t=0$. For real $t$ or $t$ purely imaginary
with $2|t|\le\theta$, we have
\begin{equation}\label{eq:smallJ}
 |\mathcal J_t(z)|\ll z^{-2|\Im t|}\log(2/z)
                  \qquad (0<z\le1).
\end{equation}
For $|t|\le1$ this follows by differentiating the series
for $J_\alpha$ in the order between $-2it$ and $2it$.
For real $|t|>1$ use the series and Stirling's formula.
Moreover, uniformly in $0<b=2|\Im t|\le\theta$ on the
exceptional spectrum and for sufficiently small $z$,
\begin{equation*}
 \mathcal J_t(z)=\pi\frac{J_{-b}(z)-J_b(z)}{\sin(\pi b/2)}
          \asymp z^{-b}\min\{\log(2/z),1/b\}.
\end{equation*}
In $J_\alpha(z)=(z/2)^\alpha(1+O(z^2))/\Gamma(1+\alpha)$
the error in parentheses remains $O(z^2)$ after one order
derivative. Integrate
$-\partial_\alpha J_\alpha(z)\asymp(z/2)^\alpha\log(2/z)$
from $-b$ to $b$.

For $X$ large apply the geometric formula with \eqref{eq:kuzpair} at
$(\mathfrak a,\mathfrak a)$ with the positive sign, coefficients
$\ol z_m z_n$ and test $\Phi(Xz)$, where
$0\le\Phi\in C_c^\infty(1,2)$ has integral one.
As in Pascadi~\cite[Corollary~3.10]{pascadi2024}, the geometric
sum is empty for $X\le c_0 l/(kN)$ with $c_0$ sufficiently
small. Indeed the lower left entry after conjugation by
$\gamma$ is a multiple of $g$, and scaling multiplies it
by $w_0$, giving a modulus at least $l/k$. The exceptional
transforms are $\gg X^{\theta_u}$ and have the same sign.
All other transforms are
$O_A((1+\log X)T^{-A})$ on a block $T$, by \eqref{eq:smallJ},
$|J_{j-1}(z)|\le1$ and repeated transfer of
$(z\partial_z)^2+z^2$ to the test for $T\gg1$.
Sum \eqref{eq:dils} over $T$, using $xT$ for $x$ on the tail.
For bounded $X$ apply \eqref{eq:dils} directly, as constant
factors in $X$ are harmless.

\subsection{A product at two cusps}

A Hecke operator can move a Fourier coefficient to a different
cusp of the same type. We need the fact that, for each divisor
in the Hecke relation, this change permutes the cusps. Let $\mathcal A_g$ contain one chosen scaling
matrix of each cusp of type $g$. For $\mathfrak a\in\mathcal A_g$
and $(m,l)=1$, $n\ne0$ one has
\begin{equation}\label{eq:cusphecke}
 \lambda_f(m)a_{f,\mathfrak a}(n)
    =\sum_{u\mid(m,n)}
       \zeta_{\mathfrak a,m,u,n}
       a_{f,\mathfrak b}(mn/u^2),
 \qquad
 \mathfrak b=\mathfrak b(\mathfrak a,m,u)\in\mathcal A_g .
\end{equation}
The scalars have modulus one and are independent of $f$. For
fixed $m,u$ the indicated map is a permutation of the cusps
in $\mathcal A_g$.

Write $\sigma_{\mathfrak a}=\gamma_{\mathfrak a}
\diag(\sqrt{w_0},1/\sqrt{w_0})$. For $uv=m$ choose
$\gamma'\in\SL_2(\Z)$ such that
\begin{equation*}
 \gamma'\equiv\diag(u,v)\gamma_{\mathfrak a}\diag(u,v)^{-1}\pmod l ,
\end{equation*}
using surjectivity of reduction on $\SL_2$. Representatives for
the left cosets in the Hecke operator are
\begin{equation*}
  \gamma'\begin{pmatrix}u&w_0 j\\0&v\end{pmatrix}
            \gamma_{\mathfrak a}^{-1},\qquad j\bmod v,\quad uv=m .
\end{equation*}
Their lower left entries are divisible by $l$, since $w_0 c^2$
is a multiple of $l$. To see distinctness, multiply on the
right by $\gamma_{\mathfrak a}$ and take the gcd of the first
column. This determines $u$. Then equivalence requires the
translation by $w_0(j-j')/v$ to lie in the stabilizer in the
coordinates of $\gamma'$, forcing $j\equiv j'\bmod v$.
This gives the full $\sum_{v\mid m}v$ cosets. With the two
scalings included the triangular matrix has upper right
entry $j$. Summing over $j$ and using the normalized operator
$m^{-1/2}\sum_A f|A$ gives \eqref{eq:cusphecke}. Indeed the
sum of the translations forces $v$ to divide the initial
Fourier index, say $v r$. The resulting index is $n=u r$
and $v r=mn/u^2$. For weight zero the factor
$v\sqrt{u/v}/\sqrt m$ is one.
For holomorphic forms the corresponding factor is
$v(u/v)^{j/2}(v/u)^{(j-1)/2}/\sqrt m=1$ in weight $j$.
Replacing the scaling from $\gamma'$ by our
chosen scaling gives the phase. The cusp label is multiplied
by $v/u$ modulo $k$, proving the permutation assertion.
On the continuous spectrum this eigenvalue follows from
\eqref{eq:chiconv} by the Hecke relation at infinity. The
constant term there vanishes for $h>1$. For $h=1$ both
powers $y^{1/2\pm it}$ give the same eigenvalue.

We use this permutation to combine two Dirichlet polynomials
before applying the large sieve. The loss from summing over the
cusps will then occur only once.

\begin{lemma}\label{lem:product}
For a sequence $A_m$ on $m\asymp M$ and sequences $B_{\mathfrak a,n}$
on $|n|\asymp N$ of one sign, put
\begin{equation*}
 \mathcal P_f=\sum_m A_m\lambda_f(m)
           \sum_{\mathfrak a\in\mathcal A_g}\sum_n
              B_{\mathfrak a,n} a_{f,\mathfrak a}(n).
\end{equation*}
Then
\begin{equation}\label{eq:product}
 \sum_{f\in\cF(l,T)}|b_f|^2|\mathcal P_f|^2
 \prec k(lT^2+kMN)\|A\|_2^2
               \sum_{\mathfrak a,n}|B_{\mathfrak a,n}|^2 .
\end{equation}
The same holds with the additional weight $X^{\theta_f}$ on the left if
$1\le X\le\max(1,l/(kMN))$.
\end{lemma}
\begin{proof}
First take $(m,l)=1$ and insert \eqref{eq:cusphecke}. For fixed
$u$, group by the final cusp and the integer $i=mn/u^2$.
For each such pair there are at most $\tau(|i|)$ summands.
The divisor $m/u$ determines $n/u$, and the initial cusp is then
determined by the permutation. The squared norm of all resulting
coefficients, summed over the final cusps, is therefore
\begin{equation*}
              \prec\sum_m |A_{um}|^2\sum_{\mathfrak a,n}
                                   |B_{\mathfrak a,un}|^2 .
\end{equation*}
Apply Cauchy's inequality in the final cusp, then
\eqref{eq:primls} and \eqref{eq:extra} at length $MN/u^2$.
Use Minkowski's inequality to sum over $u$, then Cauchy's
inequality. This gives \eqref{eq:product}
since
\begin{equation*}
 \sum_{u,m}|A_{um}|^2=\sum_m\tau(m)|A_m|^2,\qquad
 \sum_{u,\mathfrak a,n}|B_{\mathfrak a,un}|^2
 \le\sum_{\mathfrak a,n}\tau(|n|)|B_{\mathfrak a,n}|^2 .
\end{equation*}
In general split off the part of $m$ supported on primes
dividing $l$. Its Hecke eigenvalue has absolute value at most
one by the bounds at primes dividing $l$ and \eqref{eq:chiconv}.
The number of possible parts is $\prec1$, by Rankin's
bound with any fixed positive exponent $\xi$ and
$\prod_{p\mid l}(1-p^{-\xi})^{-1}\ll_\xi 2^{\omega(l)}$.
This proves the lemma.
\end{proof}

\section{Two additive transforms}\label{sec:voronoi}

After changing the level we shall apply Vorono\"i summation
to a family of additive twists with a common denominator.
The choice of scaling matrix determines both the cusp and
the additive phase in the transformed sum. We give the formula
with this dependence explicit, including the polar terms for
Eisenstein series. For cusp forms see also Assing and
Corbett~\cite[Theorem 6.2]{assingcorbett}.

\subsection{A transformation at a rational point}

Use the notation of Section~\ref{sec:spectral}, with $c\ge1$,
$(a,c)=1$, and $\gamma=\left(\begin{smallmatrix}a&b\\c&d
\end{smallmatrix}\right)\in\SL_2(\Z)$. Put $\mathfrak a=a/c$ and
\begin{equation*}
       \cL=w_0 c^2,\qquad M^*=\cL T^2/M .
\end{equation*}
For a smooth weight $\Psi$ supported on a fixed compact subinterval
of $(0,\infty)$ write
\begin{equation*}
   \cS_f(M,a/c)=\sum_{n\ge1}\lambda_f(n)e(an/c)\Psi(n/M).
\end{equation*}
We denote by $\cR_f(M,a/c)$ its polar contribution, defined by
the residues of the product of $M^s\wt\Psi(s)$ and the
additive Dirichlet series, where
$\wt\Psi(s)=\int_0^\infty\Psi(t)t^s\dd t/t$.
For cusp forms we have $\cR_f(M,a/c)=0$. The normalization
below puts the dual sum on the scale $M^*$ uniformly in the
spectral block $T$.

\begin{lemma}\label{lem:vor}
For $f\in\cF(l,T)$ and with the scaling matrix specified
above, we have
\begin{equation}\label{eq:vor}
 \cS_f(M,a/c)-\cR_f(M,a/c)
   =\sqrt{\frac M{M^*}}
       \sum_{n\ne0} a_{f,\mathfrak a}(n)
          e\left(-\frac{dn}{cw_0}\right)
          \mathcal H_f^{\operatorname{sgn} n}(|n|/M^*).
\end{equation}
Here and below, identities for Eisenstein series hold away from
the isolated zeros of $r_f(1)$, which have measure zero. Only
positive indices occur for holomorphic forms.
For each sign the transform depends only on the archimedean
parameters, $T$ and $\Psi$. In particular it is common to all
numerators.
For each $i,A\ge0$ and $\xi>0$,
\begin{equation}\label{eq:transform}
 \left|(t\partial_t)^i\mathcal H_f^\pm(t)\right|
 \ll_{i,A,\xi}
 \begin{cases}
       t^{-\theta_f/2-\xi},&0<t\le1,\\
       t^{-A},&t>1 .
 \end{cases}
\end{equation}
The implied constant is bounded by a fixed finite sum of norms
of derivatives of $\Psi$.
\end{lemma}

\begin{proof}
The inverse of the scaling matrix satisfies
\begin{equation*}
 \sigma_{\mathfrak a}^{-1}(a/c+iy)
        =-\frac{d}{cw_0}+\frac{i}{\cL y},\qquad
 (\sigma_{\mathfrak a}^{-1})'(a/c+iy)=-\frac1{\cL y^2}.
\end{equation*}
For a form of weight zero we take its value and its horizontal
derivative $(y/i)\partial_x$ at $a/c+iy$. The second identity
gives a minus sign when we take the corresponding derivative
in the new coordinates. Integrating the nonconstant terms
against $y^{s-1/2}\dd y/y$ gives, for the expression of order
$\nu=0,1$, the gamma factor
\begin{equation*}
 G_\nu(s)=2^{s+\nu-2}(2\pi)^{-s}
          \Gamma((s+\nu+i\kappa_f)/2)
          \Gamma((s+\nu-i\kappa_f)/2).
\end{equation*}
Thus for
\begin{equation*}
 D_\nu(s)=\sum_{n\ne0}
      (\operatorname{sgn} n)^\nu a_{f,\infty}(n)e(an/c)|n|^{-s}
\end{equation*}
we have
\begin{equation*}
 G_\nu(s)D_\nu(s)
     =(-1)^\nu\cL^{1/2-s}G_\nu(1-s)D^*_\nu(1-s),
\end{equation*}
where $D^*_\nu$ has $a_{f,\mathfrak a}(n)e(-dn/(cw_0))$ in
place of $a_{f,\infty}(n)e(an/c)$. For an Eisenstein series
we split the Mellin integral at
$y=\cL^{-1/2}$ and change $y$ to $1/(\cL y)$ in the lower
part. At each cusp we subtract the constant term on the
resulting upper half-line. The subtracted powers give
meromorphic functions by
\begin{equation*}
 \int_{\cL^{-1/2}}^\infty y^z\frac{\dd y}{y}
        =-\frac{\cL^{-z/2}}z\qquad(\Re z<0).
\end{equation*}
Their continuations on complementary half-lines cancel. This
gives the same functional equation by meromorphic continuation.
The derivative annihilates the constant terms. For $\nu=0$
the possible poles at $s=\pm i\kappa_f$ are cancelled by
$1/G_0(s)$, leaving only $s=1\pm i\kappa_f$ for $D_0(s)$.
For a holomorphic form use $y^{j/2}f$ in the same integral.
There is one series, the phase is $i^j$ and the gamma factor is
$(2\pi)^{-s-(j-1)/2}\Gamma(s+(j-1)/2)$.

In weight zero $(D_0(s)+D_1(s))/2$ selects
the positive indices. We apply Mellin inversion, shift to
the left, and take the residues defining $\cR_f$. The shift is justified
by absolute convergence sufficiently far on either side and
polynomial growth between the two lines. For the latter one may
use the functional equations and the Phragm\'en--Lindel\"of
principle, after removing the poles, since the split Mellin
integrals give at most exponential growth in a vertical strip.
Writing $u=1-s$, we use
\begin{equation*}
 M^{1-u}\cL^{u-1/2}|n|^{-u}
  =\sqrt{M/M^*}\,T^{1-2u}(|n|/M^*)^{-u}.
\end{equation*}
Thus for a gamma factor $G$ put
\begin{equation*}
   I_G(t)=\frac1{2\pi i}\int_{(\sigma)}\wt\Psi(1-u)\,
          T^{1-2u}\frac{G(u)}{G(1-u)}t^{-u}\dd u ,
\end{equation*}
with $\sigma$ initially large. This gives \eqref{eq:vor} with
$\mathcal H_f^\pm=(I_{G_0}\mp I_{G_1})/2$ in weight zero
and $\mathcal H_f^+=i^j I_G$ in weight $j$.
For $t\le1$ move to $\sigma=\theta_f/2+\xi$, to the right
of all poles of the numerator,
and for $t>1$ take $\sigma$ sufficiently large.
On these lines $|T^{1-2u}G(u)/G(1-u)|$ is bounded by a fixed
power of $1+|\Im u|$, uniformly in $T$. For example, when
$|\kappa_f|\asymp T$ is large and $|\Im u|\le|\kappa_f|/2$,
Stirling's formula gives $O(1)$, while on the complementary
range powers of $T$ are allowed. In the holomorphic case
take absolute values and conjugate the denominator of
the gamma quotient. The quotient then has a common imaginary
part in its two arguments, with real parts differing by $2\sigma-1$.
Stirling's formula gives a bound
$\ll_\sigma T^{1-2\sigma}(j+|\Im u|)^{2\sigma-1}$ after
including $T^{1-2u}$, with bounded $j,|\Im u|$ handled by
continuity.
Each application of $t\partial_t$ contributes $-u$. The
rapid decay of $\wt\Psi$ now gives \eqref{eq:transform}.
\end{proof}

For $c=1$ take $a=d=0$. The coefficients on the right in
\eqref{eq:vor} are $\lambda_f(|n|)$ times scalars of modulus
one for each sign, by the Fricke involution and parity.
For the Eisenstein vector the substitution $(r,s)\mapsto(s,-r)$
in Young's defining sum~\cite[(3.3)]{young} gives the Fricke
eigenvalue $\chi(-1)$. More generally, if
$g=(c,l)$ and $(c,l/g)=1$, choose $d=(l/g)d_1$ in $\gamma$.
Here $w_0=l/g$ is coprime to $g$, and
\begin{equation*}
       \sqrt{w_0}\,\sigma_{\mathfrak a}
        =\begin{pmatrix}a w_0&b\\l(c/g)& w_0d_1\end{pmatrix},
        \qquad \det(\sqrt{w_0}\,\sigma_{\mathfrak a})=w_0 .
\end{equation*}
This is an Atkin--Lehner matrix for the exact divisor $w_0$.
Any two such matrices differ by left multiplication by an
element of $\Gamma_0(l)$, as one sees by multiplying the
first by the inverse of the second. Hence for a primitive
cusp form with trivial character the coefficients in
\eqref{eq:vor} are again $\lambda_f(|n|)$ times fixed unit
scalars independent of $a$. Since $a w_0 d_1\equiv1\bmod c$,
the phase is
\begin{equation}\label{eq:atkin}
             e\left(-\frac{\ol{a(l/g)}\,n}{c}\right).
\end{equation}
Compare Assing and Corbett~\cite[Corollary 6.3]{assingcorbett}
and, for cusps represented with denominator dividing the
level, their Proposition~5.4.

Whenever we apply \eqref{eq:transform} we cut the dual series
into smooth intervals $|n|\asymp \rho M^*$. Multiplication of
$\mathcal H_f^\pm(\rho t)$ by a fixed cutoff in $t\asymp1$
and Fourier inversion give common weights of the form
$\Phi(t)e(\zeta t)$, with the bound in \eqref{eq:transform}
times $(1+|\zeta|)^{-A}$ for the integrating coefficients.
This holds with $M^*$ replaced by any comparable common
length. Minkowski's inequality puts the integral outside
the square root of the entire spectral sum. At each frequency
the sequence entering the large sieve is then independent
of the form. We use the same separation on products of
compact intervals, also with Mellin inversion in positive
variables. The polynomial dependence on the smoothness bounds
is harmless by fixing the required decay exponent in each
outer integral after treating the inner ones.

\subsection{Poles and a divisor sum}

When we transform a product of two polynomials, a residue
from one of them leaves the other to be estimated. We need
both the dependence of the residue on the conductor and a
second moment over the primitive characters of that conductor.

\begin{lemma}\label{lem:poles}
For \eqref{eq:chiconv}, the pole term vanishes unless $h\mid c$.
For $1\ll M\le x^{O(1)}$, $h,c\le x^{O(1)}$ and real $t$
with $1+|t|\asymp T$ we have
\begin{equation}\label{eq:poles}
      |\cR_f(M,a/c)|\prec_A M\frac{\sqrt h}{c}T^{-A}
                                         \qquad(A>0).
\end{equation}
For each real $t$ and $M>0$,
\begin{equation}\label{eq:chi2}
 \sum_{\chi\bmod h}^{*}|\cS_{\chi,t}(M,0)|^2\prec M^2+hM .
\end{equation}
The bound \eqref{eq:chi2} still holds on multiplying the
summand of index $m$ in $\cS_{\chi,t}$ by any $A_m$ independent
of $\chi$ with $|A_m|\le1$.
For arbitrary complex $A_m$ on $m\asymp M$, independent of
$\chi$, we also have
\begin{equation}\label{eq:chiweighted}
 \sum_{\chi\bmod h}^{*}
     \left|\sum_m A_m\lambda_{\chi,t}(m)\right|^2
       \prec (M+h\sqrt M)\|A\|_2^2 .
\end{equation}
\end{lemma}
\begin{proof}
Expand the additive Dirichlet series by \eqref{eq:chiconv},
grouping the variables modulo $hc$. This expresses it in
terms of Hurwitz zeta functions. At the pole coming from
the second variable the mean of
$\ol\chi(b)e(a r b/c)$ in $b$ occurs with the first variable
$r$ fixed. This mean vanishes unless $c/(c,r)=h$, by
primitivity and the Gauss sum. Thus $r=(c/h)u$ with $(u,h)=1$,
and the mean is $\tau(\ol\chi)\chi(au)/h$, where
$\tau(\ol\chi)$ is the Gauss sum. Thus at $s=1+it$ the
residue of the Dirichlet series, for $t\ne0$ and $h\mid c$, is
\begin{equation*}
 \frac{\tau(\ol\chi)}h\,\chi(a)\chi(c/h)
       (c/h)^{-1-2it}L(1+2it,\chi^2).
\end{equation*}
For real $t$ the factor preceding the $L$-function has modulus
at most $\sqrt h/c$. At $s=1-it$ replace $\chi,t$ by $\ol\chi,-t$.
Multiplying by $M^{1\pm it}\wt\Psi(1\pm it)$ gives
\eqref{eq:poles} for $|t|\ge1/\log x$ by Mellin decay
and the bound for $L$ on $\Re s=1$.

Assume $h\mid c$ and $\log x\ge8$, treating bounded $x$ by
continuity. Integration on $|s-1|=3/\log x$ shows that the sum
of the residues is holomorphic for $|t|\le2/\log x$, even at
$t=0$ where a double pole may occur. For real $\chi$, $\chi^2$
is principal even if $h>1$. On $|t|=2/\log x$ both $M^{\pm it}$
and $(c/h)^{\pm2it}$ are $O(1)$ since $|\log M|+\log(c/h)\ll\log x$.
For $w=1\pm2it$ and $Y=x^B\ge h^2$ with $B$ fixed we have
$\Re w\ge1/2$ and $Y^{1-\Re w}\ll1$. Thus the first $Y$ terms of
$L(w,\chi^2)$ contribute $O(\log x)$. By periodicity the tail
after subtracting the mean is $O(hY^{-\Re w})$, and the mean
contributes $O(1/|w-1|)$ by continuation. The maximum principle
gives \eqref{eq:poles} for real $|t|\le2/\log x$.

For \eqref{eq:chi2} we may suppose $M\gg1$, since otherwise
the sum is empty. Decompose the two variables in
\eqref{eq:chiconv} into dyadic intervals. On each box extend
the character average to all characters and use orthogonality.
We may now take absolute values, so the factors $A_m$ cost
nothing. In the resulting congruence $a_1 b_2\equiv a_2 b_1\bmod h$ both
products are $O(M)$. Each pair of products has at most a
divisor power of representations. The result is
$\prec hM(1+M/h)$.

For \eqref{eq:chiweighted} split $ab\asymp M$ into dyadic boxes
$a\asymp A_0$, $b\asymp B_0$. Take $A_0\le B_0$ by interchanging
the variables and replacing $\chi,t$ by $\ol\chi,-t$ if necessary.
Cauchy's inequality in $a$ and orthogonality of all characters
in the $b$ sum give the bound
\begin{equation*}
 \ll A_0(B_0+h)\sum_{a,b}|A_{ab}|^2
      \prec (M+h\sqrt M)\|A\|_2^2
\end{equation*}
on this box, since a residue class contains $O(1+B_0/h)$
values of $b$. This suffices by Cauchy's inequality over the boxes.
\end{proof}

We shall need one estimate for $h=1$. Write
$\tau_{it}(n)=\sum_{rs=n}(s/r)^{it}$. If $|\xi_j|\le1$,
$(a,c)=1$ and $J,N\gg1$, then
\begin{equation}\label{eq:hyp}
 \left|\sum_{\substack{1\le j\le J\\(j,c)=1}}\xi_j
          \sum_n\Psi(n/N)\tau_{it}(n)e(a\ol j n/c)\right|
 \prec \frac{NJ}{c}+\sqrt{T N c J}+T J\sqrt N ,
 \quad T=1+|t|.
\end{equation}
Split at $r\le s$ and consider $r\asymp R_0\ll\sqrt N$
in that half. The frequency $z\equiv a r\ol j\bmod c$,
$|z|\le c/2$, is zero only for $c\mid r$, giving the first
term. For $|z|\asymp K>0$ the sum over $s$ is
$\ll\min(N/R_0,T c/K)$ by partial summation. For fixed $r$
the number of pairs $z,j$ is $\prec1+KJ/c$, by counting
the nonzero products $zj\equiv ar\bmod c$ and their divisors. Using $N/R_0$ for the first part of the count
and $Tc/K$ for the second gives $\prec N+T J R_0$. Counting instead $z,j$ first gives
$O(KJ(1+R_0/c))$ triples and a bound $O(T c J+T J R_0)$.
Since $\min(N,TcJ)\le\sqrt{TNcJ}$, summing the dyadic
intervals gives \eqref{eq:hyp} for this half. Interchanging
$r,s$ and replacing $t$ by $-t$ treats $r>s$.

\section{A large sieve with a fixed divisor of the level}\label{sec:switch}

We now average over the levels $L_1s$, with $L_1$ fixed.
The change of level at infinity follows Deshouillers and
Iwaniec~\cite[Theorem~6]{di} and
Drappeau~\cite[Lemma~4.9]{drappeau}.
For an average over levels on the exceptional spectrum with
a single polynomial whose phase depends on the level, see
Pascadi~\cite[Theorem~4.1]{pascadifractions}. Here we need
the mean square of a product of two polynomials.
The second polynomial will contain a sum of additive twists
whose denominator divides $L_1$. The independence of these
twists from $s$ allows us to change the level.

Let $L_1$ be a positive integer, $C$ a squarefree divisor with
$(C,L_1/C)=1$, and $\alpha$ an integer prime to $C$. Take
$U,V,R,J\gg1$. Let $\psi,\Phi$ be smooth functions of fixed
compact support in $(0,\infty)$. Fix a sequence
$|\xi_j|\le1$ independent of $s$, and put
\begin{equation}\label{eq:beta}
 \beta_n=\ind_{(n,C)=1}\Phi(n/V)
       \sum_{\substack{1\le j\le J\\(j,C)=1}}
              \xi_j e(\alpha\ol j n/C).
\end{equation}
For $C=1$ the phases are one. We may reverse the sign of
$\alpha$. Put
\begin{align}
 Q=L_1R,\qquad X&=UV/Q, \notag\\
 \cB_0(U,V)&=1+\frac{C^{3/4}}{\sqrt R}+\frac J{\sqrt C}
        +\frac{R+C+\sqrt R J}{U}
        +\frac{R(C+J)}{V}
        +\frac{RJ}{C^2}\left(1+\frac C U\right).
                                                    \label{eq:cost}
\end{align}

\begin{theorem}\label{thm:switch}
Let $T_0\ge1$ and write $q=L_1s$. Summing over Maass newforms
of level $l$ with $|\kappa_f|\le T_0$, we have
\begin{align}
 &\sum_{s\sim R}\frac1q\sum_{l\mid q}\sum_{f\ {\rm new}(l)}
 \left|\sum_m\psi(m/U)\lambda_f(m)
             \sum_n\beta_n\lambda_f(n)\right|^2 \notag\\
 &\qquad\prec T_0^{O(1)}
         \big(R U\|\beta\|_2^2+X U V J\cB_0(U,V)\big).
                                                      \label{eq:ls}
\end{align}
The constants depend polynomially on the smoothness parameters.
The factor $L_1/C$ may have repeated prime factors. We also have
\begin{equation}\label{eq:betanorm}
     \|\beta\|_2^2\ll VJ\min\big(J,(1+C/V)(1+J/C)\big).
\end{equation}
\end{theorem}

To prove \eqref{eq:ls} we interchange
$s$ with the complementary divisor of the geometric modulus.
On returning to the spectrum, we combine a divisor from the
Hecke relation with the frequencies $j$. The size of this
divisor will determine whether we apply the large sieve to
the original polynomials or to their Vorono\"i transforms.

\subsection{Changing the level}

The two applications of the Kuznetsov formula introduce a
Bessel transform and then its inverse with a smooth cutoff.
With $\mathcal J_t$ as in Section~\ref{sec:spectral}, put
\begin{equation*}
 H(t)=e^{-t^2/T_0^2}\prod_{i=0}^{20}(t^2+(i+1/2)^2),\qquad
 K_H(z)=\int_{\R}\mathcal J_t(z)H(t)t\tanh(\pi t)
                                  \frac{\dd t}{2\pi^2}.
\end{equation*}
We use positivity in the first formula, since $H(t)\gg1$
for real $|t|\le T_0$ and for all exceptional parameters.
In the second formula we take absolute values of the transforms.
For a smooth weight
$W$ of fixed compact support in $(0,\infty)$ the transforms of
$W(z/Z)K_H(z)$ in the geometric Kuznetsov formula for indices
of the same sign satisfy, on the block $T$,
\begin{equation}\label{eq:back}
 \ll_A T_0^{O_A(1)}\, Z^{-1}\min(1,Z^{10})
             \left(1+\frac{T^2}{\max(1,Z)}\right)^{-A}
                           \qquad(A>0).
\end{equation}
Here fixed derivative bounds for $W$ enter polynomially.

To prove this, let $\partial=z\partial_z$ and
$\mathcal L_0=\partial^2+z^2$. For $Z\le1$ shift the contour
in the $J_{2it}$ term to $\Im t=-10$ and use the opposite
shift in the other term. The polynomial in $H$ cancels the
crossed poles. The series for $J_\nu$ and Stirling's formula
give $O(T_0^{O_i(1)}Z^{20})$ for $\partial^i K_H$ on this
support. For $Z\ge1$ use the Bessel equation. If $F$ is a
Bessel solution of order $\nu$ then $v=\sqrt z F(z)$ satisfies
\begin{equation*}
 v''+p(z)v=0,\qquad p(z)=1+(1/4-\nu^2)/z^2 .
\end{equation*}
For $F=\mathcal J_t$ with $t$ real or exceptional,
we have $1/4-\nu^2>0$ and
\begin{equation*}
  \frac{\dd}{\dd z}\left(|v|^2+\frac{|v'|^2}{p}\right)
      =-\frac{p'}{p^2}|v'|^2\ge0.
\end{equation*}
For each fixed $t$ the leading terms in the asymptotic
expansions of the two Bessel functions give
$v=-2\sqrt{2\pi}\sin(z-\pi/4)+O_t(z^{-1})$, with the
corresponding expansion for $v'$. In particular the limiting
value of the energy is independent of $t$. The bound at $t=0$
follows by continuity. Thus
$|\mathcal J_t(z)|\ll z^{-1/2}$, and for $z\asymp Z\gg1$,
\begin{equation*}
       |\partial^i\mathcal J_t(z)|
           \ll_i (1+|t|+Z)^i Z^{-1/2}.
\end{equation*}
For $J_{j-1}$ with $j\ge2$ and $j-1\le z/2$, we have
$p\ge3/4$ and $p'>0$. The same bound follows from
$(|v'|^2+p|v|^2)'=p'|v|^2$. Otherwise use $|J_{j-1}(z)|\le1$.
In the inverse transforms we integrate by parts using
$\mathcal L_0$, which is symmetric for $\dd z/z$ and acts on
the Bessel kernel by the square of its order. Transferring it $i$ times to the test gives the bound
\begin{equation*}
        \ll_i T_0^{O_i(1)} Z^{i-1/2}\quad (Z\ge1)
\end{equation*}
for the differentiated test. In the original integral
one application to $W\mathcal J_t$ gives the eigenvalue term,
$(\partial^2W)\mathcal J_t$ and $2(\partial W)\partial\mathcal J_t$.
Iterating, commute $\mathcal L_0$ past powers of $\partial$
using $[\partial,z^2]=2z^2$. A term $z^{2a}\partial^b\mathcal J_t$
has $2a+b\le i$ after $i$ applications. Thus for $T^2>Z\ge1$
each integration by parts gains $Z/T^2$. For holomorphic orders
$\gg Z$ one further integration covers the loss $Z^{1/2}$
from the trivial bound for $J_{j-1}$. For $Z\le1$ use the
shifted contour bound and $|\mathcal J_t(z)|\ll z^{-1/2}$,
integrating by parts for $T\gg1$. This proves \eqref{eq:back}.

\begin{proof}[Proof of Theorem~\ref{thm:switch}]
The second bound in \eqref{eq:betanorm} follows by dropping
the coprimality condition after squaring, covering by complete
periods, and using the multiplicity $O(1+J/C)$. The first bound
is immediate. For \eqref{eq:ls}, it suffices to prove
\begin{equation}\label{eq:lsone}
 \sum_{s\sim R}\sum_{\substack{u\ {\rm Maass}(q)\\
                              |\kappa_u|\le T_0}}
 \left|\sum_{m,n}\psi(m/U)\beta_n r_u(mn)\right|^2
 \prec T_0^{O(1)}
       \big(R U\|\beta\|_2^2+X U V J\cB_0(U,V)\big).
\end{equation}
Indeed, insert
\begin{equation*}
 \lambda_f(m)\lambda_f(n)=
   \sum_{\substack{h\mid(m,n)\\(h,l)=1}}\lambda_f(mn/h^2)
\end{equation*}
and take the triangle inequality in $h$ in the square root
of \eqref{eq:ls}.
For fixed $h$ we can drop the restriction $(h,l)=1$ in this
nonnegative moment. Now apply \eqref{eq:lift} and \eqref{eq:lsone}
with $U/h,V/h$ and $\beta_{h\cdot}$, which vanishes unless
$(h,C)=1$. In that case the new numerator $\alpha h$ is
still a unit modulo $C$. In the first term use Cauchy's inequality and
\begin{equation*}
 \left(\sum_{h\ll V}\frac{\|\beta_{h\cdot}\|_2}{\sqrt h}\right)^2
 \ll \log(2+V)\sum_n\tau(n)|\beta_n|^2 \prec \|\beta\|_2^2 .
\end{equation*}
In the second use $\cB_0(U/h,V/h)\le h\cB_0(U,V)$ and
$\sum_h h^{-3/2}\ll1$.

Majorize the $s$-interval by a nonnegative smooth weight
$W_0(s/R)$ and the spectrum by a constant times $H(t)$,
including the nonnegative continuous contribution. We use
Young~\cite[(10.1)]{young} with the Eisenstein series attached
to the cusps. At infinity we may interchange the two indices
in his formula to agree with \eqref{eq:kuzpair}, since the
Kloosterman sum for the trivial character is symmetric.
His coefficients are $\sqrt\pi\,r_u(n)$ and his kernel is
$2\pi K_H$ by the evenness of $H$. Dividing
the formula by $2\pi$ gives the kernel above and spectral
weights $H(t)/2$ and $H(t)\dd t/(8\pi)$ for the discrete
and continuous spectra respectively.
The diagonal $mn=m'n'$ is
$\prec T_0^{O(1)}R U\|\beta\|_2^2$ by the divisor bound. Write
the moduli on the geometric side as
\begin{equation*}
        L_1 s d=q_0 s,\qquad q_0=L_1 d.
\end{equation*}
For fixed $d$ the variable $s$ runs through all positive
integers. Thus the geometric moduli run through every multiple
of $q_0$ once, also when $(s,d)>1$. Since $\beta_n$ is
independent of $s$, we obtain the
full sum over geometric moduli at level $q_0$ with test
\begin{equation*}
   K_H(z)W_0\left(\frac{4\pi\sqrt{mnm'n'}}{q_0 R z}\right),
   \qquad z=\frac{4\pi\sqrt{mnm'n'}}{q_0s}\asymp Z=\frac Xd .
\end{equation*}
Insert a cutoff in $z/Z$ and separate $m/U,n/V,m'/U,n'/V$
by Mellin inversion, retaining the smooth cutoffs on both
pairs. Derivatives in $z/Z$ of the resulting weights multiplying
$K_H$ have rapid decay in the four Mellin frequencies. We now
use the geometric Kuznetsov formula at $\infty,\infty$ with
the pairing \eqref{eq:kuzpair}. In this direction the formula
includes the holomorphic spectrum and has no diagonal term,
as in Blomer and Khan~\cite[(3.19)--(3.20)]{blomer} with
the Eisenstein indexing corrected as in Blomer~\cite[p.~10]{blomercorr}.
The level $q_0$ need not be squarefree.
Apply \eqref{eq:back} and use $2|z_1z_2|\le |z_1|^2+|z_2|^2$
for the two polynomials in the spectral sum. The new factors
in $\psi$ and $\Phi$ are imaginary powers of their arguments.
Each derivative costs at most a polynomial
in the Mellin frequencies, absorbed by the decay just noted.

The remaining assertion, for each spectral block at $q_0$, is
\begin{equation}\label{eq:rev}
 \frac1{ZUVJ}\sum_{u\in\cB(q_0,T)}
 \left|\sum_{m,n}\psi(m/U)\beta_n r_u(mn)\right|^2
 \prec (C,d)\cB_0(U,V)(1+T^2/Z)^2 .
\end{equation}
To see that this suffices, note that for $Z<1$ the last
factor costs at most $Z^{-2}(1+T^2)^2$. In \eqref{eq:back}
we therefore retain a factor $Z^8$ after cancelling $Z^{-1}$
against the normalization in \eqref{eq:rev}. For $Z\ge1$ the
sum over blocks with $T^2\le Z$ costs at most a logarithm.
The remaining blocks are summable by \eqref{eq:back}.
This gives the required bound in \eqref{eq:lsone}, since
\begin{equation*}
    \sum_{d\ge1}(C,d)\min(1,(X/d)^8)
     \le\sum_{e\mid C}e\sum_{n\ge1}\min(1,(X/(en))^8)
     \prec X .
\end{equation*}
For $d$ larger than any sufficiently large fixed power of $x$
one can sum absolutely in the original formula using the
small-argument bound on $K_H$ and the trivial bound on the
Kloosterman sum. Spectral parameters beyond a sufficiently
large power of $x$ are also negligible by \eqref{eq:back}
and \eqref{eq:dils} with $x$ replaced by $xT$ on each
omitted block. In proving \eqref{eq:rev} write
\begin{equation*}
                   \omega=T^2/Z,\qquad q_0 Z=UV/R.
\end{equation*}
We keep the power of $1+\omega$ explicit.

\subsection*{Separating the two indices}

We apply \eqref{eq:oldforms} of Lemma~\ref{lem:oldforms} to the sum in \eqref{eq:rev}.
Fix $l\mid q_0$, write $q_0=l m_0$,
and fix $\delta\mid m_0$. We need to separate
$\ind_{\delta\mid mn}\lambda_f(mn/\delta)$ in $m,n$.
At a prime $p$ put $v_p(\delta)=i$, $\lambda=\lambda_f(p)$,
$\epsilon_p=\ind_{p\nmid l}$, and
\begin{equation*}
    L_p(y)=(1-\lambda y+\epsilon_p y^2)^{-1},\qquad
    P_i(y,z)=\sum_{u+v=i}y^u z^v,
\end{equation*}
with $P_i=0$ for negative $i$. For $p\nmid C$ we have
\begin{equation}\label{eq:local}
 \sum_{u+v\ge i}\lambda_f(p^{u+v-i})y^u z^v
     =L_p(y)L_p(z)
       \begin{cases}
          1-\epsilon_p yz,&i=0,\\
          P_i-\lambda yz P_{i-1}+\epsilon_p y^2z^2 P_{i-2},
                         &i>0 .
       \end{cases}
\end{equation}
The series on the left equals
$(y^{i+1}L_p(y)-z^{i+1}L_p(z))/(y-z)$.
For $p\mid C$ we have $v=0$ by the support of \eqref{eq:beta},
so the series is $y^i L_p(y)$. We may keep this restriction on
$n$, or write the series as
\begin{equation}\label{eq:release}
      L_p(y)L_p(z)\,y^i(1-\lambda z+\epsilon_p z^2)
\end{equation}
and sum over all $n$ in the resulting polynomial.

The factors $1-yz$ at primes outside $q_0$ give a single
variable $H$ with coefficient $\mu(H)$, $(H,q_0)=1$.
Split $H$ into dyadic intervals $H\sim D_H$, $D_H\ge1$.
Put $D_*=\sqrt R/C^{1/4}$. This choice balances
$R/D_H^3$ from the original sums with $D_H C/R$
from the transformed sums.
For $D_H\ge D_*$ keep $(n,C)=1$, and for $D_H<D_*$
use \eqref{eq:release}. Fix a monomial in the polynomial factors
at the remaining primes, writing $a,b$ for the corresponding
divisors of the original $m,n$. There are $\prec1$ choices
for this monomial by the divisor bound. In particular
$\delta\mid ab$. Put
\begin{equation*}
 E=ab/\delta,\qquad B=(b,C),\qquad c=C/B.
\end{equation*}
Denote by $d_0$ the product of the primes $p\nmid l$ which
supply a factor $\lambda_f(p)$ in the monomial. The square
of its coefficient is $\prec d_0^\theta$, and we have
\begin{equation}\label{eq:localcost}
       B\mid E,\qquad d_0\mid (E,b,m_0),\qquad (c,d_0)=1 .
\end{equation}
Indeed a factor $\lambda_f(p)$ in \eqref{eq:local} costs one
additional power of $p$ in $ab$ and occurs only if $p\mid b$.
In \eqref{eq:release} the full power $p^i$ from $\delta$ is
already in $a$, so every $p\mid B$ divides $E$. In the
other range $B=1$ and $d_0\mid a$, since every term with
$\lambda_f(p)$ then contains $yz$.

The original indices are now $aHm$ and $bHn$. The two
polynomials with primitive coefficients have lengths
\begin{equation*}
 M=U/(aD_H),\qquad N=V/(bD_H).
\end{equation*}
The phase on the second is $e(\alpha' H\ol j n/c)$ with
$\alpha'=\alpha b/B$, a unit modulo $c$ since $C$ is squarefree.
Separating $H/D_H$
in the two smooth weights, it suffices to estimate
\begin{equation}\label{eq:localpair}
 \sum_{\substack{H\sim D_H\\(H,q_0)=1}}\eta_H
     \sum_m \Psi_1(m/M)\lambda_f(m)
     \sum_n \Psi_2(n/N)\lambda_f(n)
       \sum_{\substack{j\le J\\(j,C)=1}}
         \xi_j e(\alpha' H\ol j n/c),
\end{equation}
where $|\eta_H|\le1$, and $(n,C)=1$ is imposed in the range
$D_H\ge D_*$. Empty sums can be discarded, so $M,N\gg1$
before either transformation. The weights are independent of $f$
and common to all the indices $H,j$. The remaining monomial
coefficient can depend on $f$ but is independent of $H,j$.
We bound its square by $\prec d_0^\theta$ before summing
over the forms. Thus the prefactor of the moment with weight
$|b_f|^2$, after the normalization in \eqref{eq:rev}, is
\begin{equation}\label{eq:pref}
                      \frac{\delta d_0^\theta}{q_0 Z U V J}.
\end{equation}
For both ranges of $D_H$ we shall use, with $H_i,j_i$ in
the ranges of \eqref{eq:localpair} and any $c\mid C$,
\begin{equation}\label{eq:pair}
  \#\{(H_1,j_1,H_2,j_2): H_1j_2\equiv H_2j_1\bmod c\}
                    \prec D_H J(1+D_H J/c).
\end{equation}
For each of the $O(D_H J)$ possible values of the
first product, there are $O(1+D_H J/c)$ choices of the second.
Each product has at most a divisor factor of representations.

\subsection*{The range $D_H\ge D_*$}

Keep the restriction $(n,C)=1$. In \eqref{eq:localpair} sum
over $H,j$ inside the second polynomial. Its squared coefficient
norm is
\begin{equation*}
  \prec\min\big((N+C)D_H J(1+D_H J/C),\ D_H(V/b+C)J(1+J/C)\big).
\end{equation*}
For the first bound apply orthogonality on complete periods and
\eqref{eq:pair}. For the second put
$F(m)=\sum_{j\le J,\,(j,C)=1}\xi_j e(\alpha'\ol j m/C)$,
since $(b,C)=1$. Cauchy's inequality gives
\begin{equation*}
 \sum_{n\asymp N}\left|\sum_H\eta_H F(Hn)\right|^2
 \ll D_H\sum_{m\asymp V/b}\tau(m)|F(m)|^2 .
\end{equation*}
Now apply orthogonality in $m$ modulo $C$.

Apply \eqref{eq:product} at $\infty$ with multiplier
$(lT^2+MN)M$. Including \eqref{eq:pref} gives the bound
\begin{equation*}
 \prec\frac{d_0^\theta}{E}\left(\frac{\omega}{m_0}
      +\frac{R}{abD_H^2}\right)
 \min\left\{\left(\frac1{D_H}+\frac{bC}{V}\right)
            \left(1+\frac{D_H J}{C}\right),
       \left(1+\frac{bC}{V}\right)\left(1+\frac J C\right)\right\}.
\end{equation*}
Now $bd_0^\theta\le E m_0$ since $d_0\mid a$ and
$\delta\mid m_0$, and $bd_0^\theta\le Eab$ as well.
Thus we obtain
\begin{equation*}
 \prec\left(\omega+\frac R{D_H^2}\right)
 \min\left\{\left(\frac1{D_H}+\frac J C\right)
                   \left(1+\frac{CD_H}V\right),
             \left(1+\frac J C\right)\left(1+\frac C V\right)\right\}.
\end{equation*}
For the coefficient of $\omega$ use the second bound,
which is $\ll\cB_0(U,V)$ on expanding the product. For the
coefficient of $R/D_H^2$ use the first bound to get
\begin{equation*}
      \frac R{D_H^3}+\frac{RJ}{D_H^2 C}
          +\frac{R C}{D_H^2 V}+\frac{R J}{D_H V}
      \ll \frac{C^{3/4}}{\sqrt R}+\frac{J}{\sqrt C}
                         +\frac{R(C+J)}V ,
\end{equation*}
since $D_H\ge\max(1,D_*)$. This gives \eqref{eq:rev} in this range.

\subsection*{The range $D_H<D_*$}

With the restriction on $n$ removed, apply Lemma~\ref{lem:vor} to both
polynomials for each pair $H,j$. First treat the product of
the two dual sums. Write
\begin{equation}\label{eq:dualdata}
 g=(c,l),\qquad v=c/g,\qquad k=(g,l/g),\qquad
 M^*=\frac{lT^2}M,\qquad N^*=\frac{l v c T^2}{kN}.
\end{equation}
In the first dual polynomial the coefficients are
$\lambda_f(m)$ up to a unit scalar. The second has coefficients
at cusps of type $g$. To use \eqref{eq:pair} again we must
choose compatible scaling matrices for the numerators in each
cusp class.

Let $A\equiv\alpha' H\ol j\bmod c$ and choose a matrix with
left column $(A,c)^{\mathsf t}$ and bottom right entry
$D_A\equiv\ol A\bmod c$. Two such cusps are equivalent if
and only if $D_A$ is the same modulo $k$. In each class
choose a common lift of this residue to a residue modulo
$l/g$. The Chinese remainder theorem allows us to take $D_A$
in this residue class while keeping $D_A\equiv\ol A\bmod c$,
since $(c,l/g)=k$. With these choices the
matrices in one class agree up to left translation by
$\Gamma_0(l)$, as is seen from the bottom left entry
$c(D_A-D_{A'})$ of one matrix times the inverse of another.
Within each class the coefficients are therefore common.
Since $w_0=l/(gk)$, the difference of the frequencies is
\begin{equation*}
 -\frac{D_A-D_{A'}}{cw_0}
 =-\frac{k}{c}\frac{D_A-D_{A'}}{l/g}\in\frac{k}{c}\Z .
\end{equation*}
Equality of the frequencies modulo one forces
$D_A\equiv D_{A'}\pmod c$, hence $A\equiv A'\pmod c$.
Consequently, on an interval $|n|\asymp N_1$ the
squared norm of the coefficients from the phases, summed
over all classes, is
\begin{equation*}
                      \prec(N_1+c/k)D_H J(1+D_H J/c).
\end{equation*}
Orthogonality over intervals of length $c/k$ in each
class leaves only pairs with the same numerator modulo $c$.
Summing over the classes counts each such pair once, so
\eqref{eq:pair} applies without a further factor for the
number of cusps.

Separate the smooth transforms on lengths
$M_1=\rho_1 M^*$ and $N_1=\rho_2 N^*$. With
$\rho_1,\rho_2\le1$, before the transform weights, the large
sieve of Lemma~\ref{lem:product} gives
\begin{equation*}
        \prec k(lT^2+kM_1 N_1)M_1
                        (N_1+c/k)D_H J(1+D_H J/c) .
\end{equation*}
After the transform weights the same bound holds with
$M_1,N_1$ replaced by $M^*,N^*$, apart from the common
prefactor $MN/(M^*N^*)$ and arbitrarily small powers of $x$.
On the exceptional spectrum let $r=\rho_1\rho_2$ and
$z=kM^*N^*/l$. The squared cost $r^{-\theta_f}$ is allowed
up to $\max(1,1/(rz))^{\theta_f}$ by the lemma. The excess
is absorbed since
\begin{equation*}
       (1+rz)\min(r^{-\theta},\max(1,z)^\theta)\ll1+z.
\end{equation*}
If either $\rho_i>1$, put $r=\rho_1\rho_2$ as before and
$r_+=\max(1,\rho_1)\max(1,\rho_2)$. The squared cost is now
$\ll r^{-\theta_f}r_+^{\theta_f-2A}$ up to arbitrarily small
powers of $x$. For $r\le1$ the preceding argument applies
to $1+rz$, and for $r>1$ each length factor increases by at
most $r_+$. Thus the long intervals are summable, and only
logarithmically many short intervals are nonempty. We may
first truncate the lengths at a sufficiently large power
of $x$. For each omitted pair of blocks, \eqref{eq:transform}
and Lemma~\ref{lem:product} at the enlarged scale
$x(1+M_1+N_1)$ give arbitrary power decay in the larger
of $\rho_1,\rho_2$.

To include the two normalization factors $MN/(M^*N^*)$ and
\eqref{eq:pref}, use \eqref{eq:dualdata} in the form
\begin{equation*}
 \frac{c}{kN^*}=\frac{m_0R}{\omega b v U D_H},\qquad
 \frac{kM^*N^*}{lT^2}=\frac{\omega v c a b D_H^2}{m_0R}.
\end{equation*}
The resulting bound is
\begin{equation}\label{eq:dualalgebra}
 \prec\frac{k d_0^\theta}{E m_0 D_H}
   \left(1+\frac{D_H J}c\right)
   \left(\omega+\frac{m_0 R}{b v U D_H}\right)
   \left(1+\frac{\omega v c a b D_H^2}{m_0 R}\right).
\end{equation}
Since $k\mid C$, $k^2\mid l\mid L_1d$ and $C$ occurs to the
first power at each of its primes in $L_1$, we have $k\mid(C,d)$.
Also $v d_0\mid m_0$, since $v\mid C$, $(v,l)=1$ and
$(c,d_0)=1$.

For completeness, expand the last two parentheses in
\eqref{eq:dualalgebra}. Use $1+D_HJ/c\le B(1+D_HJ/C)$ for
the two terms without $c$, and
$c(1+D_HJ/c)\le C+D_HJ$ for the other two. After removing
$k(1+\omega)^2(1+D_HJ/C)$, the four terms are bounded by
\begin{align*}
 &\frac{B d_0^\theta}{E m_0D_H}
   +\frac{B d_0^\theta}{E b v}\frac{R}{U D_H^2}
   +\frac{v\delta d_0^\theta}{m_0^2}\frac{D_H C}{R}
   +\frac{\delta d_0^\theta}{b m_0}\frac{C}{U}\\
 &\qquad\le \frac1{D_H}+\frac{R}{U D_H^2}+\frac{D_H C}R+\frac C U .
\end{align*}
Here $B\mid(E,b)$, $d_0\mid (E,b,m_0)$ by \eqref{eq:localcost},
and $\delta\mid m_0$. Restoring $1+D_HJ/C$, we get
\begin{align*}
 &\left(1+\frac{D_HJ}C\right)
 \left(\frac1{D_H}+\frac R{UD_H^2}+\frac{D_H C}R+\frac C U\right)\\
 &\qquad\ll 1+\frac{R+C}U+\frac{C^{3/4}}{\sqrt R}
       +\frac J{\sqrt C}+\frac{RJ}{CU}+\frac{\sqrt R J}U
       \ll\cB_0(U,V),
\end{align*}
since $1\le D_H<D_*$. This gives \eqref{eq:rev} for the
product of the dual sums.

\subsection*{The polar terms}

Use $h$ for the primitive character conductor, so $l=h^2$.
For each $H,j$ denote the two original sums without
$\eta_H,\xi_j$ by $S_1,S_2$,
their residues by $\cR_1,\cR_2$ and their dual sums by
$S_i^*=S_i-\cR_i$. We use
\begin{equation*}
 S_1 S_2=S_1^* S_2^*+\cR_1 S_2+ S_1^*\cR_2 .
\end{equation*}
Here $|b_f|\prec1$. By Lemma~\ref{lem:poles}, $\cR_2$ vanishes
unless $h\mid c$. Then $h\mid(C,d)$ since $h^2\mid L_1d$
and $(C,L_1/C)=1$ with $C$ squarefree. The squared norm of $S_1^*$ over
characters is $\prec M^2+hM$ by \eqref{eq:chi2} and
\eqref{eq:poles}, subtracting the first pole term when $h=1$.
The sum over $H,j$ by the triangle inequality, integration in
$t$ and \eqref{eq:pref}, with $d_0^\theta$ replaced by $1$
by \eqref{eq:chiconv}, give
\begin{equation*}
 \prec\frac{\delta R}{(UV)^2 J}
             D_H^2(M^2+hM)N^2J^2\frac h{c^2}
 \ll h\,\frac{R J}{C^2}\left(1+\frac C U\right).
\end{equation*}
Here $\delta B^2\le ab^2$ by $B\mid E$ and $B\mid b$, so
\begin{equation*}
 \frac{\delta B^2}{a^2b^2D_H^2}\left(1+\frac{h aD_H}{U}\right)
 \le\frac1{aD_H^2}+\frac h{UD_H}\ll 1+\frac CU.
\end{equation*}
The integration costs a bounded factor by the arbitrary decay
in $T$ in \eqref{eq:poles}.

Finally, $\cR_1$ vanishes unless $h=1$. Use \eqref{eq:hyp}
for $S_2$, setting $\xi_j=0$ when $(j,C)>1$, and sum
trivially over $H$. The powers of $T$ are absorbed by
\eqref{eq:poles}. The resulting bound is
\begin{equation*}
 \prec\frac{\delta R}{(UV)^2 J}D_H^2 M^2
         \left(\frac{N^2 J^2}{c^2}+NcJ+J^2 N\right)
   \ll\frac{RJ}{C^2}+\frac{R(C+J)}V .
\end{equation*}
The first term uses the same bound for $\delta B^2$,
and the other two use $\delta\le ab$ and $a,D_H\ge1$.
This finishes \eqref{eq:rev}, and therefore proves the theorem.
\end{proof}

\subsection{One arbitrary sequence}

The congruence retained in Section~\ref{sec:fractions} will
introduce a sum of additive twists in the first polynomial.
We retain the squared norm of these coefficients throughout,
including the contribution of the poles.

\begin{proposition}\label{prop:arb}
Take $J=1$ in \eqref{eq:beta}. Let $|A_m|\le1$ be supported
on $m\asymp U$, independently of $s$. Put
\begin{align*}
 \Delta&=\frac{\|A\|_2^2}{U},\\
 \cB_1&=\Delta\left(1+\frac{CU}V\right)
        +\frac R{C^2}\min\left(C\Delta,1+\frac CU,
                             \Delta+C\sqrt{\frac{\Delta}{U}}\right).
\end{align*}
In the notation of Theorem~\ref{thm:switch} we have
\begin{align}
 &\sum_{s\sim R}\frac1q\sum_{l\mid q}\sum_{f\ {\rm new}(l)}
 \left|\sum_m A_m\lambda_f(m)
             \sum_n\beta_n\lambda_f(n)\right|^2 \notag\\
 &\hspace{45mm}\prec T_0^{O(1)} UV(R\Delta+X\cB_1).
                                                     \label{eq:arb}
\end{align}
\end{proposition}

\begin{proof}
In the proof of Theorem~\ref{thm:switch} replace the first
weight by $A_m$. The diagonal costs
$\prec T_0^{O(1)} R V\|A\|_2^2$ by the divisor bound.
For the moment in \eqref{eq:rev} it suffices to replace
$\cB_0$ by $\cB_1$. Indeed, on dividing both indices by $h$
in the Hecke relation the new value of $\Delta$ is at most
$h\Delta$, and $\cB_1$ increases by a factor at most $h$.
Since $XUV$ decreases by $h^4$, the sum of the square roots
of these contributions costs at most a constant times
$\sum_{h\ge1}h^{-3/2}$. For the diagonal term use
\begin{equation*}
  \left(\sum_h h^{-1/2}\|A_{h\cdot}\|_2\right)^2
    \ll \log(2+U)\sum_m\tau(m)|A_m|^2\prec\|A\|_2^2 .
\end{equation*}
In separating the geometric weight use auxiliary smooth
cutoffs equal to one on the support of $A_m$. The Mellin
factors have modulus one. In truncating the $d$- and $T$-sums
we retain $\|A\|_1^2\ll U\|A\|_2^2$ in the absolute estimates.
For each fixed $B>0$ we choose the truncation exponents
sufficiently large in terms of $B$ to make the discarded tails
$O_B(x^{-B}\Delta)$.

Use \eqref{eq:release} at primes dividing $C$ for all $D_H$.
The first weight in \eqref{eq:localpair} now has modulus
at most a constant times $|A_{a H m}|$. For each $H$ apply
Vorono\"i summation only to the second polynomial. There is
one numerator modulo $c$. On a dual interval of length
$\rho N^*$ in \eqref{eq:dualdata}, Lemma~\ref{lem:product}
and the squared transform factor give, for $\rho\le1$,
\begin{equation*}
 \prec k(lT^2+kM\rho N^*)\|A_{aH\cdot}\|_2^2
                        \rho^{1-\theta}N .
\end{equation*}
We separate the transform as after \eqref{eq:atkin}.
The longer intervals are summable by \eqref{eq:transform}.
By Cauchy's inequality in $H$ and the divisor bound, the
cost in place of $\|A_{aH\cdot}\|_2^2$ is at most
\begin{equation*}
 D_H\sum_{H\sim D_H}\sum_m |A_{a H m}|^2
             \prec D_H U\Delta=aD_H^2 M\Delta .
\end{equation*}
With $J=1$, \eqref{eq:dualdata} gives
\begin{equation*}
 \frac{\delta d_0^\theta}{q_0 Z U V}\,
     k lT^2 N D_H U\Delta
 = k\omega\Delta\,\frac{\delta d_0^\theta}{b m_0},
 \qquad
 \frac{kMN^*}{lT^2}=\frac{vcUb}{Va}.
\end{equation*}
Since $\delta/b=a/E$, the contribution including \eqref{eq:pref} is
\begin{equation*}
 \prec k\omega\Delta\frac{a d_0^\theta}{E m_0}
           \left(1+\frac{v c U b}{V a}\right)
       \ll (C,d)\omega\Delta\left(1+\frac{CU}{V}\right).
\end{equation*}
For the first term use $a/E=\delta/b$, $\delta\mid m_0$
and $d_0\mid b$.
For the second we have
\begin{equation*}
            v\delta d_0\mid a m_0 .
\end{equation*}
At each prime dividing $C$, the exponents in $a$ and $\delta$
are equal by \eqref{eq:release}, and $vd_0\mid m_0$.
Outside $C$ the assertion follows from $v\mid C$,
$\delta\mid m_0$ and \eqref{eq:local}, since every occurrence
of $\lambda_f(p)$ there carries a factor $yz$.
Now $c=C/B$ and $k\mid(C,d)$.

It remains to estimate the product of the first polynomial
and the polar term of the second. By Lemma~\ref{lem:poles}
the conductor $h$ divides $c$, hence $h\mid(C,d)$. In fact each
prime of $h$ divides $C$ and occurs just once in $L_1$, whereas
$h^2=l\mid L_1d$. For each $H$ the sum of squares of the first
polynomial over the primitive characters modulo $h$ is
$\prec hM\|A_{aH\cdot}\|_2^2$ by Cauchy's inequality and
\eqref{eq:chiconv}. The squared polar term is
$\prec_A N^2 h T^{-A}/c^2$. Using Cauchy's inequality in $H$
as above, and \eqref{eq:pref} with $d_0^\theta$ replaced by
one on the continuous spectrum, we obtain after integration
\begin{equation*}
 \prec \frac{\delta R}{(UV)^2}\,D_H U\Delta\,
                 hM\frac{N^2 h}{c^2}
 =\frac{\delta B^2}{ab^2D_H^2}\frac{h^2 R\Delta}{C^2}
 \le (C,d)\frac{R\Delta}{C}.
\end{equation*}
Here $\delta B^2\le ab^2$ by \eqref{eq:localcost} and $h\le C$.
Alternatively, apply the weighted form of \eqref{eq:chi2}.
The calculation for $\cR_2$ above then gives
$\prec(C,d)(R/C^2)(1+C/U)$, using the original first sum.
Finally \eqref{eq:chiweighted} replaces $hM$ in the first
calculation by $M+h\sqrt M$. We may replace $\Delta$ there
by $\Delta_a=\min(\Delta,1/a)$, since
\begin{equation*}
 \sum_{H\sim D_H}\sum_m |A_{aHm}|^2
     \prec \min(U\Delta,D_H M)=U\Delta_a .
\end{equation*}
Thus the same polar contribution is
\begin{equation*}
 \prec \frac{\delta B^2}{ab^2D_H^2}\frac{h R}{C^2}
       \Delta_a\left(1+h\sqrt{\frac{aD_H}{U}}\right)
 \ll (C,d)\frac{R}{C^2}
                    \left(\Delta+C\sqrt{\frac{\Delta}{U}}\right),
\end{equation*}
using $\sqrt a\,\Delta_a\le\sqrt\Delta$.

This proves the required version of \eqref{eq:rev}.
\end{proof}

\section{The mixed moment at two cusps}\label{sec:mixed}

Let $q$ be squarefree and $L\mid q$. Write
\begin{equation*}
 W_L=L^{-1/2}
    \begin{pmatrix}L a&b\\ q c&L d\end{pmatrix},\qquad
 Lad-(q/L)bc=1,
\end{equation*}
and denote by $r_{u,L}$ the coefficient with scaling matrix
$W_L$ at $W_L\infty$. In particular $r_{u,1}=r_u$.
For a newform $f$ of level $l\mid q$ put $L_0=(l,L)$,
$L'=L/L_0$. If $t\mid q/l$, $g=(t,L')$ and $t'=tL'/g^2$, then
with $D_t=\diag(\sqrt t,1/\sqrt t)$,
\begin{equation*}
 D_t W_L D_{t'}^{-1}=
 L_0^{-1/2}\begin{pmatrix}
 gL_0a &(t/g)b\\ (gq/(tL'))c &(L'/g)L_0d
 \end{pmatrix}.
\end{equation*}
Since $tL'/g\mid q/l$, this is an Atkin--Lehner matrix at
level $l$ for $L_0$. Thus $W_L$ permutes the normalized
dilates up to scalars of modulus one, as in K{\i}ral and
Young~\cite[Lemma~2.5]{kiralyoung}. For a Maass basis vector
$u$ above $f$, at either cusp we have
\begin{equation}\label{eq:dilate}
 r_{u,L}(n)=\sum_{\substack{\delta\mid q/l\\\delta\mid n}}
         c_{u,L}(\delta)\lambda_f(n/\delta),\qquad
            |c_{u,L}(\delta)|\prec\sqrt{\delta/q}
               \quad(n>0).
\end{equation}
In the expansion in Section~\ref{sec:spectral} the scalars
on the normalized dilates are $\prec1$, and the coefficient of
the dilate by $\delta$ at $\delta n$ is
$\sqrt{\delta}\,r_f(n)/[\Gamma_0(l):\Gamma_0(q)]^{1/2}$.
A negative index contributes the parity sign.

The square in the dispersion argument gives a difference
$s'h-sh'$, where $s$ and $s'$ divide the spectral level.
Pascadi~\cite[p.~4]{pascadi} pointed out the interest of large
sieve inequalities for sequences with both additive and
multiplicative structure.
Jain~\cite[Lemmas~9--11]{jain} estimated separate fourth moments
on the exceptional spectrum, using Poisson and Vorono\"i
summation for the polynomial supported on such differences.
For a second moment of a single sum on differences of products
see also Pouly~\cite[Theorem~3.1]{poulydiff}.
We use the same two transformations and determine the numerator
of the resulting twist as $s$ varies. This allows us to estimate
the mean square of the product by Theorem~\ref{thm:switch}.

Let $G,S\ge1$, $P=GS$, $\cQ=GS^2$ and take $g\asymp G$,
$s,s'\asymp S$ with $q=gss'$ squarefree. Fix an integer $e\ge1$
and sum only over triples with $(e,q)=1$. We allow any choice
$L\mid q$ for each triple. Let $1\le H\le P$, $1\ll Y\ll SH$,
$U\gg1$. With smooth weights common to the triples put
\begin{align*}
 c_v&=\sum_{s'h-sh'=v}\psi_1(h/H)\psi_2(h'/H),\\
 B_u&=\sum_{m>0}\Psi(m/U) r_u(m),\qquad
 D_{u,e}=\sum_{n>0}\Phi(en/Y)c_{en} r_{u,L}(n).
\end{align*}
Here $\psi_1,\psi_2$ have support away from zero, and $\Psi,\Phi$
have support in $(0,\infty)$. Put
$H_1=\min(S,H)$, $M_H=\max(1,H/S)$ and $J_0=\max(1,S/H)$.

\begin{proposition}\label{prop:mixed}
For $T_0\ge1$ we have
\begin{equation}\label{eq:mixed}
 \frac1{UH^2}\sum_{g,s,s'}\ \sum_{\substack{u\ {\rm Maass}(q)\\
                                    |\kappa_u|\le T_0}}
            |B_uD_{u,e}|^2\prec T_0^{O(1)}\cE ,
\end{equation}
where
\begin{equation*}
 \cE=\frac{M_H Y}{eSH}+\ind_{Y>S}\sqrt G
       \left(\frac{S^{1/4}}{H_1}+\frac{\sqrt S}{H_1^2}\right).
\end{equation*}
Here we take the orthonormal Maass cusp basis obtained in
Section~\ref{sec:spectral} from the dilates of each primitive form.
The dependence on the smoothness parameters is polynomial.
\end{proposition}

\begin{proof}
We suppress powers of $T_0$ and of the smoothness parameters.
For each pair $s,s'$ we have $|c_v|\ll M_H$ by coprimality,
so $\sum_v|c_v|^2\ll M_H H^2$. For later use we record
\begin{equation}\label{eq:energy}
 \frac1{S^2}\sum_{\substack{s,s'\asymp S\\(s,s')=1}}
        \sum_{\substack{|v|\asymp Y\\ e\mid v}}|c_v|^2
              \prec M_H H^2\frac Y{eSH}.
\end{equation}
For $H\ge S$ use $M_H^2 Y/e$. For $H<S$ fix $h,h'$ and write
$d=(h,h')$. There are $O(Y/[d,e])$ possible nonzero differences
and $O(Sd/H)$ pairs $s,s'$ for each. Since
\begin{equation*}
 \sum_{h,h'}(d,e)\ll\sum_{b\mid e}b(H/b)^2\prec H^2 ,
\end{equation*}
where the sum is over the support of the weights, the total
before division by $S^2$ is $\prec SHY/e$.
We shall also use \eqref{eq:energy} with $e=1$.

\subsection*{The first polynomial}

In \eqref{eq:dilate} fix the divisors $\sigma,\delta\mid q/l$
in the two polynomials respectively. The square of the scalar
is $\prec\sigma\delta/q^2$. The resulting weights are
\begin{equation*}
  \Psi(m/U'),\qquad\Phi(n/V_0)c_{e\delta n},\qquad
   U'=U/\sigma,\quad V_0=Y/(e\delta).
\end{equation*}
Both lengths are $\gg1$ for a nonempty sum. If $U'\le\sqrt l$,
take $U_*=U'$ and $a_*=1$. Otherwise apply Lemma~\ref{lem:vor}
with denominator one to the first polynomial. On a dual interval
of length $U_*=\rho_1 l/U'$ the argument of the transform
is $\asymp\rho_1/T^2$ on a spectral block $T$. Thus for
$\rho_1\le1$ the squared scalar is $\prec (U')^2\rho_1^{-\theta}/l$
by \eqref{eq:transform}, up to powers of $T_0$ as above.
The factor at the Fricke cusp has modulus
one. In either case the new length and scalar satisfy
\begin{equation}\label{eq:short}
          U_*|a_*|^2\prec U',\qquad U_*\le\sqrt l ,
\end{equation}
with a factor $\rho_1^{1-\theta}$ in the first bound for
a transformed sum with $\rho_1\le1$. For $\rho_1>1$ the second
bound costs $\rho_1$, absorbed by arbitrary decay in the first.
Throughout, we fix the dyadic intervals for $l,\sigma$ and
take a common comparable $U_*$. Separate the weight on $m/U_*$
as after \eqref{eq:atkin}. This permits the use of
\eqref{eq:short} under an integral with rapidly decreasing
majorants independent of the form.

For $Y\le S$ apply Lemma~\ref{lem:product} at infinity.
Since $1/|b_f|\prec1$, at fixed $q,l,\sigma,\delta$ the cost is
\begin{equation*}
 \prec\frac{\sigma\delta}{\cQ^2}
       (l+U_* V_0)U'\sum_{\substack{v\asymp Y\\e\mid v}}|c_v|^2
 \ll\frac U{\cQ}(1+Y/S)\sum_{\substack{v\asymp Y\\e\mid v}}|c_v|^2 ,
\end{equation*}
using $\delta l\le q$ and $U_*\ll\sqrt{\cQ}\le P$.
The multiplicities for fixed $q$ cost a divisor power.
Now \eqref{eq:energy} proves \eqref{eq:mixed}
in this range.

\subsection*{The choice of the varying factor}

Suppose $Y>S$. For $b=s,s'$ write $r_b=(b,q/l)/(b,\delta)$.
If $r_s>r_{s'}$, interchange $s,s'$ and replace $h,h'$ by
$-h',-h$. This leaves the difference unchanged and gives common
weights on the interchanged terms. In the new order put
\begin{equation*}
 q/l=m_0m_s,\quad m_0\mid gs',\quad m_s\mid s,\quad
 \delta=\delta_0\delta_s,\quad\delta_i\mid m_i,\quad
 r=m_s/\delta_s,\quad R=S/r .
\end{equation*}
Since $r^2\le r_s r_{s'}\le q/l$, \eqref{eq:short} gives
\begin{equation}\label{eq:orient}
                  U_*+R\ll\sqrt{\cQ}/r=\sqrt G S/r .
\end{equation}
This choice avoids any need to save a power of a divisor in
the product of the two coefficients in \eqref{eq:dilate}.

Put $V_0=Y/(e\delta)$. The primitive polynomial from $D_{u,e}$
has weight $\Phi(n/V_0)c_{e\delta n}$. We can assume
$V_0\gg1$. Also $d_0=(\delta_0,s')\ll H$, since
$d_0\mid h'$ in every contributing term and $h'\ne0$.
Poisson summation in $h'\equiv-\ol s e\delta n\bmod s'$ gives
\begin{align}
 \Phi(n/V_0)c_{e\delta n}
 &=\frac{H}{s'}\sum_{j\in\Z}
           e\left(-\frac{j\ol s e\delta n}{s'}\right)F_j(n/V_0),
                                                   \label{eq:poih}\\
 F_j(t)&=\Phi(t)\int_\R\psi_2(u)
     \psi_1\left(\frac{Yt+sHu}{s'H}\right)e(-jHu/s')\dd u .\notag
\end{align}
Each fixed number of derivatives in $t,s/S$ is bounded by
$\ll_A(1+|j|/J_0)^{-A}$ by integration by parts, since
$Y\ll HS$. First take $|j|\ll J_0$. For one sign of $j\ne0$
group by
\begin{equation*}
            C=\frac{s'}{(s',j\delta)},\qquad
            v_0=\frac{s'}{d_0 C},\qquad |j|=v_0 j_1 .
\end{equation*}
Since $s'$ is squarefree and $(s',\delta)=d_0$, we have
$(j_1,C)=1$, $1\le j_1\ll J=J_0/v_0$, and
\begin{equation}\label{eq:JC}
                  J\le J_0,\qquad J\ll C .
\end{equation}
For the second bound of \eqref{eq:JC} use
$J/C=J_0d_0/s'\ll1$, since $d_0\ll\min(H,S)$.
For $j=0$ take $C=J=1$ and a single trivial twist.

Fix $g,s',m_0,\delta_0,C,r,e$. The range of $j_1$ and the
condition $(j_1,C)=1$ are independent of $s/r$.
Insert smooth cutoffs in $t,s/S$ equal to one on the support,
and apply Fourier inversion in these two variables in
\eqref{eq:poih}, retaining the cutoffs outside the integral.
At each pair of frequencies
the weight in $n/V_0$ is common to all $j_1$ and $s$, and
the exponential in $s/S$ goes outside the sum. Dividing the
Fourier coefficients by their common rapidly decreasing
majorant gives $|\xi_{j_1}|\le1$, independently of $s$.
Apply \eqref{eq:vor} at level $l$ and use \eqref{eq:atkin},
since $(C,l/(C,l))=1$ by squarefreeness. Write
\begin{equation*}
       M_0=\frac{m_0}{(C,m_0)},\qquad
       \cL=\frac{l C^2}{(l,C)}
          =\frac{q C}{M_0 r\delta_s} .
\end{equation*}
Since $(C,\delta)=1$ we have $\delta_0\mid M_0$. The quantity
whose inverse occurs in \eqref{eq:atkin} is, up to sign,
\begin{equation}\label{eq:cancel}
     j_1 e\frac{\delta}{d_0}\ol s\,\frac{l}{(C,l)}
       \equiv j_1 e\frac{\delta_0}{d_0}
                      \frac{gs'}{M_0 C}\ol r \pmod C.
\end{equation}
Indeed $l/(C,l)=(gs'/(M_0C))(s/m_s)$, and
$\delta_s(s/m_s)\ol s\equiv\ol r\bmod C$.
Both fractions on the right of \eqref{eq:cancel} are integers
coprime to $C$.
Thus for each choice of signs the dual phase is
$e(\alpha\ol j_1 n/C)$, with $(\alpha,C)=1$ and $\alpha$
independent of $s/r$ and $\delta_s$. The Atkin--Lehner
factor is common to all $j_1$.

Separate the transform on dual lengths
\begin{equation}\label{eq:V}
       V=\frac{\rho e\cQ C\delta_0}{M_0 rY}
           \asymp\frac{\rho\cL}{V_0},
           \qquad A=\frac{Y}{eS^2}.
\end{equation}
In fact $\cL/V_0=qCe\delta_0/(M_0rY)$, so $V$ is common to
the whole range of $s$. On a spectral block $T$ the argument
of the transform in \eqref{eq:vor} is $\asymp\rho/T^2$.
After taking out $V_0/\sqrt{\cL}$ we have the bound
$\prec\rho^{-\theta/2}$ for $\rho\le1$ and arbitrary fixed
decay for $\rho>1$, allowing powers of $T_0$ in both cases.
This follows also for normalized derivatives by
\eqref{eq:transform}. Separate the dual weight in $n/V$ by
Fourier inversion.

\subsection*{The two terms of the large sieve}

To impose the coprimality condition in \eqref{eq:beta}, we group
the terms of the dual polynomial by $d=(n,C)$. Write $n=dn_1$
with $(n_1,C/d)=1$ and use the inverse Hecke formula
\begin{equation*}
 \lambda_f(dn_1)=\sum_{\substack{k\mid(d,n_1)\\(k,l)=1}}
                \mu(k)\lambda_f(d/k)\lambda_f(n_1/k).
\end{equation*}
Write
\begin{equation*}
  t=dk,\quad d_b=(d,m_0),\quad d_r=d/d_b,\quad
  \Lambda_0=d_b^\theta/d_r,\quad M=M_0 d_b .
\end{equation*}
Since $d_r\mid l$ and $(k,l)=1$, we have $k\mid d_b$.
At each prime $p\mid d_r$ the squared eigenvalue is $1/p$,
so $|\lambda_f(d/k)|^2\prec\Lambda_0$. Writing $n_1=kn_2$,
we obtain a polynomial of length $V'=V/t$ with phase
$e(\alpha k\ol j_1 n_2/C')$, where $C'=C/d$. Here
$(n_2,C')=(k,C')=1$ by squarefreeness. We impose the extra
condition $(j_1,d)=1$ through the coefficients in
\eqref{eq:beta}. We shall apply Theorem~\ref{thm:switch}
at levels
\begin{equation}\label{eq:lifted}
             q/(M r)=(gs'/M)(s/r).
\end{equation}
Indeed $q/(M r l)=(C,m_0)\delta_s/d_b$ is an integer. Also
$(C,M)=d_b$, so $C'\mid gs'/M$ and $gs'/M$ is squarefree.

At fixed $g,s',m_0,\delta_0,C,r,e,d,k$, the coefficients
in \eqref{eq:beta} are common to all $s/r\asymp R$ by
\eqref{eq:cancel}. We fix also the dyadic intervals for
$l,\sigma$ and the choice in \eqref{eq:short}. After Cauchy's
inequality in the divisors at each $q$ and Minkowski's inequality
in the Fourier variables, we may enlarge the sum of squares
to all $s/r\asymp R$ and all primitive levels dividing
\eqref{eq:lifted}. In particular, \eqref{eq:orient} has already
been used to bound the common length $U_*$ before enlarging
the sum. For given $s,l,f$, the possible $m_s,\sigma$ and
basis vectors above $f$ cost at most a power of $\tau(q)$.

For fixed $g,s'$ the choices of $m_0,\delta_0,C,d,k$ and the
dyadic ranges cost $\prec1$. We have $O(\cQ/S)$ choices of
$g,s'$ and $O(r)$ integers in a dyadic range of $r$.
For one $r$, including the count of $g,s'$ and dividing
by $UH^2$, the factor multiplying the left side of
\eqref{eq:ls} is, for $\rho\le1$, at most
\begin{align}
 &\frac{\cQ/S}{UH^2}\cdot
     \frac{\sigma\delta}{\cQ^2}\frac{U'}{U_*}\cdot
     \frac{H^2}{S^2}\frac{V_0^2}{\cL}
     \rho^{-\theta}\Lambda_0\cdot\frac{\cQ}{M r}
 \ \ll\ \frac{A \rho^{1-\theta} \Lambda_0}{M r S U_* V}.
                                                       \label{eq:norm}
\end{align}
Here we used $\delta V_0^2/\cL\asymp Y\rho/(eV)$.
The last factor $\cQ/(Mr)$ on the left accounts for the
reciprocal level in \eqref{eq:ls}.

Multiplying \eqref{eq:norm} by $rRU_*V'J$ and using
$C'/V'=AM_0rk/(\rho G\delta_0)$, we obtain from
\eqref{eq:betanorm} the following bound for the first term
of \eqref{eq:ls} summed over a dyadic range of $r$,
\begin{equation}\label{eq:md}
 \prec A J\,\frac{\rho^{1-\theta} \Lambda_0}{M r t}
  \min\left(J,\left(1+\frac{Jd}{C}\right)
          \left(1+\frac{A M_0 r k}{\rho G\delta_0}\right)\right).
\end{equation}
We claim that this is $\prec A J$. If $H>S$ use $J\ll1$.
Otherwise $A J\ll1$. The term $1+Jd/C\ll d$ is harmless since
$\Lambda_0\le d_b^\theta$ and $d_b\mid M$.
For the remaining term use
\begin{equation*}
 \min\left(J,\left(1+\frac{Jd}{C}\right)
                 \frac{A M_0 r k}{\rho G\delta_0}\right)
      \ll J^\theta\left(\frac{d A M_0 r k}{\rho}\right)^{1-\theta}.
\end{equation*}
Indeed $J^\theta A^{1-\theta}\ll1$ since $AJ\ll1$, $J\gg1$
and $\theta<1/2$. The other factors after division by $AJ$
are bounded by
\begin{equation*}
 \frac{d^\theta(M_0r d k)^{1-\theta}}{Mr d k}\le1 .
\end{equation*}
Thus \eqref{eq:md} is bounded by
the first term of \eqref{eq:mixed}, since
$A J\ll M_H Y/(eSH)$ by \eqref{eq:V}. We retain $1/e$ in the term proportional to $A J$ below.

For the other term use $X\asymp U_*V' M r/\cQ$ in \eqref{eq:ls}.
After summing $r$, \eqref{eq:norm} gives
\begin{equation}\label{eq:mo}
  \prec\rho^{2-\theta}\frac{U_* J C}{S^3}
         \frac{\Lambda_0\delta_0}{M_0 t^2}\,
                    \cB_0(U_*,V')
\end{equation}
where $C'$ replaces $C$ in \eqref{eq:cost}. We estimate the
contributions to \eqref{eq:mo} in three groups.
For $R(C'+J)/V'$ use $C'+J\ll C$ and \eqref{eq:V}.
Its contribution is
\begin{equation*}
 \prec \rho^{1-\theta}\frac{U_* J C\Lambda_0}{G S^2 t}\,A
 \ll\frac{\sqrt{\cQ}}{G S} A J\le A J.
\end{equation*}
For $(RJ/(C')^2)(1+C'/U_*)$, using $C'=C/d$ gives
\begin{equation*}
 \prec \frac{(U_*+C')J^2 R}{S^3 C}
                 \frac{\Lambda_0\delta_0}{M_0 k^2}
 \ll \sqrt G\frac{J}{S}S^\theta
\end{equation*}
since $J\ll C$, $R\le S$, $U_*+C'\ll\sqrt{\cQ}$ and
$\Lambda_0\le d^\theta\ll S^\theta$.
For the remaining terms in \eqref{eq:cost} use
$\Lambda_0 d/t^2\le1$, so that $C\Lambda_0/t^2\le C'$.
The cost by \eqref{eq:orient} is
\begin{align*}
 &\ll \frac{J C'}{S^3}
 \left\{U_*\left(1+\frac{(C')^{3/4}}{\sqrt R}
                     +\frac J{\sqrt{C'}}\right)+R+C'+\sqrt R J\right\}\\
 &\ll \frac{\sqrt G J}{S}\left(1+\frac{S^{1/4}}{\sqrt r}
                                  +\frac J{\sqrt S}\right)
 \ll \sqrt G\left(\frac{S^{1/4}}{H_1}+\frac{\sqrt S}{H_1^2}\right),
\end{align*}
since $R=S/r$, $C'\ll S$ and $J\ll S/H_1$. This also absorbs
the preceding term with $S^\theta$ since $\theta=7/32<1/4$.

There are $O(\log x)$ nonempty dyadic blocks for each of $\rho,\rho_1\le1$.
For either parameter above one the transform decay absorbs every fixed power of $\rho$ and $\rho_1$
used above. On $|j|\asymp 2^i J_0$ with $i>0$, replace $J$ by
$2^i J$ and allow a factor $2^i$ in each bound of \eqref{eq:JC}.
The resulting fixed power of $2^i$ is absorbed by the decay
in \eqref{eq:poih}. One may first cut the two parameters and $|j|/J_0$
at a sufficiently large fixed power of $x$. Indeed, absolute
summation using $|\lambda_f(n)|\le\tau(n)n^{\theta/2}$ and
\eqref{eq:lift}, \eqref{eq:dils} at index one costs only fixed
powers of $x,\rho,\rho_1,1+|j|/J_0$ on each block before these decay
factors. This proves \eqref{eq:mixed}.
\end{proof}

\subsection{Dependence on a divisor}

The next estimate allows the coefficients of the first
polynomial to depend on a divisor of the varying level.
We retain a saving in their squared norm on all sufficiently
long subsequences of multiples. Shorter subsequences can
be treated at each level separately.

\begin{proposition}\label{prop:divmix}
In the notation of Proposition~\ref{prop:mixed} let $W,D\ge1$.
We may restrict the sum to any set of the triples $g,s,s'$
in that proposition. For each retained triple choose $w\mid s$
with $w\le W$. In $B_u$ replace $\Psi(m/U)$ by coefficients
$A_m(g,s',w)$ of modulus at most one supported on $m\asymp U$.
Suppose that for every retained triple
\begin{equation}\label{eq:dilnorm}
  \sum_m |A_{\sigma m}(g,s',w)|^2\prec\frac{U}{\sigma D}+D
      \qquad (\sigma\mid q).
\end{equation}
Then \eqref{eq:mixed} holds with $\cE$ replaced by
\begin{align}
 &\frac{M_H Y}{SH}\left(J_0\min(1,D/U)
                                      +\frac{DY}{\cQ}\right)\notag\\
 &\qquad+\frac{J_0^2}{D S^2}
       \left(Y+WU+\sqrt{\frac{YWU^3 S}{\cQ}}\right).
                                                   \label{eq:divmix}
\end{align}
For $Y\le S$ one may replace the second line by
$M_H Y(1+UY/\cQ)/(D SH)$.
\end{proposition}

\begin{proof}
Fix the oldform divisors $\sigma,\delta\mid q/l$ in
\eqref{eq:dilate}, and put $U'=U/\sigma$. By
Lemma~\ref{lem:product} the contribution per triple before
normalization is
\begin{equation*}
 \prec \frac{\sigma\delta}{\cQ^2}
     \left(l+\frac{U'Y}{e\delta}\right)
        \|A_{\sigma\cdot}\|_2^2\sum_{n\asymp Y/(e\delta)}
                                        |c_{e\delta n}|^2 .
\end{equation*}
Suppose $U'<D^2$. By \eqref{eq:dilnorm} and the pointwise bound,
\begin{equation*}
  \Delta_\sigma=\frac{\|A_{\sigma\cdot}\|_2^2}{U'}
      \prec\min(1,D/U').
\end{equation*}
After taking out $U/\cQ$ the term with $l$ is at most
\begin{align*}
  \Delta_\sigma\frac{l\delta}{q}
      \sum_{n\asymp Y/(e\delta)}|c_{e\delta n}|^2
   &\ll \frac{\Delta_\sigma}{\sigma}Y M_H^2\\
   &\prec M_H H^2\frac Y{SH}\,J_0\min(1,D/U),
\end{align*}
since $\sigma l\le q$, $M_H S/H=J_0$ and
\begin{equation*}
 \frac{\Delta_\sigma}{\sigma}
   \prec\min\left(\frac1\sigma,\frac D U\right)
   \le\min\left(1,\frac D U\right).
\end{equation*}
In the other term use $\Delta_\sigma U'\prec D$ and
\eqref{eq:energy}. Summing over the triples and dividing by
$UH^2$ gives the first line of \eqref{eq:divmix}.
If $U'\ge D^2$ and $Y\le S$, use \eqref{eq:dilnorm}
and \eqref{eq:energy} to obtain
\begin{equation*}
     \prec \frac{M_H Y}{D SH}\left(1+\frac{UY}{\cQ}\right)
     \ll \frac{J_0^2}{D S^2}(Y+U).
\end{equation*}

Suppose now that $U'\ge D^2$ and $Y>S$. Keep the original
order of $s,s'$ and put $U_*=U'$, $a_*=1$. Transform only
the second polynomial, as in \eqref{eq:poih}--\eqref{eq:lifted}.
In particular the numerator in \eqref{eq:cancel} is independent
of $s/r$. Use the triangle inequality over $j_1$, at a cost
$O(J_0^2)$ in the square, and apply \eqref{eq:arb} to one
numerator at a time. First take $|j|\ll J_0$, $\rho\le1$.

For fixed $g,s'$ put
\begin{equation*}
          b=[r,w,(\sigma,s)],\qquad b\mid s,\qquad b\le rW\sigma .
\end{equation*}
For each $b$ there are $\prec1$ choices of $r,w,\sigma$,
since $r,w\mid b$ and $\sigma\mid gs'b$. Fix the remaining
divisors as before \eqref{eq:norm}. The coefficients
$A_{\sigma m}(g,s',w)$ are now independent of $s/b$. The
levels in \eqref{eq:lifted} have fixed part $(gs'/M)(b/r)$
and varying factor $s/b\asymp S/b$. The fixed part is squarefree
and divisible by $C'$. As in \eqref{eq:norm}, the remaining
multiplicities for given $s,l$ cost a divisor power.
For each choice of $g,s',b,r,w,\sigma$ in this count, first
fix a retained triple giving rise to it. For that triple
\eqref{eq:dilnorm}
gives $\|A_{\sigma\cdot}(g,s',w)\|_2^2\prec U'/D$.
The sequence on the left is now fixed. We may therefore
extend the sum of squares over $s/b$ without any hypothesis
on the coefficients at the additional levels.

Split $b\asymp B_*$ and $r\asymp R_*$ simultaneously and
keep the same block in both estimates below. There are
$O(B_*)$ choices of $b$ and, by the divisor count above,
$\prec1$ choices of $(r,w,\sigma)$ for each $b$. With $b,r$
denoting sizes in this block, use
\eqref{eq:norm} with $X\asymp U'V'Mr/\cQ$ to obtain
\begin{align}
 &\prec J_0^2\,\frac{A\rho^{1-\theta}\Lambda_0 b}
                         {M r S t}
    \left\{\frac{S}{bD}+
        \frac XD\left(1+\frac{C'U'}{V'}+\frac{S}{bC'}\right)
                                      \right\}.
                                                     \label{eq:arbapply}
\end{align}
One may also replace the braces by $S(1+X)/(bD)$.
At one level in \eqref{eq:lifted} apply
Lemma~\ref{lem:product} at infinity, using \eqref{eq:dilnorm},
and sum over the primitive levels dividing it. After division
by the level the resulting bound is
$\prec T_0^{O(1)}U'V'(1+X)/D$.

Omit $J_0^2$ for the moment. In both estimates the first term
is $\prec Y/(D S^2)$ since $\Lambda_0\le t$. The coefficient
of the parentheses following $X/D$ in \eqref{eq:arbapply} is
\begin{equation*}
       \asymp \rho^{2-\theta}\,
          \frac{U' C\Lambda_0\delta_0}{D S^3 M_0 t^2}\frac br
       \ll \frac{WU}{D S^2},
\end{equation*}
since $U'b/r\le WU$, $\delta_0\mid M_0$ and $C\ll S$.
Its product with $S/(bC')$ is
\begin{equation*}
       \ll\frac{U'}{D r S^2}\frac{\Lambda_0\delta_0 d}{M_0 t^2}
       \ll\frac{U}{D S^2},
\end{equation*}
using $C'=C/d$ and $\Lambda_0 d\le t^2$.
For the term
with $C'U'/V'$ use $C'/V'=A M_0 r k/(\rho G\delta_0)$.
Its cost is
\begin{equation*}
 \ll \frac{A b (U')^2 C\Lambda_0 k}{D G S^3 t^2}
 \ll \frac{Y}{D S^2}\frac{R_* W U^2}{\cQ}.
\end{equation*}
Multiplying the same coefficient by $S/b$ bounds the term
with $X$ in the individual level estimate by $\ll U/(D R_* S)$.
Taking the smaller estimate on this block gives
\begin{align*}
 &\prec \frac{Y+WU}{D S^2}+
      \min\left(\frac{Y R_* W U^2}{D S^2\cQ},\frac{U}{D R_* S}\right)\\
 &\ll \frac1{D S^2}\left(Y+WU+\sqrt{\frac{Y W U^3 S}{\cQ}}\right).
\end{align*}
We used $\min(a+b,c)\le a+\min(b,c)$ for $a,b,c\ge0$
and then the geometric mean. Summing over the
$O(\log^2 x)$ blocks and restoring $J_0^2$ gives \eqref{eq:divmix}. For $\rho>1$ and
$|j|>J_0$ use the decay
as in the proof of Proposition~\ref{prop:mixed}.
\end{proof}

\section{Two estimates for Kloosterman fractions}\label{sec:fractions}

In both estimates we separate one Hecke eigenvalue by
Cauchy's inequality. We derive the following estimate at a fixed
index from Topacogullari~\cite[Lemma~2.7 and the proof of
Lemma~2.9]{topacogullari} and \eqref{eq:lift}.
Jain~\cite[Lemma~6]{jain} obtained the bound for the
exceptional part of the sum.

\begin{lemma}\label{lem:prescribed}
Let $q,n$ be positive integers with $(n,q)=1$, and take
$T,V_*\ge1$. Put $V_0=\max(1,q^2/n)$. On the cuspidal Maass
spectrum, with $f$ the primitive form below $u$, we have
\begin{equation*}
\begin{split}
 \sum_{\substack{u\ {\rm Maass}(q)\\|\kappa_u|\le T}}
 V_*^{\theta_u}|\lambda_f(n)|^2
 &\prec qT^2+(q+\sqrt n)\max(1,V_*/V_0)^\theta
 \\
 &\ll qT^2+\sqrt{nV_*}.
\end{split}
\end{equation*}
\end{lemma}

\begin{proof}
Take weight zero, trivial character and the cusp at infinity
in Topacogullari~\cite{topacogullari}. In his notation
$q_0=1$, $(w,q/w)=1$ and
$n|\rho_j(n,\infty)|^2/\cosh(\pi t_j)=|r_u(n)|^2/4$.
By Lemma~2.7 there, the real parameters contribute
$\prec T^2+\sqrt n/q$ to the corresponding sum with
$r_u(n)$ in place of $\lambda_f(n)$.
In the last display of his proof of Lemma~2.9 take
$Y=\sqrt{V_0}$. Since $it_j\ge0$ on the exceptional spectrum,
$Y^{4it_j}=V_0^{\theta_u}$, so that
\begin{equation*}
 \sum_{\kappa_u\notin\R} V_0^{\theta_u}|r_u(n)|^2
       \prec 1+\sqrt{nV_0}/q\ll 1+\sqrt n/q .
\end{equation*}
Passing to $V_*$ costs at most $\max(1,V_*/V_0)^\theta$.
Apply \eqref{eq:lift} separately in each oldspace, where the spectral
weight is constant, with the sequence
supported at $n$ and allow the multiplicity $\tau(q)$ of
the lifts. The last inequality follows from $\theta<1/2$
and $\sqrt{nV_0}=\max(q,\sqrt n)$.
\end{proof}

\subsection{The two squares}

Let $I,J,K,F,H,Z\ge1$, $P=IJ$ and $1\le|a|\le Zx$. Let
$W_1,W_2$ be fixed smooth nonnegative functions of compact
support in $(0,\infty)$ and $\psi$ a smooth weight of parameter
$Z$ supported away from zero. For $1\le |b_0|\ll F$, take
divisor bounded coefficients $\alpha'_s,\beta'_{t'}$ on
$s\asymp I$, $t'\asymp J$ supported on squarefree integers
prime to $a b_0$. They may depend on $b_0$. We require
$s>1$ and allow $t'=1$. Put $B_1=K/I$, $C_1=K/J$ and
\begin{equation}\label{eq:otherU}
 \cu'_{b_0}=\sum_{b,n}W_1(b/B_1)W_2(n/C_1)
   \left|\sum_{\substack{s,t'\\(bs,nt')=1}}
    \alpha'_s\beta'_{t'}\sum_h\psi(h/H)
                     e_{nt'}(a b_0 h\ol{bs})\right|^2 .
\end{equation}
The two lengths $B_1,C_1$ may differ. This will allow two
different groupings of the same factors of the modulus.

\begin{proposition}\label{prop:ordinary}
Let $B_1,C_1\ge1$, $y_0=\max(x,P^4)$,
$\Omega=\max(1,K^2/(F y_0))$ and $H_0=ZK^2/(xF)$.
If $H\le H_0$ and $FH_0\le P$, then
\begin{align}
 \frac{\sum_{1\le |b_0|\ll F}\cu'_{b_0}}{B_1 C_1 P^2}
 &\prec Z^{O(1)}\left\{\frac{F H_0}P+
  \frac{F\sqrt P\,y_0^{1/4}}K
  \left(H_0^2+(P^{1/4}H_0+\sqrt P)\Omega^\theta\right)^{1/2}
                                             \right\}. \label{eq:standard}
\end{align}
\end{proposition}

Near the length $x^{3/7}$ the first term in \eqref{eq:standard}
can be too large. In the next square we retain a congruence on
the two outer variables. Write $I=RJ$ with $R\ge1$, $K=NI$ and
$D=|b_0|$. For $r\asymp R$ squarefree with $(r,aD)=1$, allow
the inner coefficients also to depend on $r$, and require their
supports to be prime to $r$. Put
\begin{equation}\label{eq:U}
\begin{split}
 \cu_{b_0,r}={}&\sum_{\substack{b,n\\b\equiv n\bmod D}}
                 W_1(b/N)W_2(n/N)\\
   &\quad\times\left|\sum_{\substack{s\asymp I,\ t'\asymp J\\
                                  (bs,nrt')=1}}
      \alpha'_s\beta'_{t'}\sum_h\psi(h/H)
                         e_{nrt'}(a b_0 h\ol{bs})\right|^2 .
\end{split}
\end{equation}
When the factor $r$ is absent we sum over $r=1$ only. Write
\begin{equation*}
        \cW=\sum_{1\le |b_0|\ll F}
                 \sum_{\substack{r\asymp R\\\mu^2(r)=1\\(r,ab_0)=1}}
                     \cu_{b_0,r}.
\end{equation*}

\begin{proposition}\label{prop:progression}
If $F\le N$, $1\le H\le P$, $FH\le ZK^2/x$ and $RP^2\le\sqrt x$,
then
\begin{align}
 \frac{\cW}{N^2 R P^2}
    &\prec Z^{O(1)}\left\{\frac HP+
      \frac{x^{1/4}}N\frac{K^2}{x\sqrt F}
                     \left(1+\frac{K^2}{xR}\right)^{1/2}\right\}.
                                                         \label{eq:direct}
\end{align}
Suppose instead that $F\le\min(N,I)$, $1\le H\le P$
and $FH\le ZK^2/x$.
Suppose also that at each $r$ the inner coefficients are
independent of $b_0$ apart from the restrictions
$(s t',b_0)=1$. With $y_1=\max(x,R^2P^4)$ we have
\begin{align}
 \frac{\cW}{N^2RP^2}
   &\prec Z^{O(1)}\left\{\frac HP+
       \frac{I\sqrt{P}\,y_1^{1/4}}{\sqrt{x F}}\,
       \left(\max(1,xF/y_1)^{\theta/2}
                     +\frac{F J^{3/4}x^{1/4}}{\sqrt K}\right)\right\}.
                                                  \label{eq:directcommon}
\end{align}
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:ordinary} and~\ref{prop:progression}]
The normalizing denominators in \eqref{eq:standard} and
\eqref{eq:direct} both equal $K^2P$. In this proof we use the
following common notation. Set
\begin{equation*}
 B=K/I,\qquad C=K/(RJ),\qquad A_* =a b_0/D_* ,
\end{equation*}
where $r=R=D_*=1$ for \eqref{eq:otherU}, and $D_*=D$,
$B=C=N$ for \eqref{eq:U}. Thus $BC R P=K^2$. We estimate
the sums over $b_0$ on blocks $|b_0|\asymp D_1\ll F$.

\subsection*{Completion on the progression}

Put $b=n+D_* u$. In the square we have $(n,D_*)=1$ whenever
the inner sum is nonzero. With
$w=u+n\ol{D_*}_{rt'}$, where the inverse is taken modulo $rt'$,
we have $D_*w\equiv b\bmod nrt'$. Indeed the difference is
$n(D_*\ol{D_*}_{rt'}-1)$. Thus for $(n,D_*)=1$ we may
replace the inner condition and phase by
\begin{equation*}
             (sw,nrt')=1,\qquad e_{nrt'}(A_* h\ol{sw}).
\end{equation*}
Extend this expression to the remaining $n$ by positivity of
the square. This removes the condition $(n,D_*)=1$ before we
apply Kuznetsov's formula.

We can suppose that the prime supports of $s,t'$ are disjoint.
Assign each prime independently one of two colors with equal
probability and require each variable to use its own color.
Multiply the coefficients by $2^{\omega(s)},2^{\omega(t')}$
respectively. The expectation recovers the inner sum since
$(s,t')=1$. Use Cauchy's inequality in the colors.

For \eqref{eq:directcommon} use a further independent coloring.
Require the primes of $b_0$ to be red and those of $r,s,t'$
to be blue, inserting the factor
$2^{\omega(|b_0|)+\omega(r)+\omega(s)+\omega(t')}$ inside
the square. Before taking the square this recovers the
three coprimality conditions with $b_0$ by expectation, since
$r,s,t'$ are pairwise coprime. By Cauchy's inequality we may
fix the colors, allowing a divisor power in the coefficients
and a factor $4^{\omega(|b_0|)}\prec1$ outside the square.
The ranges of $r,s,t'$ are now independent of $b_0$ and
their prime divisors avoid those of every retained $b_0$.

In two terms of the square write $s,t_1$ and $s',t_2$ for the
variables. Put
\begin{align*}
 g_1&=(s,s'),\qquad g_2=(t_1,t_2),\qquad g=g_1g_2,\qquad
 L=[s,s'],\quad M_2=[t_1,t_2],\\
 z&=st_1/g,\qquad z'=s't_2/g,\qquad q=rLM_2=rgzz',
                 \qquad j_0=z'h-zh' .
\end{align*}
Here brackets denote least common multiples. The level $q$
is squarefree, $(q,a b_0)=1$, $(z,z')=1$ and $L>1$.
We can use $w=u+n\ol{D_*}_{rM_2}$ in both terms. The conditions
are $(n,L)=(w,nrM_2)=1$. The phase becomes
$e_{nrM_2}(A_* j_0\ol{Lw})$.

If $j_0=0$ there are $\prec PH$ choices of the six inner
variables, by factoring $s't_2h=st_1h'$. Since $D_*\ll B$,
there are $O(BC/D_*)$ pairs $b,n$. After division by $K^2P$
the cost per $b_0$, including $r$, is $\prec H/(D_*P)$.
Thus we obtain $\prec FH/P$ in \eqref{eq:standard} and
$\prec H/P$ in both \eqref{eq:direct} and \eqref{eq:directcommon}.

For $j_0\ne0$ apply Poisson summation in $u$. Write
$\mathrm{Kl}(m,v;k)=\sum_{y\bmod k}^* e_k(my+v\ol y)$.
The completed sum is
\begin{equation}\label{eq:poisson}
 \frac{B}{D_*nrM_2}\sum_{m\in\Z}
       \widehat W_1\left(\frac{mB}{D_*nrM_2}\right)
       e_{D_*}(m\ol{rM_2})\,
           \mathrm{Kl}(m\ol L,A_* j_0;nrM_2).
\end{equation}
The two translations give
$e_{rM_2}(-m\ol{D_*})e(m/(D_*rM_2))$, which is the factor
of period $D_*$ by reciprocity.

For $m=0$ write $t_i=g_2 u_i$. The normalized Ramanujan sum
is bounded by
\begin{equation*}
 \frac{(nrM_2,A_*j_0)}{nrM_2}
 \le \frac{(n,A_*j_0)}n\frac{(r,A_*j_0)}r
       \frac{(u_1,h)(u_2,h')}{u_1u_2}.
\end{equation*}
In fact $M_2=g_2u_1u_2$ is prime to $A_*$, $u_1\mid z$,
$u_2\mid z'$ and $(z,z')=1$. Take absolute values and sum
first over $n,r$. Each of the first two ratios has sum $\prec1$
since $j_0\ne0$ is independent of both variables. Next each
sum over $h$ or $h'$ with its gcd costs $\prec H$, since the
indices are nonzero. The harmonic sum over $u_1,u_2$ is
$\prec1$ at each $g_2\ll J$. The cost per $b_0$ is therefore
\begin{equation*}
     \prec\frac{B I^2 J H^2}{D_*K^2P}
             =\frac{H^2}{D_*K}.
\end{equation*}
This gives $\prec FH^2/K$ or $\prec H^2/K$, respectively.
The former is covered by \eqref{eq:standard} since
$H\le P\le y_0^{1/4}$. For \eqref{eq:direct} use $H\le P\le x^{1/4}$
and $H\le ZK^2/(xF)$. For \eqref{eq:directcommon} use $P\le y_1^{1/4}$,
which gives
\begin{equation*}
 \frac{H^2}K\le\frac{y_1^{1/4}H}N
      \le \frac{y_1^{1/4}}N\left(\frac{P Z K^2}{x F}\right)^{1/2}
      = \sqrt Z\,\frac{I\sqrt P\,y_1^{1/4}}{\sqrt{xF}} .
\end{equation*}

\subsection*{The spectral level}

For $m\ne0$ the pair of cusps in \eqref{eq:poisson} is
$\infty,W_L\infty$ at level $q=rLM_2$. The matrices in
\eqref{eq:kuzpair} are
\begin{equation*}
 L^{-1/2}\begin{pmatrix}L a_1&b_1\\ q n&L d_1\end{pmatrix},
                      \qquad L a_1d_1-rM_2 b_1 n=1.
\end{equation*}
Modulo translations, $a_1,d_1$ run modulo $nrM_2$ with
$La_1d_1\equiv1\bmod nrM_2$. This recovers the indicated
Kloosterman sum, with geometric modulus $nrM_2\sqrt L$,
as in K{\i}ral and Young~\cite[Proposition~2.6]{kiralyoung}.
The cusps are distinct since $L>1$.

Take $g_i\asymp G_i$, $G=G_1G_2$, $S=P/G$, $Q_0=GS^2$
and $\cQ=R Q_0$. Here $z,z'\asymp S$, $q\asymp\cQ$ and a given
$q$ has $\prec1$ representations by the factors. On blocks
$|m|\asymp U$, $|j_0|\asymp Y$ we have
\begin{align*}
  U&\ll x^\xi D_*P/G_2,\qquad Y\ll SH,\qquad
 B\sqrt L/D_*\asymp K/(D_*\sqrt{G_1}),\\
 nrM_2\sqrt L&\asymp K\sqrt{Q_0/G_2},\qquad
             \cX^2=\frac{K^2 Q_0}{G_2 |A_*|UY}.
\end{align*}
The bound for $U$ follows from Fourier decay and
$nrM_2/B\asymp P/G_2$. In $\cX$ we replace $|A_*|$ by its
dyadic scale. Since $H\le ZK^2/(xF)$ we have
$\cX^{-2}\ll x^\xi Z^2$. The level has size $R Q_0$ whereas
the Bessel argument has size $1/\cX$, with $Q_0$ in its
definition.

Fix the signs and apply the geometric Kuznetsov formula.
If necessary negate both Kloosterman indices to make the
first positive. In terms of the Bessel variable
$y=4\pi\sqrt{|m A_* j_0|}/(nrM_2\sqrt L)$ the test is
\begin{equation*}
 W_2(n/C)\widehat W_1(mB/(D_*nrM_2)),
 \qquad n=\frac{4\pi\sqrt{|m A_* j_0|}}{yrM_2\sqrt L}.
\end{equation*}
Separate $|m|/U,|j_0|/Y$ by Fourier inversion, keeping common
smooth cutoffs on both variables. Each normalized derivative
in these variables or $y$ costs $O(x^\xi)$ by the truncation
in $m$. The twist of period $D_*$ stays in the first polynomial.

For the same sign use \eqref{eq:smallJ}, the energy estimate
in the proof of \eqref{eq:back} for $z\ge1$ and
$|J_{j-1}(z)|\le1$. For the other sign we use
\begin{equation*}
 2K_{2it}(z)=\int_{\R}\exp(-z\cosh v+2itv)\dd v .
\end{equation*}
For real $t\ne0$ shift the line to
$\Im v=\operatorname{sgn}(t)(\pi/2-1/(1+|t|))$. This gives,
also at $t=0$,
\begin{equation*}
 \cosh(\pi t)|K_{2it}(z)|
 \ll K_0\big(z/(2+2|t|)\big)
 \ll 1+\log^+\big((1+|t|)/z\big).
\end{equation*}
For imaginary $t$ split the original integral at
$|v|=\log^+(1/z)$ to get
\begin{equation*}
 |K_{2it}(z)|\ll (1+\log^+(1/z))\max(1,z^{-1})^{2|t|}.
\end{equation*}
Here $\log^+ a=\max(0,\log a)$.

On a regular spectral block $T\gg1$ transfer
$(z\partial_z)^2\pm z^2$ to the test under $\dd z/z$,
using the minus sign for $K$. Each transfer gains a factor
\begin{equation*}
     O\left(\frac{Z^4 x^{2\xi}+\cX^{-2}}{T^2}\right).
\end{equation*}
Hence on a block of parameter $T_0$ the integrating
coefficients are bounded, for every fixed $A_1>0$, by
\begin{equation*}
       \prec Z^{O_{A_1}(1)}T_0^{-A_1}\max(1,\cX)^{\theta_u}
\end{equation*}
times an integrable majorant in the Fourier variables with
arbitrarily large fixed decay. We take $\xi$ sufficiently small
after fixing the derivative orders. We may first truncate the
spectra at a sufficiently large fixed power of $x$ by the
same transfers and \eqref{eq:dils} on individual indices, with
$x$ replaced by $xT_0$ on each omitted block.
We suppress the polynomial costs in $Z,T_0$ below, choosing
$A_1$ large enough to sum all the blocks.

\subsection*{Separation of the Hecke eigenvalue}

Write $f$ for the primitive form below $u$. For Maass cusp
forms, \eqref{eq:dilate} and $(q,A_*)=1$ give, for $j>0$,
\begin{equation*}
 r_{u,L}(|A_*|j)=\sum_{e_0\mid (A_*,j)}
          \mu(e_0)\lambda_f(|A_*|/e_0)r_{u,L}(j/e_0).
\end{equation*}
For the other sign use parity. The remaining two polynomials
have coefficients on $|m|\asymp U$ and $j/e_0$ with
$j\asymp Y$. Up to smooth weights these coefficients are
$e_{D_*}(m\ol{rM_2})$ and $c_{\pm j}$ respectively, where
\begin{equation*}
 c_j=\sum_{z'h-zh'=j}\psi(h/H)\ol{\psi(h'/H)} .
\end{equation*}
Conjugation on the first polynomial is as in \eqref{eq:kuzpair}.
The coefficients on $s,s',t_1,t_2$ occur outside both polynomials.
For each $q$ only a divisor power of choices is involved.

In applying Cauchy's inequality we put the whole exceptional
weight on the eigenvalue. Use $y_0=\max(x,P^4)$ for
\eqref{eq:standard}, $y_0=x$ for \eqref{eq:direct}, and
$y_0=y_1$ for \eqref{eq:directcommon}. Thus $\cQ\ll\sqrt{y_0}$.
For $d\mid a$ apply Lemma~\ref{lem:prescribed} with
$n=|a|/d$ and $V_*=Zy_0/|a|\ge1$. We have $nV_*\le Zy_0$.
Summing over $q\asymp\cQ$, allowing the divisor multiplicities
above and suppressing powers of $Z,T_0$, we find that the square
with weight $\max(1,\cX^2)^{\theta_u}$ costs at most
\begin{equation}\label{eq:pres}
       \prec\cQ \sqrt{y_0}
     \max\left(1,\frac{K^2 Q_0 |a|}{G_2 |A_*| UY y_0}\right)^\theta .
\end{equation}
Here the coefficient in that square is $\lambda_f(|a|/d)$.
For \eqref{eq:standard} we first average over the multipliers
to reduce to this case.

\subsection*{The square without the progression}

Here $D_*=R=1$, $A_*=a b_0$. At fixed $q,f$ we use
\begin{equation}\label{eq:mult}
 \sum_{\substack{|b_0|\asymp D_1\\ (a b_0,q)=1}}
       \sum_{e_0\mid a b_0}|\lambda_f(|a b_0|/e_0)|^2
 \prec D_1\sum_{d\mid a}|\lambda_f(|a|/d)|^2 .
\end{equation}
Indeed take $e_0=e_1e_2$ with $e_1\mid a$, $e_2\mid b_0$,
allowing all such pairs in the bound. Apply Hecke inversion
to the indices $|a|/e_1,|b_0|/e_2$ and use Cauchy's inequality
over the divisors of $a$. For each fixed common divisor $d'$
the resulting index $n=|b_0|/(e_2d')$ occurs $O(D_1/(nd'))$
times. Now use $\sum_{n\ll D_1}|\lambda_f(n)|^2/n\prec1$
from the Rankin--Selberg estimate in \eqref{eq:rankin}.

Apply Cauchy's inequality over $b_0,e_0$, the choices of
factors and the forms. In the first square drop the restrictions
on the multipliers except $(a b_0,q)=1$. By \eqref{eq:mult}
and \eqref{eq:pres} this square is
\begin{equation*}
 \prec D_1 Q_0 y_0^{1/2}
       \max\left(1,\frac{K^2 Q_0}{G_2 D_1 UY y_0}\right)^\theta .
\end{equation*}
In the second square fix $b_0,e_0$ and apply
Proposition~\ref{prop:mixed} with $z,z'$ in place of $s,s'$.
If more than one $L$ occurs for a triple, take the largest
contribution and allow a divisor power. This gives
$\prec D_1 U H^2\cE$ for the second square in all. The common
weights needed here are the reason for separating the two
variables before applying Cauchy's inequality.

Multiply the square roots and the prefactor $K/\sqrt{G_1}$.
Since $\theta<1$, we may increase $G_2U$ to $P$ and $D_1$
to $F$ up to the allowed losses. Before division by $K^2P$
the result is
\begin{equation*}
 \prec \frac{F K P^{3/2}y_0^{1/4}}G H
    \left\{\cE\max\left(1,\frac{K^2 S}{F Yy_0}\right)^\theta
       \right\}^{1/2}.
\end{equation*}
For the remainder of this proof we may bound $M_H/e$ and
$\sqrt G$ by $G$ in $\cE$. For its first term use
\begin{equation*}
 H^2\frac{Y}{SH}\max(1,H_0 S/Y)^\theta\ll H_0^2.
\end{equation*}
For the other terms $Y>S$ and the exceptional factor is
at most $\Omega^\theta$. If $H\le S$ use $H_1=H$. If $H>S$,
use $(S^{-3/4}+S^{-3/2})\Omega^\theta\ll G^\theta$
since $\Omega\le H_0\le P=GS$. Hence $H^2/G^2$ times
the braces is
$\ll H_0^2+(P^{1/4}H_0+\sqrt P)\Omega^\theta$, as required.

\subsection*{The square with the progression}

Now $D_*=D$ and $|A_*|=|a|$. To prove \eqref{eq:direct},
fix $b_0$ and apply Cauchy's
inequality with \eqref{eq:pres}. For the second square we
use Lemma~\ref{lem:product} directly. At a given $q$ expand
the two polynomials by \eqref{eq:dilate}. For old divisors
$\sigma,\delta$ the cost apart from the squared norm of $c_j$ is
\begin{equation*}
 \prec\frac{\sigma\delta}{q^2}
   \left(l+\frac{UY}{\sigma\delta e_0}\right)\frac{U}{\sigma}
       \ll\frac Uq(1+UY/q),
\end{equation*}
since $\delta l\le q$. This argument permits the twist of
period $D$ in the first polynomial. There are $\ll R$ choices
of $r$ and $\ll G$ choices of $g$. After summing by
\eqref{eq:energy} the second square costs
\begin{equation*}
       \prec U(1+UY/\cQ) M_H H^2 Y/(SH) .
\end{equation*}
Combine with \eqref{eq:pres} and the prefactor
$K/(D\sqrt{G_1})$. We may increase $U,Y$ to $DP/G_2,SH$ by
monotonicity. Since $RP=I^2$, the contribution divided by
$K^2P$ at this $b_0$ is
\begin{equation}\label{eq:oneD}
 \prec\frac{x^{1/4}H}{N\sqrt D}
          (1+DH/R)^{1/2}
          \max(1,K^2/(DHx))^{\theta/2}.
\end{equation}
Here $UY/\cQ\ll x^\xi DH/(RG_2)$ and we have dropped
$\sqrt{M_H}/G\le1$. On summing over $D$ the factor
$D_1^{1/2}$ absorbs the increase in the exceptional weight
for small $D_1$. Increase $D_1$ to $F$ and then $H$ to
$Z K^2/(Fx)$. This gives the last term in \eqref{eq:direct}.

\subsection*{The average over the multipliers}

For \eqref{eq:directcommon} we use $A_*=\pm a$ on each sign
of $b_0$. The second Kloosterman index in \eqref{eq:poisson}
does not depend on $D=|b_0|$. We keep the Fourier variables
fixed throughout the sum over $D\asymp D_1$ and apply Cauchy's
inequality only after this sum. We use the common cutoff
$|m|\ll x^\xi D_1P/G_2$ throughout the block.
In separating the smooth
weights include the variable $D/D_1$. Its normalized derivatives
cost the same powers of $x^\xi$ as those in $m/U$. Thus, at each
choice of Fourier variables, the factor outside the spectral sum
is now $K/\sqrt{G_1}$ and the first polynomial has coefficients
of the form
\begin{equation}\label{eq:multphase}
 A_m=\Psi(m/U)\frac1{D_1}\sum_{D\asymp D_1}
                   \gamma_D e_D(\pm m\ol{rM_2}),\qquad
                   |\gamma_D|\prec1 .
\end{equation}
Here $D_1/D$ and the weights from the colors are included in
$\gamma_D$. For fixed Fourier variables, $\gamma_D$ and $\Psi$
are independent of the level factors and the spectral parameter.
The coefficients $A_m$ still depend on $rM_2$ through the twist
in \eqref{eq:multphase}. The remaining Fourier transform is kept outside
both polynomials and estimated by its uniform integrable
majorant. The second polynomial and the Hecke eigenvalue at
$|a|/e_0$ are unchanged.

Every $\sigma\mid q$ is prime to each retained $D$ by the
coloring. Thus the fractions $\pm\sigma\ol{rM_2}/D$ in
\eqref{eq:multphase} are reduced, and their spacing on the
circle is $\gg D_1^{-2}$. By the additive large sieve,
\begin{equation}\label{eq:multnorm}
          \sum_m |A_{\sigma m}|^2
                   \prec (U/\sigma+D_1^2)/D_1 .
\end{equation}
For example, the dual inequality follows by integrating
the square of a trigonometric polynomial over disjoint
intervals about the fractions, as in the proof of
\eqref{eq:variance} below. After a common normalization
by an arbitrarily small power of $x$ we have $|A_m|\le1$.
This proves \eqref{eq:dilnorm} with $D=D_1$. Indeed, for
$U'=U/\sigma\ge D_1^2$ the right side of \eqref{eq:multnorm}
is $\ll U'/D_1$. For $U'<D_1^2$ we combine it with the
pointwise bound to get
$\sum_m|A_{\sigma m}|^2\prec\min(U',D_1)$, as required in
the first part of the proof of Proposition~\ref{prop:divmix}.

Apply Proposition~\ref{prop:divmix} with the triples
\begin{equation*}
          (rg,z,z'),\qquad z=(s/g_1)(t_1/g_2),\qquad
          z'=(s'/g_1)(t_2/g_2).
\end{equation*}
Here the parameter $G$ in that proposition is $RG$ and
$\cQ=RGS^2$. Once $rg,z'$ are given, fix the factorization of
$rg$ and the divisor $t_2/g_2$ of $z'$. There are at most
a divisor power of choices. The divisor $w=t_1/g_2$ of $z$
satisfies $w\ll J$ and determines $M_2$. Thus we may take
$W\ll J$. More precisely, at each $rg,z'$ number the possible
factorizations just described, and at each further $z$ number
the choices of $w$. At fixed indices in these lists we have
the dependence permitted in Proposition~\ref{prop:divmix}.
A missing choice is omitted from the nonnegative sum.
The two signs of the difference are covered by changing both
signs of $h,h'$ if necessary.

Put $U_0=D_1P/G_2$, $u=U/U_0\ll x^\xi$, $B_0=SH/Y\gg1$.
Denote the bound in this application by $\cE_1$, using
the last assertion of the proposition for $Y\le S$.
We claim that
\begin{equation}\label{eq:apmix}
 \frac{u^{1-\theta} B_0^\theta\cE_1}{G^2}
      \prec \frac{P}{D_1 H}
       \left(1+\frac{(D_1 J)^{3/2}}{\sqrt H}\right).
\end{equation}
For the first line of \eqref{eq:divmix}, use $M_H\le G$,
$J_0\le P/H$ and $Y/\cQ\ll1/R$. After division by
$P/(D_1H)$ its contribution to the left side is at most
\begin{equation*}
 \prec D_1(D_1/U_0)^{1-\theta}+\frac{D_1^2}R
 \ll \frac{D_1}{I^{1-\theta}}+\frac{D_1^2}R
 \ll \frac{(D_1J)^{3/2}}{\sqrt H}.
\end{equation*}
Indeed $u^{1-\theta}\min(1,D_1/U)\le(D_1/U_0)^{1-\theta}$,
$G_2\ll J$, $D_1\ll I=RJ$, $H\le IJ$ and $\theta<1/2$.
In particular $D_1H\ll R^2J^3$ for the term $D_1^2/R$.
For $Y\le S$ the alternative second line, after the same
division, costs $\prec 1+D_1/R$ since $UY/\cQ\ll x^\xi D_1/R$.
This is admissible in \eqref{eq:apmix}, since $H\le RJ^2$ gives
\begin{equation*}
 \frac{(D_1J)^{3/2}}{\sqrt H}
 \ge D_1^{3/2}\sqrt{J/R}\ge D_1/R .
\end{equation*}

For $Y>S$ we have $B_0\le H$. Use $P=GS=RJ^2$ and $J_0\le P/H$.
Before multiplication by $u^{1-\theta}B_0^\theta$ the three terms
in the second line divided by $G^2$ are at most
\begin{equation*}
    \prec\frac P{D_1 H}\left(\frac1{G B_0}
         +\frac{D_1 J}H
         +\frac{(D_1 J)^{3/2}}{\sqrt{G H B_0}}\right).
\end{equation*}
For the square root term we used
$YJU^3 S/\cQ\prec P^2 H(D_1J)^3/(G B_0)$.
Since $\theta<1/2$ and $B_0^\theta D_1J/H\le (D_1J)^{3/2}/\sqrt H$,
this proves \eqref{eq:apmix}.

The second square in Cauchy's inequality is
$\prec U H^2\cE_1$. The exceptional factor in \eqref{eq:pres}
with $y_0=y_1$ is at most
\begin{equation*}
         \prec (B_0/u)^\theta
                  \max(1,K^2/(D_1 H y_1))^\theta .
\end{equation*}
Multiply the two square roots by $K/\sqrt{G_1}$ and divide
by $K^2P$. By \eqref{eq:apmix} the result is
\begin{equation}\label{eq:dyadicD}
 \prec\frac{y_1^{1/4}\sqrt{P H}}N
       \left(1+\frac{(D_1 J)^{3/4}}{H^{1/4}}\right)
       \max(1,K^2/(D_1H y_1))^{\theta/2}.
\end{equation}
We retain $D_1$ in both factors until we separate the two
terms. In the first use $D_1\ge1$. The second increases
with $D_1$, since the powers of $D_1$ on either side of
$K^2/(Hy_1)$ are $3/4-\theta/2$ and $3/4$. Thus in this
term we can increase $D_1$ to $F$ up to a constant.
For either fixed choice of $D_1$, the powers of $H$ below
$K^2/(D_1y_1)$ are $1/2-\theta/2=25/64$ and
$1/4-\theta/2=9/64$ in the respective terms. Above the
corresponding threshold they are $1/2$ and $1/4$.
Increase $H$ to $H_*=ZK^2/(xF)$. The two exceptional
weights are then at most $\max(1,xF/y_1)^{\theta/2}$ and
$1$, respectively, since $y_1\ge x$. Also
$(FJ)^{3/4}/H_*^{1/4}\le FJ^{3/4}x^{1/4}/\sqrt K$.
This proves \eqref{eq:directcommon} on the Maass cusp spectrum.
\subsection*{The other spectra}

For holomorphic forms and the continuous spectrum the Hecke
factor is divisor bounded by Deligne's theorem and
\eqref{eq:chiconv}, since $q$ is squarefree. Hecke inversion
away from $q$ holds at $W_L\infty$ by commutation with $W_L$.
Equivalently one can use the dilates for holomorphic forms
and the dilates of the level one Eisenstein series for the
continuous spectrum. For either sign use \eqref{eq:dils} at
the two cusps and Cauchy's inequality. At each choice of
factors the bound before the prefactor is
\begin{equation*}
 \prec \sqrt{U(1+U/q)(1+Y/q)}
           \left(\sum_{|j|\asymp Y}|c_j|^2\right)^{1/2}.
\end{equation*}
We have $Y/q\ll1$, and $U/q\ll x^\xi$ for \eqref{eq:otherU}.
Thus for one multiplier this costs, including the prefactor
and summation over choices,
\begin{equation*}
 \prec\frac K{\sqrt{G_1}}Q_0\sqrt{(P/G_2)M_H}\,H
             \ll K P^{3/2} y_0^{1/4}H ,
\end{equation*}
since $M_H\le G$ and $P\le y_0^{1/4}$. For \eqref{eq:direct}
we have $U/q\ll x^\xi D/I$ by $G_1\ll I$ and $RP=I^2$.
Sum by Cauchy's inequality and \eqref{eq:energy}, using
$\cQ\ll \sqrt{\cQ}\,x^{1/4}$. The normalized bound for this
multiplier is
\begin{equation*}
             \prec \frac{x^{1/4} H}{N\sqrt D}
                         (1+D/I)^{1/2}.
\end{equation*}
This is covered by \eqref{eq:oneD} since $I=RJ\ge R$
and $H\ge1$ give $1+D/I\le1+DH/R$. For \eqref{eq:directcommon} use \eqref{eq:multnorm} at $\sigma=1$
after summing the multipliers. In place of $U$ outside
the parentheses we have
$U/D_1+D_1\prec P/G_2$, since $D_1\ll I$ and $G_2\ll J$.
Also $U/q\ll x^\xi D_1/I$. Thus the normalized bound
for a block is
\begin{equation*}
   \prec \frac{\cQ H}{K P}\sqrt{\frac{P M_H}{G}}
   \ll \frac{y_1^{1/4}H}N .
\end{equation*}
Indeed $\sqrt{\cQ}\le y_1^{1/4}$, $\cQ=RP^2/G$,
$RP=I^2$ and $M_H\le G$. Since $H\le P$, the last
bound is covered by the first term of \eqref{eq:dyadicD},
without the exceptional weight. Summing the blocks proves
both propositions.
\end{proof}

\subsection{Completion of one long variable}

A divisor of the modulus may be kept fixed in the second
completion. This is useful when the coefficient of the modulus
does not factor into two sequences at the desired lengths.
The divisor enters the spectral level once, whereas the part
inside the square enters it twice.

\begin{lemma}\label{lem:free}
Let $MN=x$, $K=DQR$, $D,Q,R\ge1$,
$DR^2\le\sqrt x$, $DQ\le Nx^{-\eta}$ and $1\le |a|\le Zx$.
Take divisor bounded coefficients $b_m,\xi_{d,q},\zeta_{d,r}$
on $m\asymp M$, $d\asymp D$, $q\asymp Q$, $r\asymp R$.
Suppose that $dr$ is squarefree on the support of $\zeta$.
For a smooth weight $\Phi$ of parameter $Z$ supported in a
fixed compact subinterval of $(0,\infty)$ put
\begin{equation*}
 \mathcal T=\sum_{(dqr,a)=1}\xi_{d,q}\zeta_{d,r}
       \sum_{m,n} b_m\Phi(n/N)\Delta_a(mn;dqr).
\end{equation*}
Then
\begin{equation}\label{eq:fixedfree}
 \frac{|\mathcal T|}{x}\prec Z^{O(1)}
      \left\{\left(\frac{DQ}N\right)^{1/4}
          +\left(\frac{(DR)^{3/4}}{x^{1/4}}\right)^{1/2}
          +\left(\frac{\sqrt D KR}x\right)^{1/2}\right\}.
\end{equation}
In particular, with $d=1$ and $K=QR$ we have
\begin{equation}\label{eq:free}
 \frac{|\mathcal T|}{x}\prec Z^{O(1)}
      \left\{\left(\frac QN\right)^{1/4}+
                 \sqrt{\frac{KR}x}+x^{-1/32}\right\}.
\end{equation}
Fixed multiples in the size conditions are harmless.
\end{lemma}

\begin{proof}
We may suppose $Z\le (N/(DQ))^{1/3}$. Indeed, the pairs
$mn\ne a$ cost $\prec x$ by counting the divisors $dqr$ of
$mn-a$ and summing $1/\varphi(dqr)$ for the average.
The pairs $mn=a$ cost $\prec K$, and $K/x\ll\sqrt{KR/x}$
since $DQ\ll x$ on a nonempty range.
For $(m,dqr)=1$ complete $n$ modulo $dqr$.
The zero frequency cancels the principal term up to
$O(Z\tau(dqr)/\varphi(dqr))$ by inclusion and exclusion,
giving a relative error $\prec Z/N$. Put $H_0=K/N$.
The remaining frequencies have $|h|\asymp H$ with
$1\ll H\ll x^\xi Z H_0\le R$ for sufficiently small $\xi$,
apart from a negligible tail. Remove $N/K$ and separate
$(K/(dqr))\widehat\Phi(hN/(dqr))$ in the scaled variables,
at cost $\prec Z^{O(1)}$. Keeping $d,q,m$ outside Cauchy's
inequality, we have to bound
\begin{equation*}
 \mathcal U_0=\sum_{d,q,m}W_1(q/Q)W_2(m/M)
 \left|\sum_{(dr,a)=1}\zeta'_{d,r}
       \ind_{(m,dqr)=1}\sum_h\psi(h/H)e_{dqr}(ah\ol m)\right|^2 .
\end{equation*}
Here the $W_i$ are fixed smooth majorants and the prime
on $\zeta_{d,r}$ allows an imaginary power. We have extended
the range of $q$ by positivity. The square of the original
contribution divided by $x^2$ is
$\prec Z^{O(1)}\mathcal U_0/(D Q M R^2)$.

Write $r=gs$, $r'=gs'$ with $g=(r,r')$, and put
\begin{equation*}
 g\asymp G,\quad S=R/G,\quad Q_0=DGS^2,\quad
       l=dgss',\quad j=s'h-sh'.
\end{equation*}
The level $l$ is squarefree. There are $\prec R H$ choices
of $r,r',h,h'$ with $j=0$, by factoring $rh'=r'h$.
Their normalized cost is $\prec H/R$. Otherwise complete
$m$ modulo $ql$. The result at each $d,q,r,r',h,h'$ is
\begin{equation*}
    \frac{M}{ql}\sum_{u\in\Z}\widehat W_2(u M/(ql))
                                    \mathrm{Kl}(u,a j;ql).
\end{equation*}
For $u=0$ use
\begin{equation*}
 \frac{(ql,aj)}{ql}\le\frac{(q,aj)}q\frac{(dg,j)}{dg}
                         \frac{(s,h)(s',h')}{ss'} .
\end{equation*}
Since $j\ne0$ is independent of $q,d,g$, the first two
ratios each have sum $\prec1$, allowing a divisor power for
the product $dg$. Summing next over $h,h'$ and finally over
$s,s'$ gives $\prec M H^2$ before normalization.
The relative cost is $\prec H^2/(DQR^2)\ll H/R$.

For $|u|\asymp U$, $|j|\asymp Y$ put
\begin{equation*}
       U_0=Q Q_0/M,\quad Y_0=S H_0,\qquad
       U_0Y_0=(Q Q_0)^2/x .
\end{equation*}
We have $U\ll x^\xi U_0$, $Y\ll SH$. Sum over $q$ by
Kuznetsov at infinity at level $l$. The argument giving
\eqref{eq:pres} applies with prefactor $M$, geometric modulus
$ql$ and $\cX=Q Q_0/\sqrt{|a|U Y}$. The test is
$W_1(q/Q)\widehat W_2(u M/(ql))$ and its scaled derivatives
satisfy the same bounds as in \eqref{eq:poisson}. Since
$Y\ll x^\xi ZY_0$ and $|a|\le Zx$, we have
\begin{equation*}
      \cX^{-2}=\frac{|a|UY}{(Q Q_0)^2}\ll x^{2\xi}Z^2 .
\end{equation*}
Thus the same integrations by parts bound the spectral tail,
including when $H_0<1$.
The geometric formula has no diagonal term, as in the proof
of \eqref{eq:rev}. We have $(l,a)=1$ and $Q_0\le\sqrt x$.
Thus the first square for the Maass cusp forms is at most
\begin{equation*}
           \prec Q_0\sqrt x\max(1,U_0Y_0/(UY))^\theta .
\end{equation*}
For the second square apply Proposition~\ref{prop:mixed}
to $dg,s,s'$ with $L=1$. The factorization of $dg$ costs
a divisor power. All coefficients on the factors, including
$\zeta'_{d,r}\ol{\zeta'_{d,r'}}$, are outside the two
polynomials. In that proposition the parameters are now
$DG,S,DR$ in place of $G,S,P$. Keeping $M_H=\max(1,H/S)\le G$
in the first term gives the bound $UH^2\cE_0$, where
\begin{equation*}
 \cE_0=G\frac{Y}{SH}+\ind_{Y>S}\sqrt{DG}
       \left(\frac{S^{1/4}}{H_1}+\frac{\sqrt S}{H_1^2}\right),
              \qquad H_1=\min(H,S).
\end{equation*}
After increasing $U$ to $U_0$ the product of the square
roots, including the prefactor and normalization, is at most
\begin{equation*}
 \prec \frac{x^{1/4}H}{G\sqrt{QM}}
                   \big\{\cE_0\max(1,SH_0/Y)^\theta\big\}^{1/2}.
\end{equation*}
For the first term use $Y\ll SH$. For $Y>S$ the maximum is
at most $H_+=\max(1,H_0)$. If $H\le S$, use $H_1=H$.
If $H>S$, then $S^{-3/2}\ll S^{-3/4}$ and
$H/(G^{3/4} S^{3/8})\le R^{1/8}\sqrt H$ since $H\le R=GS$.
We obtain
\begin{align*}
 &\prec Z^{O(1)}\frac{x^{1/4}}{\sqrt{QM}}
       \left\{H_0+D^{1/4}\left(R^{1/8}H_+^{(1+\theta)/2}
                         +R^{1/4}H_+^{\theta/2}\right)\right\}\\
 &\prec Z^{O(1)}\left(\sqrt{DQ/N}+x^{-1/4}(DR)^{3/4}\right).
\end{align*}
Indeed $QM=xH_0/(DR)$ and $H_+\ll x^\xi Z H_0$ for a
nonempty frequency block. The first term gives
$x^{-1/4}\sqrt D R\sqrt{DQ/N}$. For the other two use
$H_+\le R$ and $5/8+\theta/2<3/4$.

On the holomorphic and continuous spectra use
\eqref{eq:dils}, $Y\ll Q_0$ and
$\sum_j|c_j|^2\ll G H^2$ for the difference coefficients
of Section~\ref{sec:mixed}. For the two polynomials the
cost at one level is $\prec H\sqrt{GU(1+U/Q_0)}$.
There are $\prec Q_0$ choices of the factors. Since
$U_0/Q_0=Q/M$, the normalized bound is
\begin{equation*}
 \prec Z^{O(1)}\frac{\sqrt D R H_0}{\sqrt{QM}}
              \left(1+\sqrt{Q/M}\right)
 \ll Z^{O(1)}\left(\sqrt{DQ/N}+\frac{\sqrt D K R}x\right).
\end{equation*}
Taking square roots proves \eqref{eq:fixedfree}. For $D=1$
use $R\le x^{1/4}$ to obtain \eqref{eq:free}.
\end{proof}

For instance, if $K\le x^{3/4-\eta}$, any factorization
with $D=1$, $R\le x^{1/4}$ and $Q\le Nx^{-\eta}$ gives a
power saving for $Z$ a sufficiently small power of $x$.

\section{The bilinear estimate}\label{sec:dispersion}

We apply Linnik's dispersion method~\cite{linnik} in the form developed by
Maynard~\cite[Section~14]{maynardI}. See also
Lichtman~\cite[Proposition~4.5 and Lemma~4.6]{lichtman}
for large residues and Pascadi~\cite[Proposition~4.4]{pascadi}
for the choice of three factors. Runbo Li~\cite[proof of
Proposition~4.1]{runboli} retained the terms with $(qd,r_2)>1$.
We likewise allow common factors between the two parts of
the modulus. For the two choices of factors kept inside
Cauchy's inequality see also his Section~11. We shall impose a
coprimality condition on the difference of the two indices
before completing the long sum. This permits the factor $F$
in \eqref{eq:standard} to exceed either of the inner lengths.

\subsection{Divisor bounds}

Write $L=\log x$. For any fixed $C>0$,
\begin{equation}\label{eq:divisor}
 \sum_{\substack{n\le 3x\\ n\equiv a\bmod k}}\tau(n)^C
 \ll_C \frac{x}{k}L^{O_C(1)}
 \qquad((a,k)=1,\ k\le x^{2/3}).
\end{equation}
Also on any interval of length $O(x)$ in $[1,4x^2]$,
the sum of $\tau(n)^C$ is $\ll_C xL^{O_C(1)}$.
For both statements discard from the product for $n$ the
$O(1)$ prime factors larger than $x^{1/20}$. Group the others
successively, starting a new group whenever the product would
exceed $x^{1/10}$. All but the last group have product at least
$x^{1/20}$, so there are $O(1)$ groups.
Choosing the group with most divisors gives
\begin{equation*}
 \tau(n)^C\ll_C\sum_{\substack{d\mid n\\d\le x^{1/10}}}\tau(d)^{O_C(1)}.
\end{equation*}
One can use $d=1$ for the empty list. In \eqref{eq:divisor}
we have $(d,k)=1$, so there are $O(x/(kd)+1)\ll x/(kd)$
possible $n$. For the interval estimate there are $O(x/d)$.
This proves both assertions, since
$\sum_{d\le 4x^2}\tau(d)^C/d\ll_C L^{O_C(1)}$ by the Euler product.
For $k\le x^{2/3}$ and any fixed $B>0$, restricting $n$ in
\eqref{eq:divisor} to an interval of length $O(xL^{-B})$
replaces $x/k$ by $xL^{-B}/k$ with the same logarithmic loss,
since $xL^{-B}/(kd)\gg1$ for $d\le x^{1/10}$.

Fix $A_0,C,\delta>0$, choose $C_0,C_2$ sufficiently large in terms of
$A_0,C,\delta$, and put
\begin{equation}\label{eq:z}
 J_0=\left\lceil C_0\frac{\log L}{\log\log L}\right\rceil,\qquad
 z=x^{1/J_0},\qquad z_0=x^{1/(\log L)^3}.
\end{equation}
We assume throughout that $x$ is sufficiently large. For any $n$
factor $n=dm$ with $P^+(d)\le z<P^-(m)$. Then
\begin{equation}\label{eq:remove}
 \sum_{\substack{n\le x\\d>x^\delta\ {\rm or}\ \Omega(d)>C_2\log L}}
       \frac{\tau(n)^C}{n}\ll L^{-A_0}.
\end{equation}
For the second condition insert $(3/2)^{\Omega(d)-C_2\log L}$
and use the Euler product. For the first insert
$(d/x^\delta)^\alpha$ with
$\alpha=(\log J_0)/(2\log z)$. Partial summation gives
\begin{equation*}
 \sum_{p\le z}p^{-1+\alpha}
 \ll \log L+J_0^{1/2}\log J_0 .
\end{equation*}
For example, the excess over $\sum 1/p$ is at most
$\alpha J_0^{1/2}\sum_{p\le z}(\log p)/p$.
The terms of degree at least two in the logarithm of the product
are bounded for fixed $C$. The saving
$\exp(-\delta J_0\log J_0/2)$ gives \eqref{eq:remove} since
$J_0\log J_0\sim C_0\log L$ and $\sqrt{J_0}\log J_0=o(\log L)$.

\subsection{The lengths and the coefficients}

Let $MN\asymp x$, $N=x^\nu$, where $x^\eta\le N\ll x^{1/2}$
for a fixed $\eta>0$. We write the modulus as $\ell w=dqw$,
with $d\asymp D_0$, $q\asymp Q$, $w\asymp V$, all lengths at least one. Put
\begin{align*}
 & E=D_0Q,\qquad F=N/Q=x^f,\qquad QV=x^t,\qquad
          K=NV=x^c,\qquad V=x^v,\\
 & 1\le J=x^j\le I=x^i\le V,\qquad P=IJ=x^p .
\end{align*}
In particular $c=t+f$ and $v=c-\nu$. We assume
\begin{equation}\label{eq:bilsize}
                f,i\ge\eta,\qquad D_0\le x^\delta .
\end{equation}
Fixed multiples in the lengths are harmless.
For the estimate without a progression put
$a_0=\max(1/4,p)$. We require
\begin{equation}\label{eq:budget}
 \begin{aligned}
  &2c-1-p\le-\eta,\qquad c+p/2+a_0-1\le-\eta,\\
  &3p/4+a_0-t+\tfrac{7}{64}(c+t-4a_0)_+\le-\eta,\\
  &5p/8+a_0+f/2-1/2+\tfrac{7}{64}(c+t-4a_0)_+\le-\eta .
 \end{aligned}
\end{equation}
For the estimate with a progression we require $I=V$,
$p=v+j\le 1/4-\eta$, $E_1=t+\nu-1-j\le-\eta$ and one of
the following two sets of inequalities,
\begin{equation}\label{eq:three}
 \begin{aligned}
 &3v+j\le1/2,\qquad E_2\le-\eta,\\
 &3v+j\le1/2+f/2-2\eta,\qquad E_3\le-\eta,\qquad
               f\le v,
 \end{aligned}
\end{equation}
where
\begin{align*}
 E_2&=1/4-\nu+2c-1-f/2+(c+\nu+j-1)_+/2,\\
 E_3&=v+3f/4+5j/4-\nu/2 .
\end{align*}

If $3v+j\le1/2$ then in the second alternative one may
replace $E_3$ by
\begin{equation*}
              E_3^*=v+f/2+5j/4-\nu/2 .
\end{equation*}
We shall use two representations of the same sequence. Put
$I_1=I$, $I_2=J$ and $R_h=V/I_h$ for $h=1,2$. At each $d,q$
let
\begin{equation}\label{eq:tworep}
 \lambda_{d,q}(w)=
   \sum_{\substack{rs=w\\ r\asymp R_h,\ s\asymp I_h}}
    \xi_h(d,q,r,s)
                     \qquad (h=1,2).
\end{equation}
These are identities of sequences, with $P^-(rs)\ge z_0$
on the support. For some fixed $C>0$ suppose that
\begin{equation*}
   |\xi_h(d,q,r,s)|\le\tau(dqrs)^C,\qquad
   \operatorname{rank}(\xi_h(d,q,r,s))_{(q,r),s}\le T
\end{equation*}
for each $d$ and $h$. Take the entries outside the indicated
ranges to be zero.
We may restrict each factor in \eqref{eq:tworep} to integers
with least prime factor at least $z_0$. This has no effect
for $P^-(w)\ge z_0$ and gives zero on both sides otherwise.
We allow up to $\tau(d)^C$ copies of $d$, each with its own
coefficients and residue $1\le |a_d|\le x^{1+\kappa}$.
The sequences $\alpha_n,\beta_m$ on $n\asymp N,m\asymp M$ are
the same for all copies. Assume $|\alpha_n|\le\tau(n)^C$,
$|\beta_m|\le\tau(m)^C$ and $P^-(n)\ge z_0$ on the support
of $\alpha$. We require, for every $A_2,B_2>0$,
\begin{equation}\label{eq:sw}
  \sum_n\alpha_n\chi(n)\ll_{A_2,B_2} NL^{-A_2}
\end{equation}
for primitive nonprincipal characters $\chi$ of conductor
at most $L^{B_2}$.

The dependence on $q$ in \eqref{eq:tworep} is useful when
taking an absolute value over one factor of the modulus.
Maynard~\cite[Proposition~6.8 and Lemma~6.9]{maynard}
already allows joint coefficients at the start of the
dispersion argument. Under $EV\le Mx^{-\eta}$ the linear
term has no nonzero frequencies after truncation, as in
Maynard~\cite[proof of Proposition~12.1]{maynardI}.

\begin{proposition}\label{prop:type}
Assume \eqref{eq:bilsize} and either \eqref{eq:budget} or the
conditions for \eqref{eq:three}. Take $T=1$ and
$\lambda_{d,q}(w)=\lambda_d(w)$. In the case of \eqref{eq:budget}
with $EV\le Mx^{-\eta}$ one may instead use
\eqref{eq:tworep} with arbitrary dependence on $q$ as indicated
there and $T\le x^{\eta/10}$. For sufficiently small
$\delta,\kappa>0$ in terms of $\eta$, any $A>0$ and
$|\gamma_{d,q}|\le\tau(dq)^C$ we have
\begin{equation}\label{eq:type}
 \sum_{\substack{d,q,w\\(dqw,a_d)=1}}\gamma_{d,q}\lambda_{d,q}(w)
       \sum_{m,n}\beta_m\alpha_n\Delta_{a_d}(mn;dqw)
                      \ll_{A,C,\eta} xL^{-A}.
\end{equation}
The sum includes all copies of $d$. The implied constant
also depends on those in \eqref{eq:sw}.
\end{proposition}

\subsection{The variance in the short variable}

In the zero frequency we shall need the variance in
reduced classes modulo $\ell$. If $E\ll Nx^{-\eta/2}$,
then for all $A,C'>0$,
\begin{align}
 \sum_{\ell\asymp E}\tau(\ell)^{C'}\mathcal V(\ell)&\ll N^2L^{-A},
                                                 \label{eq:variance}\\
 \mathcal V(\ell)&=
 \sum_{b\bmod\ell}^{*}\left|\sum_{n\equiv b\bmod\ell}\alpha_n
      -\frac1{\varphi(\ell)}\sum_{(n,\ell)=1}\alpha_n\right|^2 .
                                                 \notag
\end{align}
It suffices to omit $\tau(\ell)^{C'}$ and increase $A$, by
Cauchy's inequality and the pointwise bound
$\mathcal V(\ell)\ll (N/E)\|\alpha\|_2^2$. By orthogonality,
\begin{equation*}
 \mathcal V(\ell)=\frac1{\varphi(\ell)}
  \sum_{\substack{l\mid\ell\\ l>1}}\sum_{\chi\bmod l}^{*}
       \left|\sum_{(n,\ell)=1}\alpha_n\chi(n)\right|^2 ,
\end{equation*}
where the star on a character sum denotes primitive characters.
We remove $(n,\ell)=1$ in the mean square. The squared norm
of the discarded sequence is at most
\begin{equation*}
 \sum_{\substack{p\mid\ell\\p\ge z_0}}
           \sum_{b\ll N/p}\tau(pb)^{2C}\ll NL^{O_C(1)}/z_0 .
\end{equation*}
Orthogonality over all characters modulo $l$ multiplies this
bound by at most $O(l(N/l+1))\ll N$, by Cauchy's inequality
in each class. Summing over $l\mid\ell$ and $\ell\asymp E$
with weight $1/\varphi(\ell)$ costs a power of $L$.

For the unrestricted primitive sums use
$\sum_{\ell\asymp E,\,l\mid\ell}1/\varphi(\ell)\ll L/l$.
For $l\le L^{C_3}$ apply \eqref{eq:sw} with $B_2=C_3$ and
$2A_2>A+C_3+3$. For $l\asymp U>L^{C_3}/2$, the
multiplicative large sieve
\cite[Chapter~7]{ik} gives a contribution
\begin{equation*}
 \ll\frac LU(N+U^2)NL^{O_C(1)}
 \ll N^2 L^{O_C(1)}(L^{-C_3}+E/N).
\end{equation*}
To recall the bound, write $S(y)=\sum_n\alpha_n e(ny)$.
Expansion by Gauss sums and orthogonality bound the primitive
second moment at $l$ by
$\varphi(l)l^{-1}\sum_{b\bmod l}^*|S(b/l)|^2$.
These fractions are spaced by $\gg U^{-2}$ on the circle.
Averaging $|S|^2$ on disjoint intervals of length $\asymp U^{-2}$
about them and adding $\int_0^1|(|S|^2)'|$ costs
$\ll(U^2+N)\|\alpha\|_2^2$ by Parseval and Cauchy's inequality.
Choose $C_3$ sufficiently large and sum the dyadic blocks.

\subsection{Centering the sum}

\begin{proof}[Proof of Proposition~\ref{prop:type}]
Write $a=a_d$ on each copy of $d$. We sum with $(\ell,a)=1$
and absorb $(w,a)=1$ into both representations
\eqref{eq:tworep} by deleting rows and columns. The first two inequalities of
\eqref{eq:budget} give $4c\le5/2-3\eta$ since $a_0\ge1/4$.
For \eqref{eq:three} we have $v+j\le 1/4-\eta$,
so $t+c=t+\nu+v\le1+v+j-\eta\le5/4-2\eta$.
In either case, as $t=c-f$ and $\nu\le1/2+O(1/L)$,
\begin{equation}\label{eq:slack}
 \begin{gathered}
 t\le5/8,\qquad t+c+3\nu/2\le2-\eta,\\
 E/N,\ E/M\ll x^{\delta-\eta},\qquad EV\ll x^{5/8+\delta},
 \end{gathered}
\end{equation}
by \eqref{eq:bilsize}, with $\delta<\min(\eta/4,1/100)$.
Each $\ell$ occurs at most $\tau(\ell)^{C+1}$ times.
Exclude $mn=a$ from the congruence at cost $\prec EV$ in
\eqref{eq:type}, since each $a\ne0$ has $\prec1$ divisors.
Put
\begin{align*}
 A_{d,q}(m)&=\sum_w\lambda_{d,q}(w)
               \sum_{\substack{mn\equiv a\bmod\ell w\\mn\ne a}}\alpha_n,\\
 C_{d,q}&=\frac1{\varphi(\ell)}
       \sum_{(n,\ell)=1}\alpha_n\sum_w\frac{\lambda_{d,q}(w)}w .
\end{align*}
Here $A_{d,q}(m)=0$ for $(m,\ell)>1$.
Write $\mathcal D_\ell=\tau(\ell)^{O_C(1)}L^{O_C(1)}$,
allowing the two exponents to change. The absolute weight
in \eqref{eq:tworep} is at most $\tau(\ell w)^{O_C(1)}$ in
either representation. Its harmonic sum is $\ll\mathcal D_\ell$
and the part on multiples of $p^b$ is $\ll\mathcal D_\ell/p^b$
for $b=1,2$. On the support,
\begin{equation*}
 \frac{w\varphi(\ell)}{\varphi(\ell w)}
       =\prod_{p\mid w,\,p\nmid\ell}(1-1/p)^{-1}
       =1+O(L/z_0).
\end{equation*}
Removing $(w,mn)=1$ in the principal term costs
$\ll\mathcal D_\ell/z_0$ in its harmonic sum, by summing
over the prime factors of $mn$ above the cutoff.
We can therefore replace this term by
$\ind_{(m,\ell)=1}C_{d,q}$ at total cost
$\ll xL^{O_C(1)}/z_0$.

Cauchy's inequality in $d,q,m$ costs $\ll ME L^{O_C(1)}$
in the first squared norm. With a smooth nonnegative majorant
$W$ of compact support in $(0,\infty)$ for the normalized
$m$ interval it suffices to show that
for every $A_3>0$,
\begin{equation}\label{eq:varm}
 \sum_{d,q,m}W(m/M)
       |A_{d,q}(m)-\ind_{(m,\ell)=1}C_{d,q}|^2
             \ll (MN^2/E)L^{-A_3}.
\end{equation}
For the constant square, use $|C_{d,q}|\ll (N/E)\mathcal D_\ell$
and
\begin{equation*}
 \sum_{(m,\ell)=1}W(m/M)
     =M\widehat W(0)\frac{\varphi(\ell)}{\ell}+O(\tau(\ell)).
\end{equation*}
The error is admissible by \eqref{eq:slack}.

\subsection{The linear term}

Restore $mn=a$ in the linear term of \eqref{eq:varm} at
cost $\prec NV$, which is admissible since
$NV/(MN^2/E)\asymp EV/x$. For $(n,\ell w)=1$, Poisson
summation in $m$ gives
\begin{equation*}
 \frac M{\ell w}\sum_h\widehat W(hM/(\ell w))\,
                       e_{\ell w}(ah\ol n).
\end{equation*}
The zero frequency in this sum over $m$, after summing in
$n,w$ with their coefficients, is
\begin{equation*}
  M\widehat W(0)\frac{\varphi(\ell)}\ell C_{d,q}
        +O\left(\frac{MN}{E z_0}\mathcal D_\ell\right),
\end{equation*}
by removing $(n,w)=1$ as above.

We give the separation used here and in the quadratic term.
Take $\sigma_0>0$ small and put $Z=x^{\kappa+3\sigma_0+2\delta}$.
For a modulus $\ell w$ or $\ell w_1w_2$ of size $U$, we
retain smooth dyadic blocks $|h|\asymp H$ with
$1\le H\ll x^{\sigma_0} U/M$. Fourier decay gives an error
$O(x^{-100})$ in all after sufficiently many integrations
by parts. Besides the Fourier transform, the smooth factors
include the reciprocal of the modulus multiplied by $U$ and
a phase with argument $ah$ divided by the product of the
modulus and an integer of size $N$. This argument is
$O(x^{\kappa+\sigma_0})$. In the variables divided by their
lengths the derivatives of total order $l$ are
$O_l(x^{l(\kappa+\sigma_0)})$ on inserting fixed smooth
cutoffs. Separate these variables by Fourier inversion,
restricting each dual variable to $[-Z,Z]$ with negligible
error. The absolute integral costs $Z^{O(1)}$, and the
weight on $h/H$ has parameter $Z$. The number of variables
here is bounded by an absolute constant.

For $EV\le Mx^{-\eta}$ no nonzero frequencies remain in
the linear term. Otherwise $\lambda_{d,q}(w)=\lambda_d(w)$.
Reciprocity gives
\begin{equation*}
 e_{\ell w}(ah\ol n)=
         e(ah/(n\ell w))\,e_n(-ah\ol{\ell w}).
\end{equation*}
At fixed separating variables on a block
$|h|\asymp H'\ll x^{\sigma_0} EV/M$, keep $d,q,n$ outside
Cauchy's inequality. For each copy of $d$ extend $\ell=dq$
in the nonnegative square to its whole interval, retaining
$(\ell,n)=1$. The contribution of the block is
\begin{equation*}
 \prec Z^{O(1)}\frac{MN}{E^2V}(EN)^{1/2}
               \sup\left(\sum_d\mathcal S_d\right)^{1/2},
\end{equation*}
where the supremum allows the separated weights and
\begin{equation*}
 \mathcal S_d=
 \sum_{n\asymp N}\sum_{(\ell,n)=1}W_0(\ell/E)
 \left|\sum_{\substack{w\asymp V\\(w,n)=1}}\sum_{|h|\asymp H'}
        b_{w,h}\,e_n(-ah\ol{\ell w})\right|^2 .
\end{equation*}
Here $W_0$ is a fixed smooth majorant and $b_{w,h}\prec1$
is independent of $n,\ell$.

Equal ratios $h/w=h'/w'$ give $\prec EN V H'$ by the divisor
bound for $hw'$. For unequal ratios complete $\ell$ modulo $n$.
With $b=a(hw'-h'w)\ne0$ the zero frequency is bounded by
$(E/n)(b,n)$ up to a constant. We have
$\sum_{n\asymp N}(b,n)\prec N$. The remaining frequencies
contribute for each $n$ at most
\begin{equation*}
 \prec\frac En\sqrt n\sum_{u\ne0}
       (u,n)^{1/2}(1+|u|E/n)^{-2}\prec\sqrt N ,
\end{equation*}
by the Weil bound for Kloosterman sums as in
Iwaniec and Kowalski~\cite[Corollary~11.12]{ik} and
$\sum_{1\le u\le Y}(u,n)^{1/2}\le Y\tau(n)$.
Consequently
\begin{equation*}
  \mathcal S_d\prec EN V H' + V^2(H')^2(E+N^{3/2}).
\end{equation*}
Thus the block, relative to $MN^2/E$, costs
\begin{equation*}
 \prec Z^{O(1)}
  \left\{D_0\left(\frac{H'}V+\frac{(H')^2}N+
                         \frac{(H')^2\sqrt N}E\right)\right\}^{1/2}.
\end{equation*}
The first term inside parentheses is $\ll x^{\sigma_0} E/M$.
The last dominates the second and is
$\ll x^{2\sigma_0+\delta+t+c+3\nu/2-2}$ by $EV=D_0x^t$
and $NV=x^c$. The conditions \eqref{eq:bilsize} and
\eqref{eq:slack} give a power saving for sufficiently small
$\delta,\kappa,\sigma_0$.

\subsection{Restrictions before Poisson summation}

Expand $|A_{d,q}(m)|^2$ with the first representation in
\eqref{eq:tworep} for $w_1=r_1s$ and the second for
$w_2=r_2t'$. For fixed $d,q$ we have
\begin{equation*}
    \ell w_i\mid mn_i-a,\quad
    y_i=|mn_i-a|/\ell>0,\qquad b_0=(n_1-n_2)/\ell\in\Z .
\end{equation*}
We impose
\begin{equation}\label{eq:restr}
 b_0\ne0,\qquad (n_1,n_2)=(w_1,w_2)=(w_1w_2,b_0)=1 .
\end{equation}
Require $s,t'$ squarefree in the case of \eqref{eq:budget}
and $w_1,w_2$ squarefree for \eqref{eq:three}. In the first
case we impose no condition between $r_1,s$ or between
$r_2,t'$. Thus for \eqref{eq:budget} the squarefree restrictions
can be imposed on the columns alone.

We verify the cost for each $\ell$ and copy. For fixed $m,n_1$
a failure of \eqref{eq:restr} permits
$O(L(N/(Ez_0)+1))$ choices of $n_2$. Suppose $n_2\ne n_1$.
If a prime $p\ge z_0$ divides both $n_i$, then $(p,\ell)=1$,
so $n_2\equiv0\bmod p$ and $n_2\equiv n_1\bmod\ell$ fix
$n_2$ modulo $\ell p$.
Otherwise choose a prime $p$ dividing $(w_1,w_2)$ or
$(w_1w_2,b_0)$. Then $p\ge z_0$, $p\nmid a$ and $p$ divides
both $y_i$, since in the latter case $\ell p\mid n_1-n_2$.
Thus $p\nmid m$ and $mn_2\equiv a\bmod\ell p$ fixes $n_2$
modulo $\ell p$, even when $p\mid\ell$.
There are $O(L)$ primes to consider, all dividing $n_1y_1$.

Failure of a squarefree condition gives $p^2\mid w_i$ for
some $z_0\le p\ll\sqrt V$. Since $\ell p^2\ll EV\ll x^{5/8+\delta}$,
the number of possible $m,n_i$ is
\begin{equation*}
 \ll\sum_{z_0\le p\ll\sqrt V,\,(p,a)=1}
     \sum_{\substack{u\asymp x\\u\equiv a\bmod\ell p^2}}\tau(u)
 \ll\frac{x L^{O(1)}}{E z_0}
\end{equation*}
by \eqref{eq:divisor} at a constant multiple of $x$.
Here $(a,\ell p)=1$. There are $O(N/E)$ choices for the
other index, by its congruence modulo $\ell$.

For given $m,n_1,n_2$ the absolute weight summed over all the
modulus factors is bounded by
$\tau(\ell)^{O_C(1)}\prod_{i=1}^2(\tau(mn_i)\tau(y_i))^{O_C(1)}$.
For every fixed $B>0$,
\begin{align*}
 &\sum_{\substack{m\asymp M,\ n\asymp N\\mn\equiv a\bmod\ell,\ mn\ne a}}
       \big(\tau(mn)\tau(|mn-a|/\ell)\big)^B\\
 &\qquad\le
 \sum_{\substack{u\asymp x\\u\equiv a\bmod\ell,\ u\ne a}}
       \tau(u)^{B+1}\tau(|u-a|/\ell)^B
          \ll (x/E)L^{O_B(1)} .
\end{align*}
Apply Cauchy's inequality and \eqref{eq:divisor}. For the
second factor, $|u-a|/\ell$ lies in at most two intervals of
length $O(x/E)$ in $[1,4(x/E)^2]$, by $\ell\ll x^{1/2}$
and $\kappa<1/4$. Use the interval estimate following
\eqref{eq:divisor}. Thus over all triples the sum of the
squares of the absolute weights is $\ll(xN/E^2)\mathcal D_\ell$,
by bounding a product by half the sum of the squares.
The number of discarded triples is
$\ll (xN/E^2)L^{O(1)}(1/z_0+E/N)$ by the preceding counts
and \eqref{eq:divisor} with modulus $\ell$. Cauchy's inequality
and summation over $d,q$ give a total error
\begin{equation*}
   \ll (MN^2/E)L^{O_C(1)}(1/z_0+E/N)^{1/2}.
\end{equation*}

Restore $mn_i=a$ for completion at cost $\prec NV$.
For instance $mn_1=a$ has $\prec1$ solutions per $d$,
$n_2\equiv n_1\bmod\ell$ has $O(N/E)$ choices, $w_2$
divides a nonzero integer and $w_1\asymp V$.
The generalized Chinese remainder theorem combines the two
congruences for $m$ into one modulo $\ell w_1w_2$. In addition
to \eqref{eq:restr} we need
$n_1\equiv n_2\bmod\ell$ and $(n_i,\ell w_i)=1$.
These suffice since $(\ell w_1,\ell w_2)=\ell$.

The zero frequency is, up to an admissible error,
\begin{equation*}
 M\widehat W(0)\sum_{d,q}\frac1\ell
 \left|\sum_w\frac{\lambda_{d,q}(w)}w\right|^2
 \left\{\frac1{\varphi(\ell)}
       \left|\sum_{(n,\ell)=1}\alpha_n\right|^2+\mathcal V(\ell)\right\}.
\end{equation*}
In fact, for $b_0\ne0$ remove $(w_i,n_i b_0)=1$ at cost
$\ll\mathcal D_\ell/z_0$ in the harmonic sums. A common prime
of the $w_i$, or a failure of squarefreeness, costs
$\ll\mathcal D_\ell\sum_{p\ge z_0}p^{-2}$. The unrestricted
absolute sum of $\alpha_{n_1}\ol{\alpha_{n_2}}$ on
$n_1\equiv n_2\bmod\ell$ is $\ll (N^2/E)L^{O_C(1)}$ by
Cauchy's inequality in each class. To restore $n_1=n_2$
or $(n_1,n_2)>1$ for $(n_1,\ell)=1$, use
$2|\alpha_{n_1}\alpha_{n_2}|\le|\alpha_{n_1}|^2+|\alpha_{n_2}|^2$.
Each fixed $n_i$ allows $O(L(N/(Ez_0)+1))$ other indices.
This gives the stated formula by the definition of $\mathcal V$.
Its first term cancels the combined main terms from the linear
and constant terms in \eqref{eq:varm}. The rest is admissible
by \eqref{eq:variance}.

\subsection{The second application of Cauchy's inequality}

For a representative $m_0$ of the combined class write
$m_0n_i=a+\ell w_i u_i$. Then
$n_2w_1u_1=ab_0+n_1w_2u_2$. Since $(n_2w_1,n_1w_2)=1$,
\begin{equation*}
 \frac{hm_0}{\ell w_1w_2}\equiv
       \frac{ah}{n_1\ell w_1w_2}
            +\frac{ab_0h\ol{n_2w_1}}{n_1w_2}\pmod1.
\end{equation*}
This identity, also used by Runbo Li~\cite[Lemma~3.2]{runboli},
permits common factors of $\ell$ with either $w_i$.
After taking out $M/(EV^2)$, separate the smooth factors as in
the linear term, using $\ell,n_1,r_1,r_2,s,t',h$ divided by
their respective lengths. The first phase is included in
these factors. For the remaining phase we have
\begin{equation*}
 1\le |b_0|\ll F/D_0,\qquad
 1\le H\ll x^{\sigma_0} EV^2/M\ll x^{\sigma_0+\delta}K^2/(xF).
\end{equation*}

Fix a copy of $d$ and the separating variables. Keep
$b_0,n_1,n_2,r_1,r_2$ outside Cauchy's inequality.
We recover $q=(n_1-n_2)/(db_0)$ from these variables, as in
the proof of Pascadi~\cite[Lemma~4.2]{pascadi}. Thus coefficients
depending only on $q,r_1,r_2$ may stay outside the inner sum.
With $B_1=NR_1$ and $C_1=NR_2$, their
number is
\begin{equation*}
 \ll R_1R_2\sum_{1\le |b_0|\ll F/D_0}
            N\left(\frac N{d|b_0|}+1\right)
      \ll B_1 C_1 L/d .
\end{equation*}
Apart from $(n_i,\ell)=1$ the restrictions
$(n_1,n_2)=(w_1,w_2)=(n_1,w_1)=(n_2,w_2)=1$
combine into $(n_2r_1s,n_1r_2t')=1$.
Both inner variables are squarefree and coprime to $ab_0$.
The first satisfies $s>1$ since $i\ge\eta$.
Every other condition is either on the outer tuple or on an
individual inner variable once the tuple is fixed.

Only now do we use the rank bounds. For each $h\in\{1,2\}$
in \eqref{eq:tworep}, divide row $(q,r)$ by $\tau(dqr)^C$.
The entries are then bounded by $\tau(s)^C$. If the rank
is $t_h>0$, choose a minor of order $t_h$ of largest absolute
determinant before imposing any restrictions involving $b_0$.
Its rows span the row space, and Cramer's rule on its columns
expresses every row as a combination of these rows with
coefficients of modulus at most one. If either rank is zero
the contribution vanishes. The row multipliers, including
$\tau(dqr)^C$, stay outside the inner sum. This argument costs
no factor of $T$ in the discarded terms or in the zero frequency,
where we used the original entries throughout.

In the case of \eqref{eq:budget} put $b=n_2r_1$, $n=n_1r_2$.
At fixed $b_0,b,n$ the multiplicity is at most $\tau(b)\tau(n)$.
For each pair of basis rows the inner coefficients are independent
of $b,n$. Apply Cauchy's inequality for each such pair and
extend $b,n$ in the nonnegative square with fixed smooth
majorants. Summing over the at most $T^2$ pairs gives at
this $d,H$ the bound
\begin{equation}\label{eq:cauchy}
 \prec Z^{O(1)}\frac{M}{EV^2}
    \left(\frac{B_1 C_1}d\right)^{1/2} T^2
    \sup\left(\sum_{1\le |b_0|\ll F}\cu'_{b_0}\right)^{1/2},
\end{equation}
with \eqref{eq:otherU}. The supremum allows the separated
weights and the two basis rows. Put $H_0=ZK^2/(xF)$.
Then $H\le H_0$ and $FH_0/P\le Zx^{-\eta}\le1/10$ for
sufficiently small parameters. Apply
Proposition~\ref{prop:ordinary}. Since $f=c-t$, we have
\begin{equation*}
 y_0=x^{4a_0},\qquad
 \Omega^{7/64}=\max(1,K^2/(Fy_0))^{7/64}
              =x^{(7/64)(c+t-4a_0)_+}.
\end{equation*}
The four terms in \eqref{eq:standard} therefore give the
exponents in \eqref{eq:budget}, apart from powers of $Z$.
Thus the sum under the square root in \eqref{eq:cauchy}
is $\prec B_1 C_1 P^2 Z^{O(1)} x^{-\eta}$.

In the case of \eqref{eq:three}, $r_1=1$ by roughness since
$R_1=1$. Write $r=r_2$, $R=V/J$. We retain
$n_2\equiv n_1\bmod |b_0|$ in the nonnegative square.
Now $r$ is squarefree and $(r,ab_0)=1$. At fixed $r$ we
can impose $(s,r)=(t',r)=1$ on the two inner coefficients,
using respectively $(w_1,w_2)=1$ and squarefreeness of $w_2$.
With $b=n_2$ and $n=n_1$ this gives precisely \eqref{eq:U}.
Here $T=1$, $B_1 C_1=N^2 R$, and in \eqref{eq:cauchy} the
sum under the square root is replaced by $\cW$.
We have $H/P\ll x^{\sigma_0+\delta+t+\nu-1-j}$.
Thus $H\le P$, and $FH\le ZK^2/x$. Since $Q\ge1$ we have
$F\le N$. For the first alternative in \eqref{eq:three}
use \eqref{eq:direct} with $RP^2=x^{3v+j}$.
Here $K^2/(xR)=x^{c+\nu+j-1}$,
giving $E_2$ for the second exponent.

For the second alternative we use \eqref{eq:directcommon}.
In the separation before \eqref{eq:cauchy} we take the
absolute integral outside the entire sum for a fixed copy
of $d$ and a fixed frequency block. Thus the Fourier variables
are common to all $b_0$ when we apply Cauchy's inequality.
The factors involving $d,q,n_1,n_2,r$ stay outside the inner
sum. Since each matrix has rank at most one, the
coefficients on $s,t'$ at fixed $r$ are independent of $b_0$
apart from $(s t',b_0)=1$. Also
$F\le I$ since $f\le v$.
Write $d'=3v+j-1/2$, so $y_1=x^{1+2(d')_+}$.
The exponent contributed by the term with the maximum
in \eqref{eq:directcommon}, including its prefactor, is
\begin{equation*}
 \tfrac12\{d'+(d')_+-f+\theta(f-2(d')_+)_+\}.
\end{equation*}
Since $2d'\le f-4\eta$, this is $(1-\theta)(d'-f/2)$ for
$d'\ge0$ and at most $(d'-f/2)/2$ otherwise. Both bounds
are at most $-\eta$ since $\theta<1/2$.
The exponent contributed by the remaining term is
\begin{align*}
 &\tfrac12\{d'+(d')_+-f\}+f+3j/4+1/4-c/2\\
 &\qquad=v+f/2+5j/4-\nu/2+(d')_+/2\le E_3 .
\end{align*}
For $d'\le0$ it equals $E_3^*$, proving the stated
improvement.
In both cases we obtain
$\cW\prec N^2 RP^2 Z^{O(1)}x^{-\eta}$.

In both cases
\begin{equation*}
  \frac{M}{EV^2} B_1 C_1 P=\frac{MN^2}E,\qquad
  \sum_{d\asymp D_0}\frac{\tau(d)^C}{\sqrt d}\prec x^{\delta/2}.
\end{equation*}
Summing over copies and frequency blocks gives a relative
cost $\prec Z^{O(1)} x^{\delta/2+\eta/5-\eta/2}$.
The exponents of $Z$ are absolute. We take $\delta,\kappa,\sigma_0$
sufficiently small in terms of $\eta$ to save a fixed power
here and in the linear term. This proves \eqref{eq:varm}
and hence \eqref{eq:type}.

\end{proof}

\subsection{A fourth moment over rational numbers}

When $J=1$ we can also estimate the square before dropping
the relation between $b_0$ and $n_1-n_2$. We use the discrete
additive large sieve for rational numbers of M.~P.~Young~\cite[Theorem~1.2]{youngrat}.
In dual form it gives
\begin{equation*}
 \sum_{\substack{mn\sim W\\(m,n)=1}}
 \left|\sum_{\substack{q\sim Q\\(q,mn)=1}}
       \sum_{u\bmod q}^{*} z_{q,u}\,e_q(um\ol n)\right|^2
      \prec (W+Q^2)\sum_{q\sim Q}\sum_{u\bmod q}^{*}|z_{q,u}|^2.
\end{equation*}
Here $m,n$ are positive integers. To see the precise form
we need, take the transpose and apply Parseval on
$(\Z/q\Z)^\times$. For a character $\chi\bmod q$ induced by
a primitive character of conductor $r$, write $q=dr$.
The Gauss sum satisfies $|\tau_q(\chi)|^2\le r$, so the weight
$|\tau_q(\chi)|^2/\varphi(q)$ is $\prec 1/d$.
For fixed $d$ insert $\ind_{(mn,d)=1}$ in the coefficients.
The reduced fractions $m/n$ are distinct and have product
height $\operatorname{ht}(m/n)=mn<2W$ in Young's notation.
Young's multiplicative large sieve~\cite[Theorem~1.3]{youngrat}
with conductor at most $2Q/d$ now gives the bound by duality, since
\begin{equation*}
     \sum_{d\le 2Q}\frac1d\left(W+\frac{Q^2}{d^2}\right)
                   \prec W+Q^2 .
\end{equation*}
We use this estimate to bound a fourth moment in which the
fractions in the inner sum need not be reduced.

\begin{lemma}\label{lem:ratfour}
For $I,H,M_1,M_2\ge1$ and $|a_{s,h}|\prec1$ supported on
$s\asymp I$ and $0<|h|\ll H$, put
\begin{equation*}
                  T(m,n)=\sum_{(s,n)=1}\sum_h a_{s,h} e_s(hm\ol n).
\end{equation*}
Then
\begin{equation*}
 \sum_{\substack{1\le m\le M_1,\ 1\le n\le M_2\\(m,n)=1}}
           |T(m,n)|^4
   \prec (M_1M_2+I^4) H^2(I+H)^2.
\end{equation*}
\end{lemma}
\begin{proof}
Write $A(\alpha)=\sum_{h/s=\alpha\bmod 1}|a_{s,h}|$.
For additive convolution on $\mathbb Q/\mathbb Z$ we first show
\begin{equation}\label{eq:ratenergy}
                       \|A*A\|_2^2\prec H^2(I+H)^2.
\end{equation}
For the corresponding energy bound for sets of reduced fractions
see Bloom and Maynard~\cite[Theorem~2]{bloommaynard}. We give a
direct proof with the multiplicities above.
By the triangle inequality in the fourth moment on the dual
of the finite group generated by the fractions, we may first
fix $d=(s,h)$. Put $S=I/d$, $V=H/d$, and collect the numerators
modulo each reduced denominator $r=s/d$ in a function $b_r$.
Then $\|b_r\|_2^2\prec V(1+V/S)$ and $b_r$ is supported on
units. In a relation $\sum_{i=1}^4\pm u_i/r_i=0\bmod 1$
put $\ell=[r_1,r_2,r_3,r_4]$. Each prime power
$p^a\parallel\ell$ divides at least two of the $r_i$,
since the numerators are units. For fixed denominators the total
weight is at most
\begin{equation*}
                 \frac{\sqrt{r_1r_2r_3r_4}}{\ell}
                                  \prod_i\|b_{r_i}\|_2 .
\end{equation*}
Indeed, put $a_i=v_p(r_i)$ and fix the components away
from $p$. Choose two indices with $a_i=a$. Their numerator
components modulo $p^a$ are related by an affine bijection
once the other two are fixed. Apply Cauchy's inequality to
this pair and use $\|b\|_1\le p^{a_i/2}\|b\|_2$ for each
remaining component modulo $p^{a_i}$. The cost at $p$ is
$p^{(\sum_i a_i)/2-a}$. Iterate over the primes, taking the
successive $\ell^2$ norms. There are at most $\tau(\ell)^4$
choices of the denominators for each $\ell\ll I^4$.
The harmonic sum over $\ell$ thus gives $\prec V^2(S+V)^2$.
The fourth roots sum over $d$ with a harmonic loss, proving
\eqref{eq:ratenergy}.

First require $(s,mn)=1$ in $T$. In $T^2$ let $u/q$ be
the reduced sum of the two fractions modulo one and let
$\ell$ be the least common multiple of their original
denominators. Keep $(q,mn)=1$. At the primes of $\ell$
outside $q$ use M\"obius inversion for the remaining
coprimality with $m,n$. The resulting divisors $b\mid m$,
$c\mid n$ satisfy $bcq\mid\ell$, since $(m,n)=1$.
Separate $b,c$ by Cauchy's inequality at a divisor cost,
and substitute $m=b m'$, $n=c n'$. For each fixed $b,c$
this permutes the reduced numerators by $u\mapsto ub\ol c$.
The squared norm of the coefficients is bounded by
\eqref{eq:ratenergy}. In the nonnegative sum keep
$(m',n')=(q,m'n')=1$, with the condition involving $q$
inside the sum over the fractions. Apply the dual of
Young's inequality on dyadic intervals of $m'n'$ and $q$.
Since $q\ll I^2/(bc)$, its cost is
\begin{equation*}
        \prec\left(\frac{M_1M_2}{bc}+\frac{I^4}{b^2c^2}\right)
                           H^2(I+H)^2 .
\end{equation*}
This includes $q=1$ by direct summation. Sum over $b,c$.
Finally split the original $T$ according to $d=(s,m)$,
using H\"older's inequality over divisors of $m$. With
$s=d s'$, $m=d m'$ the phase becomes $e_{s'}(hm'\ol n)$
and $(s',m'n)=1$. Drop $(d,n)=1$ in the outer nonnegative
sum. Apply the preceding bound with $M_1/d$ and
$\max(1,I/d)$ in place of $M_1$ and $I$. Since $d\ll I$
on a nonempty range, summation over $d$ costs at most a logarithm.
\end{proof}

The multiplier in the next lemma varies inside the set of
rational points. To make the gain from this explicit we use
an upper bound on the number of triples at each divisor of $a$.

\begin{lemma}\label{lem:injective}
Suppose $1\le H\le I\le K$, $1\le F\le I$, $B=K/I$,
and $a$ is a nonzero integer of polynomial size. Let
$\mathcal S$ be a set of triples $b\asymp B$, $k\asymp K$,
$0<|d|\ll F$, with
\begin{equation*}
 (b,k)=(d,bk)=1,\quad k\nmid a,\qquad
 \#\{(b,k,d)\in\mathcal S:g\mid k\}\prec BK/g
                       \quad(g\mid a).
\end{equation*}
For $\psi$ as in \eqref{eq:otherU} and common divisor bounded
coefficients $\alpha_s$ on $s\asymp I$, one has
\begin{align*}
 \frac1{BK I^2}\sum_{\mathcal S}
   \left|\sum_{\substack{s\asymp I\\(s,k)=1}}\alpha_s
                 \sum_h\psi(h/H)e_k(adh\ol{bs})\right|^2
     \prec Z^{O(1)}\left(\frac H{\sqrt I}
                                +\frac{I H^{3/2}}K\right).
\end{align*}
The condition $(s,d)=1$ may be imposed.
\end{lemma}
\begin{proof}
For the optional condition independently color the primes
of $s$ and $d$ as in the proof of \eqref{eq:directcommon}.
We can fix the colors, with a divisor loss, so the coefficients
are common. Only the sets of prime divisors enter
this coloring. Let $0<y<k$ represent $ad\ol b\bmod k$, and put
$L=I/H$. Fix $g=(a,k)$ and write $k=gn$, $y=g y'$. Take
$m=y'+jn$ for every $1\le j\le L$. Here $(m,n)=1$.
Each $(m,n)$ determines $k$ and $y$. Two representations give
\begin{equation*}
                  d b'-d'b\equiv0\pmod n .
\end{equation*}
Thus the reduced fractions $d/b$ lie in an interval of length
$O(F/B)$ and are spaced by $\gg n/B^2$. The multiplicity
is $\ll 1+FB/n\ll g$ since $F\le I$.
Reciprocity gives
\begin{equation*}
       e_k(adh\ol{bs})=e_s(-hm\ol n)e(hm/(sn)).
\end{equation*}
The last factor has bounded normalized derivatives in
$h/H,s/I,m/(nL)$ and separates by Fourier inversion.
Keep $(s,g)=1$ in the common coefficients.
By Lemma~\ref{lem:ratfour} the fourth moment over these
triples is
\begin{equation*}
 \prec Z^{O(1)} g L^{-1}(K^2L/g^2+I^4)(I H)^2 .
\end{equation*}
Here we have divided by the number $\lfloor L\rfloor\gg L$
of lifts of a triple. Apply Cauchy's inequality at this $g$.
The factor $g$ cancels against the bound $\prec BK/g$ for
the number of triples. Summing over $g\mid a$ proves the lemma.
\end{proof}

\begin{corollary}\label{cor:extra}
In Proposition~\ref{prop:type} suppose that
\begin{equation*}
 t\le5/8,\qquad t+c+3\nu/2\le2-\eta .
\end{equation*}
If $J=1$ and $F\le I$, we may replace \eqref{eq:budget} by
\begin{equation}\label{eq:ratcondition}
      c+t-1-i/2\le-\eta,\qquad i+c/2+3t/2-3/2\le-\eta .
\end{equation}
We retain \eqref{eq:bilsize} and the same permission to use
\eqref{eq:tworep} with dependence on $q$ when $EV\le M x^{-\eta}$.
\end{corollary}

\begin{proof}
The extra size assumptions give \eqref{eq:slack}, so we can
follow the proof of Proposition~\ref{prop:type} up to its
second application of Cauchy's inequality, using the squarefree
conditions on $s,t'$ alone. Take the absolute integral outside
the sum over $b_0$ at fixed $d,H$. For each pair of basis rows
the coefficients on $s,t'$ are independent of $b_0$ apart from
the condition $(st',b_0)=1$. Here $t'=1$ by roughness. Before enlarging
the nonnegative sum, form the set of triples
\begin{equation*}
         (b,k_1,b_0)=(n_2r_1,n_1r_2,b_0),
      \qquad b\asymp B_1=K/I,\quad k_1\asymp C_1=K .
\end{equation*}
The multiplicity is $\prec1$. By \eqref{eq:restr} and the
coprimalities preceding \eqref{eq:cauchy},
$(b,k_1)=(b_0,bk_1)=1$. Also $r_2=w_2$ is prime to $a$
and is greater than one since $V\ge I\ge x^\eta$. In
particular $k_1\nmid a$. For $g\mid a$ the condition
$g\mid k_1$ forces $g\mid n_1$. Since $d b_0\mid n_1-n_2$,
the number of triples with $g\mid k_1$ is
\begin{equation*}
  \ll R_1 R_2 \frac N g
       \sum_{1\le |b_0|\ll F/D_0}
                     \left(\frac N{d |b_0|}+1\right)
  \prec \frac{B_1 C_1}{dg}.
\end{equation*}
Thus we can apply Lemma~\ref{lem:injective} to this set
in place of enlarging it separately at each $b_0$.
Here $H\le Z x^{c+t-1}\le I$ by the first inequality in
\eqref{eq:ratcondition}. The two terms of that lemma have
exponents bounded by the two left sides of \eqref{eq:ratcondition},
apart from powers of $Z$. Consequently the sum inside the
square root in \eqref{eq:cauchy}, with the triples restricted
as above, is $\prec B_1 C_1 I^2 Z^{O(1)}x^{-\eta}$.
The factors outside the square root, including $T^2$,
are unchanged. The final summation is the
same as in Proposition~\ref{prop:type}.
\end{proof}

\subsection{The divisor determining the residue}\label{sec:prefix}

Keep the rule in \eqref{eq:res} fixed and write $Y_0=x^\sigma$
for its cutoff, even when we change the scale of the prime
sum. Let $z\ge z_*$ and write $k_z$ for the part of $k$
composed of primes up to $z$. Put
\begin{equation*}
        d(k)=\mathop{\rm lcm}(k_z,h(k))\le k_zY_0^2 .
\end{equation*}
We include the prime that first takes the product above $Y_0$.
Deleting it could allow a smaller prime to be chosen in its
place and change the residue.

Exclude $k$ if some prime $p>z$ dividing $h(k)$ occurs at
least twice in $k$. For a positive integer $d$ require
that $d/d_z$ be squarefree and divide $h(d)$.
Let $\mathcal P_d$ consist of the primes $p>z$ with
$p\nmid d$ and $h(dp)=h(d)$. The remaining integers
have the disjoint decomposition
\begin{equation}\label{eq:partition}
 k=dm,\qquad p\mid m\ \Longrightarrow\ p\in\mathcal P_d ,
 \qquad d=d(k).
\end{equation}

To see this, deleting any unchosen prime factors above $z$
preserves $k_*$ and every choice in succession, including
the reason for stopping. Thus $d=d(k)$ has $h(d)=h(k)$,
and each prime in $k/d$ is in $\mathcal P_d$ by the exclusion
of squares. Conversely, $h(dp)=h(d)$ means that the lists
are identical, since the product and $d_*$ determine the
list. At every step an added prime $p\in\mathcal P_d$
is either absent from the prescribed subset or comes after
the chosen prime. If the procedure stops for lack of a
divisor, $p$ is absent from that last subset. These tests
hold simultaneously for any number of added primes, even
with repetitions. Hence
\begin{equation*}
 (dm)_z=d_z,\qquad h(dm)=h(d),\qquad d(dm)=d,\qquad
                    a(dm)=a(d) .
\end{equation*}
In particular $d(dm')=d$ for every $m'\mid m$.

At the scale $x$ of the estimate take $Y_0\le x^{\delta/3}$
and choose $z$ by \eqref{eq:z}, using $\delta/3$ for
$\delta$ in \eqref{eq:remove}.
We may restrict to
\begin{equation}\label{eq:sampled}
           d\le x^\delta,\qquad \Omega(d)\le C_2\log L
\end{equation}
at a cost $\ll xL^{-A}$ for every prescribed $A$ in our
prime sums. In fact for $k\le x^{5/8}$ the trivial cost is
$\ll x/\varphi(k)$ times a fixed divisor power.
The excluded squares cost $\ll x L^{O(1)}\sum_{p>z}p^{-2}$.
For $k_z>x^{\delta/3}$ use \eqref{eq:remove}, and for
$\Omega(d)>C_2\log L$ use the same Euler product with
$\Omega(k)$ in place of $\Omega(d)$. These estimates apply
before the convolution is separated. For fixed $d$ we can
now use $a(d)$ on the entire remaining support. The condition
on the primes of $m$ may be imposed on each factor separately.

\section{Factorization in the prime variables}\label{sec:factors}

For Proposition~\ref{prop:type} we need a single list of factors
of the weight. We first use only the support conditions, leaving
the coefficients until after $d$ is fixed in \eqref{eq:partition}.

For a finitely supported sequence $a$ put
\begin{equation*}
 P_a(\mathbf Z)=\sum_n a(n)\mathbf Z^{\mathbf v(n)},\qquad
 \mathbf Z^{\mathbf v(n)}=\prod_{p\mid n}Z_p^{v_p(n)} .
\end{equation*}
Dirichlet convolution corresponds to multiplication.
For the support bound put $\rho(P_a)=\max\{n\mid a(n)\ne0\}$ for $P_a\ne0$.
Then $\rho(PP')=\rho(P)\rho(P')$ since the largest index occurs
in only one way.

For a point mass at $n$, taking the last occurrence of each
prime $p\mid n$ in \eqref{eq:atoms} gives the criterion of Pham Van
Khanh~\cite[Lemma~7.2 and Theorem~7.3]{khanh}. For a general sequence
the irreducible factors of its polynomial take the place of the primes.
This answers question~(4) in Section~9 of \cite{khanh} for nonnegative
sequences with complex factors as in Definition~7.1 there.

\begin{lemma}\label{lem:atoms}
Let $j\ge1$ be an integer, $D\ge1$ and $\lambda$ a nonzero
finitely supported complex sequence. Write
$P_\lambda=cP_1\cdots P_m$ as a product of nonconstant
irreducibles over $\C$, with $a_i=\log_x \rho(P_i)$ in decreasing
order. Then \eqref{eq:factor} holds for every choice of
$D_i\ge1$ with $D_1\cdots D_j=D$ if and only if
\begin{equation}\label{eq:atoms}
                \sum_{h<i}a_h+j a_i\le\log_x D
                          \qquad(1\le i\le m).
\end{equation}
\end{lemma}

\begin{proof}
By unique factorization, each decomposition into $j$ polynomials
partitions this list up to constants. Taking all $j$ bounds equal
gives $a_1\le(\log_x D)/j$ if the list is nonempty. Take $j-1$
of the bounds equal to $x^{a_i-\xi}$ with $0<\xi<a_i$.
The first $i$ factors must all go into the remaining product.
Letting $\xi$ tend to zero gives \eqref{eq:atoms}. Conversely,
place the factors in order. At step $i$ the sum of the remaining
logarithmic lengths is at least $j a_i$, so at least one of them
suffices. This last argument works for arbitrary factors and
includes the empty list.
\end{proof}

We return to $j=2,3$ and $0\ne\lambda\in\cL_j(D,B)$ with $D\le x$.
A bound on the convolution need not hold for its factors.
For a prime $p$ put $\alpha=(1+\sqrt5)/2$. By Lemma~\ref{lem:atoms},
$1-Z_p-Z_p^2=(1-\alpha Z_p)(1+\alpha^{-1}Z_p)$
represents a member of $\cL_j(p^{j+1},0)$. Equal bounds
$D_i=p^{1+1/j}$ force the linear factors into different groups.
If all coefficients were bounded by one, all constant terms would
have modulus one, forcing a coefficient of modulus $\alpha>1$.

Keep the factors with $a_i>2\delta$ separate. Group the rest
in order, starting a new product whenever the next entry would
take the sum above $2\delta$. Two consecutive groups from this
part have combined length greater than $2\delta$. We get
$h\ll1/\delta$ polynomials $G_l$, absorbing $c$ in the first
one and using a single constant factor for a constant polynomial.
Let $b_1\ge\cdots\ge b_h$ be the decreasing rearrangement of
any $b'_l\in[0,\log_x \rho(G_l)]$. With $S=\rho(P_\lambda)$
as in Section~\ref{sec:refinements}, we have
\begin{equation}\label{eq:groupedatoms}
       \sum_{l<i} b_l+j b_i\le\log_x D+4\delta,\qquad
       \sum_l b_l\le\log_x S\le\log_x D .
\end{equation}
For the maximum lengths this follows from \eqref{eq:atoms}
when $b_i>2\delta$, and from the total length otherwise.
Decreasing individual entries cannot increase any order statistic.

\subsection{The coefficient bound}

Write $\|P\|$ for the largest modulus of a coefficient of $P$.
Pouly~\cite[Section~5]{poulyheightproduct} uses the same projection
as below for two Dirichlet polynomials.

\begin{lemma}\label{lem:mahler}
If $P=\prod_l F_l$ is a polynomial of total degree at most
$J$ in finitely many variables and $J\ge 1$ is an integer, then
\begin{equation*}
                    \prod_l\|F_l\|\le(2J)^J\|P\|.
\end{equation*}
\end{lemma}

\begin{proof}
Assume $P\ne0$. Choose a monomial attaining $\|F_l\|$ in each
factor and set all variables absent from these monomials equal
to zero. This preserves the norms on the left and can only
decrease the one on the right. At most $J$ variables remain,
since $\sum_l\deg F_l=\deg P$.

For the exponential $\mathfrak m(H)$ of the mean of $\log|H|$
on the unit torus, Mahler~\cite[Section~2, (3)]{mahler} gives
\begin{equation*}
 |[\mathbf Z^\alpha]H|
   \le \mathfrak m(H)\prod_r\binom{\deg_{Z_r}H}{\alpha_r}
   \le J^{|\alpha|}\mathfrak m(H)
                   \qquad(\deg H\le J).
\end{equation*}
The chosen degrees sum to at most $J$. By multiplicativity,
the inequality of arithmetic and geometric means and Parseval,
\begin{equation*}
 \prod_l\|F_l\|\le J^J\mathfrak m(P)
        \le J^J\binom{2J}J^{1/2}\|P\|\le(2J)^J\|P\|,
\end{equation*}
as there are at most $\binom{2J}J$ monomials after projection.
\end{proof}

We now use $J_0,z$ from \eqref{eq:z}. The use of the circle
of radius $1/2$ for the primes dividing $d$ keeps all
coefficients of the specialized product bounded by a fixed
power of $L$.

\begin{lemma}\label{lem:specialize}
Let $\lambda$ be any sequence supported on $k\le x$ with
$|\lambda(k)|\le\tau(k)^B$ and write
$P_\lambda=G_1\cdots G_h$ in any way. Let $d$ satisfy \eqref{eq:sampled} and let $\mathcal P_d$
be as in Section~\ref{sec:prefix}. On integers $m$ with all
prime factors in $\mathcal P_d$, the sequence $\lambda(dm)$
is an integral of
convolutions $(g_1*\cdots*g_h)(m)$ with total variation
$L^{O(1)}$, uniformly in $d$. Here $|g_l|\le1$ and $g_l$
is supported on divisors of indices occurring in $G_l$,
with all prime factors of those divisors in $\mathcal P_d$.
\end{lemma}

\begin{proof}
Put $Z_p=0$ for $p\notin\mathcal P_d$ with $p\nmid d$, and $Z_p=e(t_p)/2$
for $p\mid d$. Write $F_l$ for the resulting polynomial
from $G_l$. The coefficient of index $m$ in $\prod_l F_l$ is
\begin{equation*}
 \sum_{\substack{r\ge1\\p\mid r\,\Rightarrow\,p\mid d}}
       \lambda(rm)2^{-\Omega(r)}
                      e\left(\sum_{p\mid d}v_p(r)t_p\right),
\end{equation*}
where $r$ runs over positive integers supported on the primes
of $d$. Since $m\le x$ for a nonzero coefficient and $z^{\Omega(m)}
\le m$, the product has total degree at most $J_0$. Also $(r,m)=1$,
so each coefficient is bounded by
\begin{equation*}
       2^{BJ_0}\left(\sum_{l\ge0}(l+1)^B2^{-l}\right)^{\omega(d)}
                       \ll L^{O(1)} .
\end{equation*}
Lemma~\ref{lem:mahler} gives $\prod_l\|F_l\|\ll L^{O(1)}$
since $J_0\log J_0\ll\log L$. Divide each $F_l$ by its norm.
The support assertion follows since specialization only removes
prime powers from the indices. To extract $r=d$ integrate on
the unit cube with weight
\begin{equation*}
 2^{\Omega(d)}e\left(-\sum_{p\mid d}v_p(d)t_p\right)
                   \prod_l\|F_l\|\prod_{p\mid d}\dd t_p .
\end{equation*}
Take zero weight and zero normalized factors when any $F_l$
vanishes identically. The total variation is at most
\begin{equation*}
 2^{\Omega(d)+BJ_0}(2J_0)^{J_0}
 \left(\sum_{l\ge0}(l+1)^B2^{-l}\right)^{\omega(d)}
 \ll L^{O(1)} .
\end{equation*}
\end{proof}

\section{Choosing the factors for ordinary weights and the lower sieve}\label{sec:ranges}

The same choice of factors works for both weights. In the lower
sieve the condition at the second prime gives a stronger bound
for the second largest factor.

All lengths in this section are logarithms to base $x$. Let
$b_1\ge b_2\ge\cdots\ge b_k\ge0$ be the lengths of the factors
of the modulus, with zeros appended when necessary. Write
\begin{equation}\label{eq:order}
 B_i=\sum_{l<i}b_l,\qquad B_i+2b_i\le A_0,\qquad
 t=\sum_i b_i .
\end{equation}
For a small $\varpi>0$ we require
\begin{equation}\label{eq:fork}
 3b_1+b_2\le1-50\varpi
 \qquad\text{or}\qquad
 4A_0+\frac92 b_2\le3-50\varpi .
\end{equation}
If the first inequality fails, then $b_1+2b_2\le A_0$ gives
$5b_2<3A_0-1+50\varpi$, whence
\begin{equation}\label{eq:secondfactor}
 4A_0+\frac92 b_2<\frac{67A_0-9}{10}+45\varpi .
\end{equation}
Thus \eqref{eq:secondfactor} gives \eqref{eq:fork} for
$A_0\le39/67-15\varpi$. If $b_2\le A_0/4$, the second left side
in \eqref{eq:fork} is at most $41A_0/8$.

Let $r_1,\ldots,r_l$ be the lengths in the identity of
Heath-Brown~\cite{hb}, so that $l\le6$, $r_i\ge0$ and
$\sum_i r_i=1$. We choose a subsum $\nu$ of these lengths
and a product $Q$ of modulus factors. In the notation of
Proposition~\ref{prop:type} we have
\begin{equation*}
 N=x^\nu,\qquad f=\nu-\log_x Q,\qquad
 c=t+f,\qquad v=c-\nu .
\end{equation*}
The factors outside $Q$ have total length $v$. From two copies
of these factors we take subproducts of lengths $i\ge j\ge0$,
respectively, and put $p=i+j$. Either subproduct may be empty.

\begin{lemma}\label{lem:choice}
Let $0.58<A_0<24/41$ and
$0<\varpi<\min(10^{-8},(24/41-A_0)/1000)$. Assume \eqref{eq:order},
\eqref{eq:fork} and $t\ge1/2-\varpi/10$. Then either some $r_i>0.34$
or there is a choice as above with
\begin{equation*}
     2\varpi\le\nu\le1/2,\qquad f\ge \varpi,\qquad i\ge \varpi/2
\end{equation*}
satisfying \eqref{eq:budget} or the conditions for
\eqref{eq:three} with $\eta=\varpi/100$.
\end{lemma}

\begin{proof}
Suppose that neither conclusion holds. Fix any subsum
$2\varpi\le\nu\le1/2$. For $\varpi\le\lambda<\nu$ take the $b_i$ in
decreasing order, putting each factor into $Q$ if it fits
within the capacity $\nu-\lambda$. There is a rejection since
$t>\nu-\lambda$. At the last rejection we have
$b_i>f-\lambda+\sum_{l>i}b_l$. By \eqref{eq:order},
\begin{equation}\label{eq:greedy}
                   f\ge\lambda,\qquad c<A_0+\lambda .
\end{equation}

\subsection*{The rejected factors}

First take $\lambda=\varpi$ and put
\begin{equation*}
 h=0.138,\qquad U=2h=0.276,\qquad
 z_1=2c-1+\varpi,\qquad 2.8\varpi\le z_1<0.170733 .
\end{equation*}
Any sum $p\in[z_1,U]$ from two copies of the rejected list
gives \eqref{eq:budget}. Indeed, interchanging copies if necessary,
we have $i\ge p/2$. To bound the last three expressions in
\eqref{eq:budget}, increase $p,c$ to $0.276,24/41$ and decrease
$t$ to $0.5-10^{-8}$. These changes can only increase the
expressions since $f=c-t$ and $4(7/64)<1$. The resulting upper
bounds are less than $-0.0006,-0.0169,-0.0088$, respectively.

Thus each rejected entry is below $z_1/2$, in $(h,z_1)$ or
above $U$, by using it once or twice. Call these entries small,
medium or large, respectively. Count each medium entry once
and each large one twice in one copy, and denote the count by
$m$. There are at most three entries above $h$ in the whole
list by \eqref{eq:order}. If $b_1>U$, then $b_2\le(A_0-b_1)/2<0.155$
and $b_3\le(A_0-b_1)/3<h$. In particular $m\le3$.

Let $W$ be the sum of the medium and large rejections in one
copy, and let $M$ be the largest medium rejection, or zero if
there is none. Starting at $M$ and adding small entries from
both copies, we cannot reach $z_1$, since at the first crossing
the sum would be less than $3z_1/2<U$. Thus
\begin{equation}\label{eq:narrow}
 2(v-W)+M<z_1,\qquad
 \frac{1-2W+M-\varpi}{2}<\nu<A_0+\varpi-W ,
\end{equation}
where the bounds for $\nu$ follow from $v=c-\nu$ and \eqref{eq:greedy}.

If $m=0$, then $1/2-\varpi/2<\nu\le1/2$. Take $i=j=v$.
We have $0.9\varpi\le v<0.08537$, $p=2v$ and
\begin{equation*}
 E_1=2\nu-1-f\le-\varpi,\qquad E_2\le3c-7/4-f/2+\varpi .
\end{equation*}
Here $c+\nu+j-1=2c-1>0$ and $\nu>1/2-\varpi/2$.
If $c\le0.58$ or $f\ge0.02$, the first alternative in
\eqref{eq:three} holds since $4v<0.342$ and $E_2<-0.003$.
Otherwise $f<0.02<0.08<v$, and
\begin{equation*}
 E_3=9v/4+3f/4-\nu/2<-0.042 .
\end{equation*}
This gives the second alternative. We may therefore exclude
$m=0$. For $m=1$, \eqref{eq:narrow} gives $\nu>0.4146$.
In particular every single length $r_i\ge2\varpi$ has $m=2$ or $3$.

\subsection*{The arithmetic lengths}

We omit the single lengths below $2\varpi$ for the moment. Their
sum is at most $12\varpi$. We shall pair some of the lengths with
$m=3$ to obtain lengths with $m=2$. Each pair is a subsum of
the original list, so \eqref{eq:narrow} still applies to it.

Suppose first that $b_1\le U$. For $m=2$ we have
$2W-M<3z_1$, so $\nu>0.243$. Thus $b_1$ was accepted,
since otherwise it would be a medium rejection of length
less than $0.171$. The two rejected entries above $h$ must be
$b_2,b_3$. If $b_1\ge A_0/4$, then $b_2+2b_3\le A_0-b_1$,
and otherwise $b_2+2b_3\le3b_1$. Hence $2W-M\le3A_0/4$ and
\begin{equation*}
                     0.280<\nu<0.3095\qquad(m=2).
\end{equation*}
For $m=3$ the first three entries were all rejected. Now
$2W-M=b_1+2b_2+2b_3\le A_0+b_2$ and
$b_2\le(A_0-2b_3)/2<0.1547$. It follows that
\begin{equation*}
              0.1299<\nu<b_3+\varpi\le A_0/4+\varpi<0.1464\qquad(m=3).
\end{equation*}
The sum of two lengths with $m=3$ can only have $m=2$.
Pair them until at most one remains. Three lengths with
$m=2$ have sum less than $0.929$ and four have sum greater
than one. Thus one length $n$ with $m=3$ remains, together
with three lengths $w_1,w_2,w_3$ with $m=2$. Put $b=b_3$.

Suppose next that $b_1>U$. For $m=2$ we must reject $b_1$
and no medium entry. For $m=3$ we must reject both $b_1,b_2$.
By \eqref{eq:narrow} and the first two decisions we have
\begin{align*}
 0.207&<1/2-b_1-\varpi/2<\nu<b_1+\varpi<0.293 &&(m=2),\\
 0.134&<1/2-b_1-b_2/2-\varpi/2<\nu<b_2+\varpi<0.155 &&(m=3),
\end{align*}
since $b_1+b_2/2\le5A_0/8$.
If there is no single length with $m=3$, there are exactly
four with $m=2$. For every pair take the smaller of its sum
and the sum of its full complement. This subsum exceeds $0.414$,
so it accepts $b_1$. It must have $m=1$, rejecting $b_2$.
It is therefore less than $b_1+b_2+\varpi\le3A_0/4+\varpi<0.44$.
Each of the six pair sums is then less than $0.44$ or greater
than $0.56$. Two pairs with a common member differ in sum by
less than $0.086$, so all six sums lie on the same side.
Their mean is within $6\varpi$ of $1/2$, a contradiction.

At least one of the original lengths has $m=3$. Its sum
with any single length with $m=2$ lies between $0.341$ and
$0.448$, so has $m=1$. As this sum exceeds $0.4146$, every
single length with $m=2$ exceeds $0.259$. Two single lengths
with $m=3$ have sum between $0.268$ and $0.310$, so their sum
has $m=2$. Pairing as before leaves one length $n$ with
$m=3$ and three lengths $w_1,w_2,w_3$ with $m=2$, since
$3(0.293)<1-12\varpi$ and $4(0.259)>1$. Put $b=b_2$. We have
\begin{equation*}
           1-12\varpi\le n+w_1+w_2+w_3<3b_1+b_2+4\varpi .
\end{equation*}
Thus the first inequality of \eqref{eq:fork} fails. The
second gives $4A_0+9b/2\le3-50\varpi$. Moreover
$5b<3A_0-1+16\varpi$ by \eqref{eq:order}. If $A_0\le39/67-6\varpi$,
the latter bound gives $b<10/67$. For larger $A_0$ the
same conclusion follows from the second inequality of
\eqref{eq:fork}.

\subsection*{The last choice}

In both cases $h<b\le10/67$, $n<b+\varpi$ and
\begin{equation*}
                         4A_0+9b/2\le3-50\varpi ,
\end{equation*}
using $b_3\le A_0/4$ when $b_1\le U$. Take
\begin{equation*}
   \nu=n+\min_l w_l\le(1+2n)/3<(1+2b+2\varpi)/3
                \le29/67+2\varpi/3<0.433 .
\end{equation*}
This sum exceeds $0.393$, so $m=1$ and $\nu>0.4146$.
The first rejection is $b$, since the terms before it have
sum at most $A_0-2b<0.3095$. By \eqref{eq:narrow},
\begin{equation*}
                   -\varpi<s=b+2\nu-1<0.015 .
\end{equation*}
Repeat the procedure with $\lambda=s+2\varpi$. The capacity has
decreased but still exceeds $0.39$, so the first rejection
is again $b$. For the new list take $i=v$ and $j=v-b$,
omitting this one factor in the second copy. By \eqref{eq:greedy},
\begin{align*}
 E_1&=s-f\le-2\varpi,\\
 j&=c+\nu-1-s<A_0+\nu-1+2\varpi
               <50/2747+8\varpi/3<0.0183 .
\end{align*}
Thus $p=b+2j<0.186$.

If $j=0$, then $3v+j=3b<0.448$ and
$c=\nu+b<39/67+2\varpi/3$. Hence
\begin{equation*}
 E_2=3c-7/4-f/2-s/2+(-s)_+/2<-0.0037 .
\end{equation*}
This proves the first alternative in \eqref{eq:three}.

If $j>0$, the last rejected entry has length at most $j$
and greater than $f-\lambda$. Thus $f<s+2\varpi+j<0.034<v$.
Since $f\ge s+2\varpi$, we have
\begin{align*}
 3v+j-f/2
 &=3b+4j-f/2\\
 &<5b/2+4A_0+3\nu-7/2+7\varpi\\
 &\le9b/2+4A_0-5/2+9\varpi\le1/2-41\varpi .
\end{align*}
Using the upper bound for $f$ instead, we obtain
\begin{align*}
 E_3&<b+3j+3s/4-\nu/2+3\varpi/2\\
    &<7b/4+4\nu+3A_0-15/4+15\varpi/2\\
    &<53b/12+3A_0-29/12+11\varpi\\
    &\le-15/10988+11\varpi<-0.0013 .
\end{align*}
This gives the second alternative in \eqref{eq:three} and
proves the lemma.
\end{proof}

\subsection{The restriction on the exponent}

We quantify the restriction from using whole factors in
\eqref{eq:budget} and \eqref{eq:three}. In the second line of
\eqref{eq:three} relax the first inequality to
\begin{equation*}
       3v+j-(1/2+\gamma)f\le1/2,\qquad 0\le\gamma\le2/3.
\end{equation*}
The first line also requires this inequality since $f\ge0$.
This change only concerns the choice of lengths. For $3v+j\ge
1/2+f/2$ it corresponds to multiplying the term containing
the maximum in \eqref{eq:directcommon} by $F^{-\gamma}$.

\begin{proposition}\label{prop:obstruction}
For each $0\le\gamma\le2/3$ put
\begin{equation*}
       T_\gamma=\frac{39-8\gamma}{67-14\gamma}.
\end{equation*}
For $T_\gamma<T<0.584$ there are arithmetic lengths and
ordinary modulus lengths satisfying \eqref{eq:order} with $A_0=T$
and $t$ arbitrarily close to $T$ for which neither test succeeds,
even with this relaxation.
\end{proposition}

\begin{proof}
All logarithms are still to base $x$. Put
\begin{equation*}
 n_0=(3T-1)/5,\qquad w_0=(2-T)/5,\qquad
 n=n_0-\rho,\qquad w=w_0+\rho/3 .
\end{equation*}
Choose $0<\rho<(T-T_\gamma)/10$.
Take the arithmetic lengths $n,w,w,w$. They sum to one and
are all less than $2/7$. These lengths occur with two free
variables and two M\"obius variables. Put
\begin{equation*}
 b_2=b=n_0-\rho/2,\qquad b_1=T-2b=w_0+\rho,\qquad
 b_l=b/2^{l-2}\quad(3\le l\le k).
\end{equation*}
We have $2b_1<T$, with equality in \eqref{eq:order} for $l\ge2$.
Fix $k$ sufficiently large that $\rho_1=b_k<\rho$. Then $t=T-\rho_1$.
Such factors arise up to fixed multiples by convolving prime
indicators on $(x^{b_l}/2,x^{b_l}]$, by the placement argument
in Lemma~\ref{lem:atoms}. For fixed $k$ these intervals are
disjoint for large $x$, so the coefficients are at most one.
We may now choose $0<2\delta<\rho_1$ to keep the factors separate.

The possible positive $\nu\le1/2$ are $n,w,n+w$. The first
two inequalities of \eqref{eq:budget} require
\begin{equation*}
       2c-1<p<2(1-c)/3\le2(1-t)/3<0.279<b_1 .
\end{equation*}
For $\nu=n$ both $b_1,b$ are outside $Q$, and at most one
copy of $b$ can be used. Thus $p\le2v-2b_1-b$.
For $\nu=w$ we have $p\le2v-2b_1$. For $\nu=n+w$ at least
one factor of length $\ge b$ is outside $Q$, since
$b_1+b>n+w$. Hence $p\le2v-b$. Each upper bound is less
than $2c-1$, since $c=\nu+v$, $4w>1$ and
\begin{equation*}
 2n+2b_1+b>2(n+w)+b=1+(7T-4)/5-11\rho/6>1 .
\end{equation*}

For the progression test with $\nu=n,w$ we have $v\ge b_1$,
$f\le w$ and $3b_1-7w/6>1/2$. For $\nu=n+w$ the condition
$v+j\le1/4$ forces $j<b$, since $v\ge b>1/8$.
Hence $v\ge b+j$, and $E_1<0$ gives $j>t+\nu-1$.
Substituting $f=\nu+v-t$ yields
\begin{align*}
 3v+j-(1/2+\gamma)f-1/2
 &>(5/2-\gamma)b+4t+(3-2\gamma)\nu-4+\gamma\\
 &=\frac{(67-14\gamma)(T-T_\gamma)}{10}
       -\left(\frac{13}4-\frac{11\gamma}6\right)\rho-4\rho_1>0 .
\end{align*}
This rules out the relaxed test as well.
\end{proof}

In particular $T_0=39/67$, $T_{1/2}=7/12$ and
$T_{2/3}=101/173$. At the first limiting point the arithmetic
lengths are $(10,19,19,19)/67$ and the first two modulus
lengths are $(19,10)/67$. The proposition gives a restriction
on the two tests only.

Both tests also require $t<5/8$. Indeed $c\ge t$,
the first two inequalities of \eqref{eq:budget} give
$4c\le5/2-3\eta$, and the calculation just before
\eqref{eq:slack} gives $t+c\le5/4-2\eta$ for the progression estimate.

\section{Proof of the estimates for factored moduli}\label{sec:conclusion}

We prove Theorems~\ref{thm:many} and~\ref{thm:main} and the
refinements of Section~\ref{sec:refinements}, deferring
\eqref{eq:upperatoms} to Section~\ref{sec:uppersieve}.
For three factors we apply Theorem~\ref{thm:many} to the
weights in Lemma~\ref{lem:specialize}.

In Theorem~\ref{thm:many}(i) and (ii) we may assume $u>1/3$, since for $u\le1/3$
either condition gives $v<4/15$ and we may increase $u$
to just above $1/3$ in (ii). When $u+4v<1$ and $v\ge1/7$,
we have $2u+v<2-7v\le1$ and $u+5v/2<1$. We may therefore
assume $v<1/7$ in (i).

In (iii) we can assume $v\ge4/15$, since otherwise
$2u+v<5/6$ and $u+5v/2<5/12+2v<1$ give (ii).
We may increase $u$ to $1/4$ if necessary. We have $u+v<7/12$.
We treat the enlargement \eqref{eq:larger} separately below.

\subsection{The two sums on one interval}

Let $\mathcal I$ be a subinterval of $[x,2x]$. We seek a bound
$O_A(xL^{-A})$, for every $A>0$, for
\begin{equation}\label{eq:primeint}
 \sum_{(k,a(k))=1} w(k)
       \sum_{\substack{p\in\mathcal I\\p\ {\rm prime}}}
                             \Delta_{a(k)}(p;k) .
\end{equation}
The implied constants may also depend on the divisor bounds and
the fixed parameters in the theorems. For Theorem~\ref{thm:main} and \eqref{eq:supports}
take $0<\eps<10^{-3}$ and $w\in\cL_2(D,B)$ with
$D\le x^{39/67-\eps/2}$, or $D\le x^{24/41-\eps/2}$
and \eqref{eq:supports} with $\eps/2$ in place of $\eps$.
For Theorem~\ref{thm:many} increase
$u,v$ slightly to $u_1,v_1$ still satisfying the strict
inequalities of that theorem. Use
\begin{equation}\label{eq:jointweight}
 w(k)=\sum_{\substack{bs'=k,\ b\in\cA_2(x^{u_1})\\ s'\le Z'}}
                  \zeta_b\,\lambda_b(s'),
 \qquad
 |\zeta_b|\le\tau(b)^B,\quad 0\le Z'\le x^{v_1},
\end{equation}
where $\lambda_b\in\cV_B$ is chosen separately at each $b$.
We extend the sequences by zero when increasing $v$.
For now both endpoints and all the rows $\lambda_b$ are fixed.

For ordinary weights in these two ranges put
\begin{equation*}
 A_0=\max(39/67-\eps/4,\log_x D+\eps/100),
 \qquad \varpi=\min(10^{-9},\eps/10^5).
\end{equation*}
Then \eqref{eq:secondfactor} suffices for $D\le x^{39/67-\eps/2}$.
Above that level $A_0\le\log_x D+\eps/4$, and when
$A_0=39/67-\eps/4$ we again have the same conclusion
by \eqref{eq:secondfactor}.
For Theorem~\ref{thm:many} put $\ell_0=2$ in (i) and
$\ell_0=1$ otherwise. Choose $u_1,v_1$ in the same range
as $u,v$ after the reductions above.
In (i) and (ii) we have
\begin{equation*}
  2u_1+(2-\ell_0)v_1<1,\qquad
  u_1+(1+3\ell_0/2)v_1<1,\qquad \ell_0 v_1<2/7 .
\end{equation*}
Adding the second inequality to $3/2$ times the first gives
$4(u_1+v_1)<5/2$. Thus we can take
\begin{equation*}
 \max(4/7,u_1+v_1)<\tau_0<\min(5/8,1-3\ell_0 v_1/2).
\end{equation*}
Choose $0<\gamma<10^{-3}$ so small that
\begin{equation}\label{eq:absroom}
 \begin{gathered}
 2u_1+(2-\ell_0)v_1+20\gamma<1,\qquad u_1+v_1+10\gamma<\tau_0,\\
                  \ell_0 v_1+10\gamma<(2-2\tau_0)/3 .
 \end{gathered}
\end{equation}
In (iii) take $0<\gamma<10^{-3}$ sufficiently small
in terms of the strict margins used below, without imposing
\eqref{eq:absroom}.
In Proposition~\ref{prop:type} take $\eta=\varpi/100$ in the
first case and $\eta<\gamma/100$ in the second. Choose
$\delta<\eta/100$ and $\kappa$ sufficiently small for the
proposition, with $\log_x D+4\delta<A_0$ in the
first case. In \eqref{eq:jointweight} take
$\dim\cV\le x^{\eta/10}$. The two choices of parameters
are independent. In (iii) we take $\eta$ sufficiently
small also for Corollary~\ref{cor:extra} and Lemma~\ref{lem:free}. On this interval keep the original rule in \eqref{eq:res},
with thresholds $z_*\le z$ and $Y_0\le x^{\delta/3}$
as in Section~\ref{sec:prefix}.

\subsection{Removing the small moduli}

In either case the total absolute weight at each modulus is
divisor bounded and $k\le x^{5/8}$. Apply
\eqref{eq:partition} and \eqref{eq:sampled}, choosing the
logarithmic saving first. We now fix $J_0,z,C_2$.
Every copy of $d$ uses $a(d)$, independently of the
other copies. All later powers of $L$ from the decomposition
will be covered by increasing the saving in \eqref{eq:type}.

For two factors apply Lemma~\ref{lem:specialize} to $w(dm)$
at each $d$. Subdivide $d$ and the $h$ rough variables dyadically,
with lengths $D_0,W_1,\ldots,W_h$. The number of lists is
$L^{O_\delta(1)}$. On each list take absolute values separately
at the $d$'s and bound each integral by its total variation
times the supremum. Choose coefficients approaching these
suprema and absorb a phase in one factor at each $d$.
Thus a bound uniform in these choices suffices, with an extra
fixed power of $L$. All the resulting coefficients are divisor
bounded, even after summing over representations of $k$, since
$h$ is bounded and $d=d(k)$ is unique. We allow the
whole support of the specialized convolution, on which
$k\le x^\delta D\le x^{5/8}$. In particular we need no cutoff
on $dm$ at $D$.

For \eqref{eq:jointweight} subdivide $b,s'$ dyadically with
lengths $B_0,S_0$, retaining the restrictions on the individual
variables. Discard entire boxes with
$B_0S_0\le x^{1/2-\delta}$, or $D_0\prod_l W_l\le x^{1/2-\delta}$
in the first case. All these boxes have $k\ll_\delta x^{1/2-\delta}$.
For such $k$ let $E_k$ be the maximum absolute value of the
inner prime sum in \eqref{eq:primeint} over reduced residues.
By the Bombieri--Vinogradov theorem
\cite{bombieri,vinogradov,vinogradovcorr}
as stated by Maynard~\cite[(1.2)]{maynardI},
$\sum_k E_k\ll_A xL^{-A}$ for every $A$. Subtract the
estimates at the two endpoints, both of size $x$ up to a
constant factor. Primes dividing $k$ do not occur in $\mathcal I$. Since $E_k\ll x/\varphi(k)$,
\begin{equation*}
 \left(\sum_k\tau(k)^C E_k\right)^2
 \ll\left(\sum_k E_k\right)
       \left(\sum_k\frac{x\tau(k)^{2C}}{\varphi(k)}\right),
\end{equation*}
where the second factor is $\ll_C xL^{O_C(1)}$.
This covers all discarded boxes, including the costs of
specialization and subdivision.

\subsection{The variables in the prime identity}

Write $R_0(n)=\ind_{P^-(n)>z_0}$. We first replace the prime
indicator by $\Lambda(n)R_0(n)$, where $\Lambda$ is the von
Mangoldt function. Use order $h_0=4$ in Theorem~\ref{thm:many}(iii), and
$h_0=3$ in all other cases. Since $R_0$ is completely
multiplicative, the identity of
Heath-Brown~\cite[Lemma~1]{hb} gives for $n\le2x$
\begin{equation*}
 \Lambda(n)R_0(n)=\sum_{l=1}^{h_0}(-1)^{l-1}\binom{h_0}l
 \sum_{\substack{m_1\cdots m_l n_1\cdots n_l=n\\
             m_i\le(2x)^{1/h_0}}}
    (\log n_1)\prod_{i=1}^l\mu(m_i)R_0(m_i)R_0(n_i).
\end{equation*}
For this form, let $\mu_0(m)=\mu(m)\ind_{m\le(2x)^{1/h_0}}$.
The $h_0$-fold convolution power of $\ind_{\{1\}}-\mu_0*1$ vanishes up to
$2x$. Expand after convolving with $\Lambda$ and use
$\Lambda*1=\log$.

Use a multiplicative grid of ratio $1+L^{-C_3}$. For the
$m_i$ use disjoint intervals respecting the upper bounds.
For each $n_i$ use a smooth partition of unity on overlapping
intervals of two grid steps, with the $j$th normalized
derivative $O_j(L^{jC_3})$. Such a partition follows by
translating a fixed smooth partition on the logarithmic scale.
We can extend the first interval below one.
The products in boxes crossing an endpoint of $\mathcal I$
lie in two intervals of length $O(xL^{-C_3})$ and have at most
a fixed divisor power as multiplicity. Apply the interval
estimate following \eqref{eq:divisor} with modulus $k$ for the
congruence and with modulus one for the mean, dividing the latter
bound by $\varphi(k)$. The total cost is $\ll xL^{-C_3+O(1)}$,
with exponent in $O(1)$ independent of $C_3$. We choose $C_3$
to cover the preceding losses.
There are $L^{O_{C_3}(1)}$ remaining boxes.

For each length take the larger of one and the lower endpoint.
To choose products we may rescale their logarithms by
$1+O(1/L)$ to have sum one to base
$x$, changing the lengths by bounded factors. We shall either
use a product of length $N$ in Proposition~\ref{prop:type}
or complete one or two free variables, by which we mean
variables $n_i$. In the former case let $\alpha$ be the
convolution of the selected coefficients and $\beta$ that of
their complements, dividing the logarithm by $2L$. Both are
divisor bounded. The support and character sum conditions on
$\alpha$ hold for every choice with $N\gg x^\eta$.

To see \eqref{eq:sw}, factor the character sum and use a selected
variable of length $W\gg x^{\eta/8}$. Put
$g(d)=\ind_{P^+(d)\le z_0}$. From $R_0=1*(\mu g)$ and
$\mu R_0=\mu*g$, the terms with smooth divisor $d>W^{1/2}$
cost at most
\begin{equation*}
 \ll W^{1-\xi/2}\prod_{p\le z_0}(1-p^{-1+\xi})^{-1}
 \ll W\exp\left(-\frac{\eta}{16}(\log L)^3+O(\log L)\right),
                 \qquad \xi=1/\log z_0 .
\end{equation*}
For $d\le W^{1/2}$ the other length is $\gg x^{\eta/16}$.
For the constant sequence use complete character periods.
For $\mu$ use the Siegel--Walfisz estimate as in
Maynard~\cite[after (6.1)]{maynardI}. Taking the auxiliary
divisor there to be one and summing against $\chi$ over
reduced classes costs at most $L^{B_2}$ for conductor
$\le L^{B_2}$. Summing dyadic intervals up to either endpoint,
one can omit lengths below $x^{\eta/32}$ trivially.
The remaining sum over $d$ costs at most $O(L)$ after
normalization. Partial summation allows the logarithm, and
trivial bounds on the other selected variables prove
\eqref{eq:sw} with arbitrary saving.

\subsection{Completion of free variables}\label{sec:complete}

Suppose the selected free variables have product of lengths
$W$ and $k\le D_*$. For one variable we get a bound
$\prec xD_*/W$ and for two a bound $\prec xD_*^{3/2}/W$,
apart from an error $\ll xL^{-A}$ for arbitrary $A$.
Here we still assume $D_*\le x^{5/8}$.

In each free variable being completed replace $R_0(n)$ by
\begin{equation*}
 \sum_{\substack{l\mid n,\ P^+(l)\le z_0\\\Omega(l)<j_0}}\mu(l),
               \qquad j_0=\lfloor C_4\log L\rfloor+1 .
\end{equation*}
The error is bounded by the number of squarefree divisors
in the first omitted sum. All divisors involved have size
$\le z_0^{j_0}=x^{o(1)}$. For fixed $l$ both terms of
$\Delta_{a(k)}$ vanish if $(l,k)>1$. Otherwise absorb its inverse
in the residue and use \eqref{eq:divisor} at scale $x/l$,
since $k\le(x/l)^{2/3}$. Replacing the cutoffs one at a time
leaves at most a fixed divisor power of the remaining product
as multiplicity, even counting the other truncated sum.
The cost summed over $k$ is $\ll(x/l)L^{O(1)}$ independently
of $C_4$ in the exponent. As
\begin{equation*}
 \sum_{\substack{P^+(l)\le z_0,\ \mu^2(l)=1\\\Omega(l)=j_0}}
 \frac1l\le\frac1{j_0!}\left(\sum_{p\le z_0}\frac1p\right)^{j_0}
                         \le(2\e/C_4)^{j_0},
\end{equation*}
we can take $C_4$ sufficiently large after $C_3$.

Fix the other variables and retained divisors, with
$\ll(x/W)x^{o(1)}$ choices. Absorb their product into the
residue when coprime to $k$. For one free interval the
discrepancy is $O(\tau(k))$ by counting a progression and
using inclusion and exclusion for the principal term.
For two arbitrary intervals and $(b,k)=1$ we have
\begin{equation*}
 \left|\sum_{u\in I_1,\,w\in I_2}\Delta_b(uw;k)\right|
                 \ll\sqrt{k}\,\tau(k)^{O(1)}\log^2(2k).
\end{equation*}
On completing both sums the terms with either frequency
zero cancel. At nonzero frequencies $l,l'$ the complete
sum is $\mathrm{Kl}(l,bl';k)-c_k(l)c_k(l')/\varphi(k)$, with $c_k$
the Ramanujan sum. Use $|c_k(l)|\le(l,k)$ and the Weil bound
$|\mathrm{Kl}(l,bl';k)|\le\tau(k)\sqrt{k(l,l',k)}$ as in Iwaniec
and Kowalski~\cite[Corollary~11.12]{ik}. The normalized interval
coefficients are $O(1/|l|)$ for $0<|l|\le k/2$, and summing
these majorants over $g\mid l$ costs $\ll\log(2k)/g$ for
each $g\mid k$. Partial summation handles the smooth cutoffs and the logarithm.
Summing over $k$ proves the asserted bounds.

\subsection{Two factors}\label{sec:twofactors}

For a fixed list $W_1,\ldots,W_h$ let $b_l$ be the decreasing
rearrangement of $\log_x W_l$. We have \eqref{eq:order} by
\eqref{eq:groupedatoms}, and $t\ge1/2-2\delta>1/2-\varpi/10$.
For the first range \eqref{eq:fork} follows from
\eqref{eq:secondfactor}. For the second range put $u_i=\log_x H_i$.
Grouping the small factors and reducing the support bounds
gives $b_i\le\max(u_i,2\delta)$ for $i=1,2$.
If $3u_1+u_2\le1-\eps/2$, the first test in
\eqref{eq:fork} follows. Otherwise $8\log_x D+9u_2\le6-\eps/2$.
When $b_2>2\delta$ either $A_0=39/67-\eps/4$, when we use \eqref{eq:secondfactor},
or $A_0=\log_x D+\eps/100$, giving the second test. When $b_2\le2\delta$
that test holds directly.

If a single arithmetic length $\nu>0.34$ occurs, its variable is
free since $1/3+O(1/L)<0.34$. If $t<\nu-2\varpi$ complete this
variable alone with $D_*\ll x^{\delta+t}$. Otherwise use
the greedy choice in \eqref{eq:greedy} with capacity $\nu-4\varpi$.
There is a rejection, so its proof applies also for $\nu>1/2$.
Write $R$ for the product of the rejected lengths in the
original scale and $Q$ for the product of the accepted lengths
times $d$. Thus
\begin{equation}\label{eq:longchoice}
 Q\le x^{\nu-4\varpi+\delta},\quad R<x^{A_0+4\varpi-\nu}<x^{0.246},
 \quad K=QR\le x^{\delta+t},\quad KR<x^{0.832}.
\end{equation}
We may restrict the rejected product $r\asymp R$ to squarefree
values. A failure requires $p^2\mid k$ for some prime $p>z$.
The cost is $\ll xL^{O(1)}/z$ by \eqref{eq:divisor} and
the harmonic sum over such multiples.

Use the truncation of $R_0$ above. For each retained divisor
$l$ write the free variable as $ln$ and include $l$ in the
complementary product $m$. For each fixed $l,d$ this gives
Lemma~\ref{lem:free} with $N=x^{\nu+o(1)}$, $M=x/N$,
$Q\le Nx^{-\eta}$ and a divisor bounded coefficient on $m$.
The factor $d$ is fixed in the outer sequence and the inner
sequence is common to its support. Thus the residue remains
$a(d)$. The weight on $n$ has smoothness parameter at most
a fixed power of $L$. By \eqref{eq:longchoice} we may use
$Z=x^\kappa$ in \eqref{eq:free}. The saving covers the
$x^{\delta+o(1)}$ choices of $d,l$ for sufficiently small
$\delta,\kappa$ in terms of $\eta$.

Otherwise Lemma~\ref{lem:choice} supplies $N,Q,I,J$.
The choices are common to all copies of $d$ on this list.
The factors in $Q$ give $\gamma_{d,q}$. Among the remaining
factors group the ones selected for $I$ in the first copy
and for $J$ in the second. These are the two representations
\eqref{eq:tworep} of the same sequence, independent of $q$,
with $T=1$ and $z>z_0$. Proposition~\ref{prop:type} now
gives \eqref{eq:type}.

\subsection{An absolute value in the first factor}\label{sec:outerproof}

For \eqref{eq:jointweight} put $\nu_0=1/3+\gamma$
in (i) and (ii). In (iii) put $\nu_0=u_1+\gamma$.
Take a product of lengths in the prime identity in
$[x^\gamma,x^{\nu_0}]$, using a single length if possible.
Otherwise multiply the lengths below $x^\gamma$ until first
reaching $x^\gamma$, which gives a product below $x^{2\gamma}$.
If this fails, their product is below $x^\gamma$ and at most
three lengths exceed $x^{\nu_0}$. In (i) and (ii) these
are free variables and there are at most two of them.
If there is only one, it is at least $x^{1-\gamma}$.
If there are two, their product is at least $x^{1-\gamma}$. Thus the
completions of Section~\ref{sec:complete} suffice, since
$\gamma+3(u_1+v_1)/2<1$.
We treat the remaining case of (iii) below.

Assume that we have chosen $N$ in the indicated range.
Write $b=d_b b'$, $s'=d_s s$ where $d_b,d_s$ contain the
prime powers of $b,s'$ outside $\mathcal P_d$, respectively.
Here we start with $d=d(bs')$ from \eqref{eq:partition}.
Equivalently, at each factorization $d=d_b d_s$ we require
that all prime factors of $b's$ belong to $\mathcal P_d$.
There are at most $\tau(d)$ choices of $(d_b,d_s)$ for
$d=d_b d_s$.
For each $b$ use its defining property in
$\cA_2(x^{u_1})$ at $Q_0=Nx^{-\gamma}\in[1,x^{u_1}]$ to
choose one factorization
\begin{equation*}
 b=q_0r_0,\qquad q_0\le Q_0,\quad r_0\le x^{u_1}/Q_0 .
\end{equation*}
Take $q=q_0/(q_0,d_b)$ and $r=b'/q$. Then $r\mid r_0$,
$q\le Nx^{-\gamma}$ and $Nr\le x^{u_1+\gamma}$.
Use dyadic lengths $D_0,Q,R,I$ for $d,q,r,s$. At fixed
$(d_b,d_s)$ the matrix in \eqref{eq:tworep} for $h=1$ has entries
\begin{equation*}
 \xi_1(d,q,r,s)=\zeta_{d_bqr}\lambda_{d_bqr}(d_s s)
\end{equation*}
on the chosen rows and columns. The choice of factorization
and all restrictions on $b$ affect only the rows. Those on
$s'$ and its rough part affect only the columns. Deleting
rows and columns, repeating rows and multiplying them by
scalars preserve the rank bound $\dim\cV$. Since $bs'=dqrs$,
we have $\tau(b)^B\tau(s')^B\le\tau(dqrs)^{2B}$.

Here $V=RI$. For $\ell_0=2$ take the same representation
in both copies. For $\ell_0=1$ take $J=1$ and put
\begin{equation*}
 \xi_2(d,q,w,n)=\ind_{n=1}\sum_{rs=w}\xi_1(d,q,r,s).
\end{equation*}
This matrix has rank at most one and costs at most another
factor of $\tau(w)$ in the divisor bound. The dependence on
$q$ is allowed since $EV\ll x^{u_1+v_1+\delta}\ll Mx^{-\eta}$.
For comparison, in case (ii) the upper bounds
$Nx^{-\gamma},x^{v_1},x^{u_1+\gamma}/N$ for the lengths of
$q,s,r$ give the exponents $2u_1+v_1+2\gamma$ and
$2u_1+5v_1+2\gamma$ in the last two inequalities
of Pascadi~\cite[(4.15)]{pascadi}. The proposition
there uses separate coefficients on the three factors.

In all cases $p=\ell_0 i$ and
\begin{equation*}
 t=\log_x(QRI)\ge1/2-3\delta,\qquad
 f\ge\gamma,\qquad c\le u_1+\gamma+i,\qquad i\le v_1 .
\end{equation*}
For the lower bound use $bs'\ge B_0S_0>x^{1/2-\delta}$
and $d\le x^\delta$, allowing the fixed dyadic factors.
Here $i\ge1/2-3\delta-u_1$ and $t\le u_1+i$, allowing
fixed multiples by taking lower dyadic endpoints.
In (iii) we have $i\ge\eta$, $t\le5/8$ and
$t+c+3\nu/2\le2-\eta$ since $u_1+v_1<7/12$
and $\nu\le1/3+\gamma$.

In (i) and (ii) we can now use \eqref{eq:budget}.
By \eqref{eq:absroom}, $i\ge f+9\gamma-3\delta$,
$t\le c<5/8$ and $t+c+3\nu/2<2-\eta$. Also
\begin{equation*}
  2c-1-p\le 2u_1+(2-\ell_0)v_1+2\gamma-1<-18\gamma .
\end{equation*}
For the other inequalities we have
\begin{equation*}
  c<\tau_0-9\gamma,\qquad
                     p<(2-2\tau_0)/3-10\gamma .
\end{equation*}
For the last three expressions in \eqref{eq:budget} use
$f=c-t$. They are nondecreasing in $c,p$, and decreasing
$t$ from $1/2$ to $1/2-3\delta$ costs at most $3\delta$.
At $t=1/2$, $c=\tau_0$, $p=(2-2\tau_0)/3$ they are convex
in $\tau_0$, with respective values
$(0,0,0)$ at $4/7$ and $(0,-25/512,-9/512)$ at $5/8$.
Decreasing $p$ by $10\gamma$ saves at least $5\gamma$ in
each, since $4(7/64)<1$. Hence \eqref{eq:budget} holds
with the required margin, and we can apply \eqref{eq:type}.
This proves the desired estimate for the chosen product.

In (iii) we have $t\le u_1+i$ and $c\le u_1+i+\gamma$.
Thus $f-i=c-t-i\le u_1+\gamma+3\delta-1/2<0$.
The two left sides of \eqref{eq:ratcondition} are at most
\begin{equation*}
       2u_1+3v_1/2-1+\gamma,\qquad
       2u_1+3v_1-3/2+\gamma ,
\end{equation*}
respectively. Both are negative with a fixed margin by
$2u_1+v_1<5/6$ and $v_1<1/3$. Thus
Corollary~\ref{cor:extra} applies.

\medskip
\noindent\textit{The remaining free variables in (iii).}
We used the identity of order four in this case.
Since $u_1\ge1/4$, all lengths above $x^{\nu_0}$ are free.
Their largest is $x^\nu$ with $\nu\ge(1-\gamma)/3$.
We shall apply \eqref{eq:fixedfree} to this variable.
As in the proof for ordinary weights, truncate its roughness
condition, take out a divisor $l=x^{o(1)}$, and include this
divisor in $m$. Fix the small part $d=d_b d_s$ of the modulus.
We may require $b'$ to be squarefree at the cost just given
after \eqref{eq:longchoice}.

Choose a factorization $b'=d' r$ with
\begin{equation*}
             d'\le x^{2u_1-1/2},\qquad r\le x^{1/2-u_1}.
\end{equation*}
Indeed $b'\mid b$ and the bounds have product $x^{u_1}$.
Use one choice at each $b'$. In Lemma~\ref{lem:free} use $d'$
as the fixed divisor in the completion and take $q=ds$,
so $d'qr=bs'$.
The restrictions on $b$ affect only $d',r$ and those on $s'$
only $q$. The residue is the fixed $a(d)$.
On dyadic blocks of $d',q,r$, separate the matrix of
coefficients into at most $\dim\cV$ products of divisor
bounded coefficients by the maximal minor argument preceding
\eqref{eq:cauchy}. Indeed its rows are indexed by $d',r$
and its columns by $q$, and repeated rows, zero rows and
scalar multiples preserve the rank bound. The normalization
may use $\tau(d_b d' r)^B$ on the rows and $\tau(s')^B$ on
the columns, since $s'\mid q$. We take the common factor
$\tau(d_b)^B\prec1$ outside the sum, using
$\tau(d_b d'r)^B\le\tau(d_b)^B\tau(d'r)^B$.
The row restrictions include
$(d',r)=1$ and squarefreeness of $d'r$.

In the notation of Lemma~\ref{lem:free} we have
\begin{align*}
 DR^2&\le x^{1/2},&
 DQ&\le x^{2u_1+v_1-1/2+\delta},\\
 (DR)^{3/4}&\le x^{3u_1/4},&
 \sqrt D K R&\le x^{1/4+u_1+v_1+\delta}.
\end{align*}
Here $2u_1+v_1<5/6$, $u_1<1/3$ by $v_1>4/15$,
and $u_1+v_1<7/12$. Thus $DQ$ is smaller than
$N=x^{\nu+o(1)}$ by a fixed power and the last two exponents
are strictly below $1/4$ and $1$, respectively.
For sufficiently small $\gamma,\eta,\delta,\kappa$ the saving
in \eqref{eq:fixedfree} covers all $x^{\delta+o(1)}$ choices of
$d,d_b,d_s,l$ and the factor $\dim\cV\le x^{\eta/10}$.
This completes the proof for the free variables.

\medskip
\noindent\textit{The larger support in \eqref{eq:larger}.}
In (ii) take $1/3<u_1<2/5$, $v_1<1/4$ as above and increase
$\omega$ slightly to $\omega_1<1/5$. In \eqref{eq:jointweight}
use the set in \eqref{eq:larger} with $u_1,\omega_1$, choosing
one representation of each $b$ once and for all. Take
$\gamma<(1/5-\omega_1)/2$ and choose $\eta$ sufficiently small
also in terms of $2/5-u_1$. Repeat the
reductions up to the identity of order three. We change only
the choice of its variables and the factorization of $b$.

Either a normalized logarithmic length is at least $2/5$, or a
subsum belongs to $[1/5,1/3]$. Indeed, suppose neither holds.
Merge any two entries with sum below $1/5$ until no such pair
remains. The $j$ entries above $1/3$ are unchanged and $j\le2$.
The others have sum greater than $1-2j/5$ if $j>0$ and equal
to one otherwise. Each is below $1/5$, so there are at least
$6-2j$ of them. Form $3-j$ disjoint pairs. Each pair has sum
above $1/3$, a contradiction on adding the $j$ large entries.

For a subsum in $[1/5,1/3]$, choose $\gamma$ so small that
$x^{\omega_1}\le Q_0=Nx^{-\gamma}\le x^{u_1}$. For $b=b_0b_1$
factor $b_1$ at $Q_0/b_0$ and attach $b_0$ to the first factor.
This supplies $q_0,r_0$ as above and affects only rows.
The same proof of \eqref{eq:budget} for (ii) now applies.

A length at least $2/5$ corresponds to a free variable. As after
\eqref{eq:longchoice}, truncate its roughness condition, fix
$d,d_b,d_s$ and the retained divisor $l=x^{o(1)}$, and restrict
$s$ to squarefree integers at the cost stated there. In
Lemma~\ref{lem:free} take the divisor variable to be one,
$q=db'$, $r=s$ and the fixed residue $a(d)$. The restrictions
on $q,r$ are separate. Since $d_bb'\mid db'$, we can normalize
the rows by $\tau(db')^B$. The maximal minor argument preceding \eqref{eq:cauchy}
gives at most $\dim\cV$ products of divisor bounded coefficients
after taking out $\tau(d_s)^B\prec1$. In \eqref{eq:free} we have
\begin{equation*}
 Q\ll x^{u_1+\delta},\qquad R\ll x^{v_1},\qquad
 N\ge x^{2/5-o(1)},\qquad KR\ll x^{u_1+2v_1+\delta}.
\end{equation*}
Thus $R^2\le\sqrt x$, $Q/N\le x^{-\eta}$ and the saving covers
$x^{\delta+o(1)}\dim\cV$ for sufficiently small
$\eta,\delta,\kappa$, since $u_1<2/5$ and $u_1+2v_1<1$.

Having chosen $J_0,z,C_2$, then $C_3$ and finally $C_4$,
we can now sum the estimates. The cost of
the integrations, subdivisions, boxes and the removed factor
$2L$ is a fixed power of $L$. Increase the saving in
\eqref{eq:type} to cover this cost. For a prime power $p^l$,
$l\ge2$, fix $d\le x^\delta$. Unless $p^l=a(d)$, the
congruence forces $k\mid p^l-a(d)$, giving $\prec1$ moduli
per power and $d$. The principal average costs only a
harmonic divisor sum per power. For equality, each modulus
allows at most one power. Including the divisor weights the
cost is therefore $\prec x^{1/2+\delta}+x^{5/8}$. Since $R_0(p)=1$
on $\mathcal I$, partial summation proves the bound for
\eqref{eq:primeint}.

\subsection{The counting endpoints}\label{sec:counts}

Return to the original $x$. Split the counting interval into
dyadic pieces of scales $xL^{-C_5}\le Y\le x$. For large $x$,
\begin{align*}
 x^{\vartheta-\eps}&\le Y^{\vartheta-\eps/2},\qquad
                       x^{1+\kappa/2}\le Y^{1+\kappa},\\
 x^u&\le Y^{u_1},\qquad x^v\le Y^{v_1},\qquad
                       x^{\eta/20}\le Y^{\eta/10}.
\end{align*}
Here $\vartheta$ denotes either exponent for two factors.
The same comparison with $\vartheta=1,6$ transfers
\eqref{eq:supports}. Choose $\sigma<\delta/4$ so that
$Y_0=x^\sigma\le Y^{\delta/3}$ and retain the original rule.
We use the \emph{original} threshold
$z_*=x^{1/\max(1,\log\log x)}$ on every interval.
Uniformly for these $Y$, the threshold $z(Y)=Y^{1/J_0(Y)}$
of \eqref{eq:z} satisfies
\begin{equation*}
 \frac{\log z(Y)}{\log z_*}
  =\frac{\log Y}{\log x}\frac{\log\log x}{J_0(Y)}
     \sim \frac{\log\log\log x}{C_0}\longrightarrow\infty .
\end{equation*}
Thus $a(k)$ remains unchanged on passing between scales.
Also $\cA_2(D)$ increases with $D$ since one can shrink
the two capacities to any smaller product at least one.
For \eqref{eq:larger} we also have $x^\omega\le Y^{\omega_1}$.
Keeping the same $b_0$ and using monotonicity for $b_1$ shows that
the enlarged support is preserved.
The initial segment costs
$\ll(xL^{-C_5}+x^{5/8})L^{O_B(1)}$ by counting integers
in progressions and using the harmonic divisor bound.
Take $C_5$ sufficiently large. Summing the estimates for \eqref{eq:primeint}
proves Theorem~\ref{thm:main} for $j=2$ and the refinement
\eqref{eq:supports}, with the residue exponent halved. We also obtain the bound for
\eqref{eq:jointweight} with $u,v$ and a fixed pair of endpoints,
uniformly in the choices of the rows and of $\zeta$, provided
$\dim\cV\le x^{\eta/20}$.

For Theorem~\ref{thm:many} split $s'$ dyadically by the
triangle inequality. On $s'\sim S_0$ use grids of mesh
$xL^{-C_6}$ and $S_0L^{-C_6}$ for the two endpoints, using
all integers for the second when $S_0<L^{C_6}$. At each
pair of grid points choose $\lambda_b\in\cV_B$ and the phase of
$\zeta_b$ separately at every $b$ to attain the maximum
absolute value with weight $\tau(b)^B$. The maximum exists
by compactness of $\cV_B$. Writing $\mathcal G$ for the grid and $S_{b,g,\lambda}$
for the weighted inner sum at the point $g$, we use
\begin{equation*}
 \sum_b\max_{g\in\mathcal G,\lambda\in\cV_B}|S_{b,g,\lambda}|
 \le \sum_{g\in\mathcal G}\sum_b\max_{\lambda\in\cV_B}|S_{b,g,\lambda}|.
\end{equation*}
The grid costs a fixed power of $L$.
The dyadic restriction on $s'$ is allowed by differencing
the estimate at two endpoints.

For the rounding of the first endpoint, counting integers
gives a cost $\ll(xL^{-C_6}+x^{5/8})L^{O_B(1)}$ even when
the endpoints depend on $b$. For the second endpoint, when
$S_0\ge L^{C_6}$, any grid interval $U_b$ in this dyadic
range satisfies
\begin{equation*}
 \sum_{s'\in U_b}\tau(s')^B
 \le |U_b\cap\Z|^{1/2}
        \left(\sum_{s'\sim S_0}\tau(s')^{2B}\right)^{1/2}
             \ll S_0L^{-C_6/2+O_B(1)} .
\end{equation*}
On $(bs',a(bs'))=1$ we have $|E(y;bs',a(bs'))|\ll xL/(bS_0)$.
After summing $\tau(b)^B/b$ this gives a total cost
$\ll xL^{-C_6/2+O_B(1)}$. Taking $C_6$ sufficiently large
and increasing the saving at each grid point proves
Theorem~\ref{thm:many} in the displayed order.

For the other order let $\mathcal B$ be the prescribed set
of $b$'s, put $c=\eta/20$, and let $\mathcal W$ be any space of sequences on
$\mathcal B$ of dimension at most $x^c$. First fix
$y,z$. Choose a row $\alpha_s\in\mathcal W$ with
$|\alpha_s(b)|\le\tau(b)^B$ and a phase $\omega_s$ at each
$s$ to attain the weighted maximum. Form the matrix
\begin{equation*}
 C_{s,b}=\omega_s\tau(s)^B\alpha_s(b)\ind_{b\le z}
                                      \qquad (b\in\mathcal B).
\end{equation*}
Multiplying rows by scalars and setting whole columns to zero
gives $\operatorname{rank} C\le\dim\mathcal W$.
The sequences $s\mapsto C_{s,b}/\tau(b)^B$ are bounded by
$\tau(s)^B$ and span a space of dimension at most
$x^c$. Take these sequences as the rows in
\eqref{eq:jointweight}, with $\zeta_b=\tau(b)^B$ and $Z'=x^v$.
This proves the fixed endpoint bound in the other order.
The coprimality condition remains in the sum, outside $C$.
For a dyadic block in $b$, insert its indicator on the columns
before transposing. Apply the same grids with $b$ in place of $s'$. All
rounding errors above were estimated with nonnegative majorants
over entire intervals and therefore apply to any subset
$\mathcal B$. The two endpoints may thus depend on $s$.

\subsection{A single factorization and the exponent \texorpdfstring{$5/8$}{5/8}}\label{sec:onefactor}

We first prove \eqref{eq:main} under \eqref{eq:onefactor}.
Increase $u$ slightly to $u'$ in the same open range of
Theorem~\ref{thm:many}. Let $c_0$ be the dimension exponent
there for $u',v$. Take $\delta<c_0$ with $u+2\delta<u'$
and $\sigma<\delta/4$, decreasing the exponents for the residue
if necessary. The rule with a smaller cutoff is permitted at
a larger one by prescribing the empty set once the smaller
bound is exceeded.

Since $u+v<5/8$, we may apply \eqref{eq:partition} and
\eqref{eq:sampled}. For each remaining $d$ use
Lemma~\ref{lem:specialize} with $G_1=P_\alpha$, $G_2=P_\beta$.
Each convolution in the integral is supported on products
$b's$ with $b'\in\cA_2(x^u)$ and $s\le x^v$, since
$\cA_2(x^u)$ is closed under taking divisors.
Moreover $b=db'$ belongs to $\cA_2(d^2x^u)\subseteq\cA_2(x^{u'})$.
Indeed, of two bounds with product $d^2x^u$ the larger is
at least $d$. Divide it by $d$ and factor $b'$ within the
remaining bounds.

At each $d$ take a convolution approaching the supremum of
the absolute sum under the integral. Its second factor belongs
to the unit ball for the maximum norm. All these second
factors together span a space of dimension at most
$x^\delta\le x^{c_0}$. Since all prime factors of $b's$
belong to $\mathcal P_d$, \eqref{eq:partition} gives
$d(b)=d(bs)=d$. Thus $b$ determines $d$ and its second factor.
We can take absolute values before summing over $b$ and apply
Theorem~\ref{thm:many} once. Increasing the logarithmic saving
absorbs the uniform bound for the total variations.

\begin{proof}[Proof of the three-factor assertion and \eqref{eq:cubic}]
Take $0<\eps<1/100$. A triply well-factorable weight has
$H_1\le D^{1/3}$ and satisfies all the cubic inequalities in
\eqref{eq:cubic} by Lemma~\ref{lem:atoms}. We verify
\eqref{eq:onefactor} with $u=3/8-\eps/2$ and $v=1/4$.
Take the irreducible factors in decreasing order of $H_i$.
Put each into $\beta$ if the product of its support endpoint
and those already in $\beta$ is at most $x^{1/4}$. Put the
remaining factors into $\alpha$. The first factor fits.

When $i$ is rejected let $A_i,B_i$ be the products of the
endpoints already assigned to $\alpha,\beta$, respectively.
If the square condition holds, $A_iH_i^2\le x^u$ since
$H_1$ was taken. If only the cubic condition holds, then
\begin{equation*}
 A_iH_i^2\le D/(B_iH_i)<D x^{-1/4}\le x^{3/8-\eps}.
\end{equation*}
Thus Lemma~\ref{lem:atoms} puts the support of $\alpha$
in $\cA_2(x^u)$. This proves the assertions by
\eqref{eq:onefactor}.
\end{proof}

\section{Reduction of the linear sieve estimates to lengths}\label{sec:sievereduction}
We first record a consequence of the proof of Theorem~\ref{thm:sieve}.

\begin{corollary}\label{cor:sieve}
Impose $K_{j-1}p_j^2\le D$ at every position in place of
the tests defining the standard weights in Theorem~\ref{thm:sieve}.
Then the estimate holds with exponent $39/67$. One may use
$24/41$ on restricting to the union of the two sets
\begin{equation*}
                p_1^3p_2\le D^{41/24},\qquad p_2\le D^{1/4},
\end{equation*}
with missing primes replaced by one. The estimate at $3/5$
in \eqref{eq:upperatoms} holds with the square tests and the
corresponding conditions on $p_i$ in place of $H_i$, taking $S=k$.
In particular the first and third cubic
tests together with the square tests suffice for $3/5$. For the
lower sieve weights in Theorem~\ref{thm:sieve} one may take $3/5$ on
restricting
to $p_3\le Y(k)$, with $Y$ as in Section~\ref{sec:refinements}.
\end{corollary}

The second cubic test of the lower weight already implies
$p_2\le D^{1/4}$. For example, four prime lengths close to
$(0.24,0.21,0.19,0.16)$ to base $D$ satisfy the square tests
and the second cubic test but fail the fourth. Five lengths
close to $0.16$ satisfy the indicated upper tests but fail
the fifth. The corollary concerns distribution only and
asserts no sieve inequality for the enlarged supports.

For the proof of both statements we use the following convention.
Work on a subinterval of $[X,2X]$ with $x(\log x)^{-C}\le X\le x$,
for fixed $C$. Lengths in the combinatorial arguments are logarithms
to base $X$.
Throughout Sections~\ref{sec:sievereduction}--\ref{sec:lowersieve} we keep the original
sieve level $D$, the rule and both cutoffs in \eqref{eq:res} at the original $x$.
Let $\Theta$ be the exponent in the assertion being proved.
In Theorem~\ref{thm:sieve} it is $\vartheta_\pm$.
In Corollary~\ref{cor:sieve} it is $39/67$, $24/41$ or $3/5$
according to the restrictions in force.
In every case $\Theta\le5/8$ and
\begin{equation*}
 T=\log_X D\le\Theta-\eps+O_C(\log\log x/\log x).
\end{equation*}
We use the separate values of $\Theta$ only in the corresponding
choices of lengths.

\subsection{Separation of the sieve conditions}
In the original supports, for either sign we have
$K_{j-1}p_j^2\le D$ at every position. At an untested position
$j\ge2$ use $p_j\le p_{j-1}$ and the test at $j-1$. This also shows
$k\le D$.

Fix $0<\rho<\eps/1000$. For the standard weights take the primes
above $X^\rho$ singly. Multiply the others in descending order,
ending a group at the first product at least $X^\rho$, or at the end
of the list. Each such product is at most $X^{2\rho}$. There are
$O_\rho(1)$ groups. Fix their number, the type of each group, the
parity of its number of primes, and dyadic intervals for the
products $g_i$. Each group carries its own squarefree condition and
stopping rule. In particular each group of small primes satisfies
$g_i/P^-(g_i)<X^\rho$ even at the end, and $g_i\ge X^\rho$ unless
this is the last group. Between groups impose
$P^-(g_i)>P^+(g_{i+1})$. These tests specify a unique grouping and
the sign is $\prod_i\mu(g_i)$.

The case $k=1$ contributes zero. For the original weights the
parities specify the positions carrying cubic tests. Let $M_i(g_i)$
be the largest product of the preceding primes \emph{within} group
$i$ times the cube of the current prime at such positions. Omit the
condition for a group without a test. What remains is
\begin{equation*}
                        \left(\prod_{l<i}g_l\right)M_i(g_i)\le D.
\end{equation*}
The initial square test for the lower sign stays in the first group.
For the corollary fix also the number of primes in each group
truncated at three, so the required initial positions are known. Use
a second maximum for the square tests, with exponent two in place of
three. The tests on $p_1,p_2,p_3$ in Corollary~\ref{cor:sieve}
are also product tests. In $p_i\le Y(k)$ the three tests
have left sides $p_i$, $k^3p_i^2$ and $kp_i^9$ after moving
$k$ to the left and clearing fractional powers.
For unions and maxima, partition according to the tests
that hold, so that each part has a witness for a fixed choice
of the inequalities. Use bounded integer powers to remove rational
exponents. Expand each order test as an interval of differences
on a cyclic group of order larger than twice the range of the
integers. Its normalized Fourier coefficients have absolute sum
$O(\log X)$ by the geometric sum estimate. For a product test
with right side $D'<1$ the indicator vanishes, since the product
is a positive integer. For $D'\ge1$ take logarithms and use a
smooth step on $[-C_1\log X,C_1\log X]$ between
$\log\lfloor D'\rfloor$ and $\log(\lfloor D'\rfloor+1)$,
cut off smoothly on the left outside the range. This is exact
by integrality. Two integrations by parts give a transform
$\ll\min(\log X,|u|^{-1},X^{C_2}|u|^{-2})$.
Its $L^1$ norm is $O(\log X)$ and the phase factors over the groups.
Thus the total cost is a fixed power of $\log X$, even for unbounded
$r$.

For Iwaniec's weights we use the description of
Pascadi~\cite[Definition~5.1]{pascadi}. For fixed small
$\upsilon,\xi>0$ these are sums of $O_{\upsilon,\xi}(1)$ terms
\begin{equation*}
 (-1)^r\ind_{\{k=p_1\cdots p_r,\ P_i<p_i\le P_i^{1+\xi}
                                    \ \text{for all }i\}},
 \qquad P_i\in\{D^{\upsilon(1+\xi)^j}\mid j\ge0\}.
\end{equation*}
Here $P_1\ge\cdots\ge P_r$ satisfy the tests for the given
sign with the $P_i$ in place of the primes and $D^{1/(1+\xi)}$
in place of $D$. The grid intervals are equal or disjoint.
Within each common interval we keep the primes in weakly decreasing
order. Thus each integer in this summand is counted once with
sign $(-1)^r$, even when a prime is repeated. The upper endpoints
satisfy the original tests. For $D>1$ the product bound gives
$r\upsilon\le1$, and a grid interval of length zero contains no
primes.
For the application of Bombieri, Friedlander and Iwaniec~\cite[Theorem~10]{bfi}
in Section~\ref{sec:comparison}, first separate this weak ordering
by the Fourier expansion above. At each frequency the upper
endpoints satisfy the square tests, so Lemma~\ref{lem:atoms}
allows any prescribed split into two factors. The coefficients
of either factor are bounded by $r!$ and the Fourier expansion
costs only a fixed power of $\log X$.

We put each prime in a separate group and subdivide
each grid interval into dyadic intervals before choosing a
witness. We keep the order conditions within the original grid
intervals. This subdivision costs $O_{\upsilon,\xi}((1+\log X)^r)$
boxes, and the variation of each length to base $X$ is at most
$\log_X 2$. The factors $\zeta_p$ remain within the groups.

Keep only boxes containing a tuple satisfying the unexpanded tests.
Write $b_i$ for the group lengths in decreasing order,
$B_i=\sum_{l<i}b_l$ and $T=\log_X D$. Then
\begin{equation}\label{eq:sieveprefix}
 B_i+2b_i\le T+2\rho+o(1),\qquad
 B_i+3b_i\le T+4\rho+o(1)
\end{equation}
where the second inequality is used at the tested positions. Indeed
choose a witness in the box. Groups larger than $X^{2\rho}$ in that
tuple are the initial single primes. For all other groups use the
total length at most $T$. Changing to box lengths and reordering
changes each order statistic by $o(1)$. Decreasing individual
lengths and sorting again preserves these inequalities. Thus they
survive extraction of smooth parts, even though a separated product
can contain tuples outside the original support.

\begin{corollary}\label{cor:window}
Let $0<\eps<1/100$ and $1\le D\le x^{5/8-\eps}$. For either
sign in Theorem~\ref{thm:sieve}, the estimate there holds on restricting
the sum to moduli with at least two prime factors and
\begin{equation*}
                 x^{1/8-\eps/4}\le p_2\le x^{1/8}.
\end{equation*}
Here $\kappa,\sigma$ may be decreased in terms of $\eps$.
\end{corollary}

\begin{proof}
Separate $p_2$ from all other factors. For the upper sign
$p_1^2\le D^{2/3}$, and for the lower sign $p_1p_2^3\le D$.
Thus for both signs
\begin{equation*}
 p_1^2\le x^{1/2-\eps/2},\qquad
 \frac{K_{i-1}}{p_2}p_i^2\le \frac{D}{p_2}\le x^{1/2-3\eps/4}
                     \qquad(i\ge3).
\end{equation*}
Use the separation above at $X=x$, retaining $p_1,p_2$ singly
and imposing the interval on $p_2$ before separation.
In every box with a witness, take the upper endpoints for all
groups other than $p_2$. Their product is $\ll_\rho D/x^{1/8-\eps/4}$
by the witness, with a further fixed constant for Iwaniec's weights.
For the initial single primes the displayed square tests still
hold up to a fixed factor. For a later group the product of
preceding endpoints times its squared endpoint is at most the
total product times $O(x^{2\rho})$. Thus all these tests hold
with bound $x^u$, where $u=1/2-\eps/4$.

Consequently every product from these groups lies in
$\cA_2(x^u)$, by the placement argument of Lemma~\ref{lem:atoms}
in the given order. At fixed Fourier variables the other sequence
is supported on $p_2\le x^{1/8}$. The convolution is divisor
bounded since the number of groups is bounded. Apply
\eqref{eq:onefactor} with $v=1/8$ in Theorem~\ref{thm:many}(i).
The logarithmic saving absorbs the subdivisions and Fourier
integrals.
\end{proof}

\subsection{Order of the reductions}
Write $L=\log X$, $J_*=\lceil C_3\log L/\log\log L\rceil$,
$z=X^{1/J_*}$ and $z_0=X^{1/(\log L)^3}$. Apply \eqref{eq:partition}
and \eqref{eq:sampled} with $X,\delta_0$ in place of $x,\delta$, and
$\sigma<\delta_0/4$. The inequality $z_*\le z$ follows as in
Section~\ref{sec:conclusion}. Write $g_i=d_i g'_i$ with
$\prod_i d_i=d$, requiring that every prime of $g'_i$ belong to
$\mathcal P_d$. For each tuple of groups, $(d,k/d)=1$ forces
$d_i=(g_i,d)$, also after separation of the tests. The trivial cost
of discarded terms is covered by Section~\ref{sec:prefix}, taking
the saving to absorb all Fourier integrals. Each copy uses $a(d)$.

Subdivide $d$ and the $g'_i$ dyadically. Retain the ordered
factorizations of $d$ as copies, at most $\tau(d)^{O_\rho(1)}$ in
the standard case, and a fixed divisor power in the vector case. For
each copy all rough coefficients are independent between groups.
Write $t$ for their total length. Discard whole boxes with the
product of the scales for $d$ and the rough groups at most
$X^{1/2-\delta_0}$. This is done on the prime sum by
Bombieri--Vinogradov, using Cauchy's inequality and the trivial
bound to absorb divisor powers as in Section~\ref{sec:conclusion}.
Thus $t\ge1/2-2\delta_0-o(1)$.

Only now use the order three Heath-Brown identity as in
Section~\ref{sec:conclusion} with the completely multiplicative
cutoff $R(n)=\ind_{P^-(n)>z_0}$. The at most six arithmetic lengths
can be normalized to sum to one. The three possible M\"obius
variables have lengths at most $1/3+O(1/\log X)$. All other
variables are free. The logarithmic factor in the identity is
divided by $2\log X$ and restored at the end. We work with the
resulting von Mangoldt sum on the retained boxes. In particular the
small-modulus estimate has already been made on the prime indicator.
We use the smooth intervals and the endpoint estimate there. In a
selected product of length $\nu\ge\eta>0$ a factor has length at
least $\eta/6$. With $g(n)=\ind_{P^+(n)\le z_0}$ the identities
$R=1*(\mu g)$ and $\mu R=\mu*g$ reduce the character sum on this
factor to complete periods or Siegel--Walfisz for $\mu$, after the
Rankin bound for smooth divisors above the square root of its scale.
This gives the character sum hypothesis in
Proposition~\ref{prop:type}. The arithmetic sequences are common to
all copies.

\subsection{The analytic alternatives}
Take a subset of the arithmetic variables of length $\eta\le\nu\le1/2$ and a subset of the rough modulus factors of length $q$. Write
\begin{equation*}
 N=X^\nu,\quad Q=X^q,\quad V=X^v,\quad v=t-q,\quad
 F=N/Q=X^f,\quad c=\nu+v=t+f .
\end{equation*}
From two copies of the remaining modulus factors choose subproducts
of lengths $i\ge j\ge0$, respectively. Put $I=X^i$, $J=X^j$,
$P=IJ=X^p$. An empty product is a mass at one. The two
representations required in Proposition~\ref{prop:type} are
identical by associativity of convolution. Both matrices have rank
at most one, and the remaining convolution is independent of the
integer of scale $Q$. More precisely, for each copy of $d$ the three
coefficient functions obtained by convolution in the $Q,V/I,I$
groups have divisor bounds, and the $Q$ group is identical in the
second representation with $V/J,J$. The cutoffs defining the
arithmetic interval have already been removed by the endpoint
estimate. No condition on $dqw$ is reimposed after separation apart
from coprimality with $a(d)$. The choices are common to all copies
in a box. In \eqref{eq:type}
the $Q$ group belongs to $\gamma_{d,q}$, with $q$ there denoting
the integer in that group. The remaining convolution $\lambda_d$ is
independent of that integer.

Require $f,i\ge\eta$ and either \eqref{eq:budget} or the
conditions for \eqref{eq:three}, using $X$ in place of $x$.
These are the two alternatives of Proposition~\ref{prop:type}.
We shall also use \eqref{eq:ratcondition} under the hypotheses
of Corollary~\ref{cor:extra}, with $J=1$. In this case take
the inner variable in the second copy to be one and put
the whole complementary product in its outer variable.

For the additional restrictions of Corollary~\ref{cor:sieve}
insert the cutoffs on the first primes before separation.
The positive margins below depend only on $\eps$. Take $\eta$
smaller than a hundredth of these margins, then $\delta_0$ and the
residue exponent $\kappa_0$ at scale $X$ sufficiently small in terms
of $\eta$. All these choices precede the auxiliary logarithmic
savings. Take $\kappa\le\kappa_0/2$, so
$x^{1+\kappa}\le X^{1+\kappa_0}$ for large $x$. All separations and
subdivisions cost fixed powers of the logarithm. As in
Section~\ref{sec:conclusion}, delete prime powers and apply partial
summation. On the initial interval up to $x(\log x)^{-C}$ the
trivial bound, summed with divisor bounded weights, suffices for
large $C$ since the moduli are below $x^{5/8}$. Thus obtaining one
of the alternatives or a free-variable estimate in every box
suffices for Theorem~\ref{thm:sieve}.

\section{The upper linear sieve and the third largest factor}\label{sec:uppersieve}

We prove the upper estimate, the assertion of
Corollary~\ref{cor:sieve} at $3/5$ and the bound under
\eqref{eq:upperatoms} together. For the upper linear sieve
Pascadi~\cite[Proposition~5.2 and Lemma~5.3]{pascadi} places
the factors into three groups. We use both copies of the
factors left out of $Q$. When the first factor exceeds
$x^{4/15}$ we may also need the fourth moment for rational
points in Lemma~\ref{lem:ratfour}.

On the interval scale $X$ take $0<\eps<10^{-3}$ and put
\begin{equation*}
       T=\log_X D,\qquad A_0=\max\{0.58,T+\eps/100\}
                             \le3/5-\eps/2 .
\end{equation*}
We have \eqref{eq:order} and $t\ge1/2-\varpi/10$
for the rough factors, using \eqref{eq:sieveprefix} for the
sieve or \eqref{eq:groupedatoms} for ordinary weights, with
the grouping and extraction parameters sufficiently small
in terms of $\eps,\varpi$. Here $\varpi$ can be taken arbitrarily
small in terms of $\eps$. The first three ordered lengths
are bounded by the corresponding lengths of the witness
up to $o(1)$, or by $2\rho+o(1)$ for a new group of
small factors. For ordinary weights use $H_i$ in place
of the witness and $2\delta$ for the small groups.

Put $\xi=\eps/10$. For $i=2,3$ denote by $\mathcal C_i$
the condition
\begin{equation*}
 b_i\le y(A_0,t)-\xi,\qquad
 y(A_0,t)=\max\{1/7,1-3t/2,(6-7A_0-t)/9\}.
\end{equation*}
In every case $\mathcal C_3$ holds. For the upper sieve,
$5b_3\le A_0$ and $b_1\le A_0/3$ by the cubic tests.
For the restricted lower sieve we retain $b_1+3b_2\le A_0$.
Under \eqref{eq:upperatoms} and its analogue for primes we
have in addition
\begin{equation*}
        3b_1+b_2\le1-\xi \qquad\text{or}\qquad \mathcal C_2 .
\end{equation*}
Indeed fix each alternative before taking boxes. For ordinary
weights $t\le\log_X S+o(1)$ since the product of the
original support endpoints is $S$ and grouping preserves it.
For the sieve use $S=k$ from the witness tuple. Its group
lengths add to $\log_X k+o(1)$ before extraction, and
extraction can only decrease them. The function $y$ is
nonincreasing in each argument, and
$\log_X Y(S)=y(T,\log_X S)-\eps+o(1)$. This proves the
assertions if $A_0=T+\eps/100$, taking $\rho,\delta$ small
enough. For $A_0=0.58$ we have
$y(A_0,t)\ge34/225$ and $b_3\le A_0/4=0.145$.
If $3b_1+b_2>1-\xi$, then $b_1+2b_2\le A_0$ gives
$b_2<(0.74+\xi)/5<34/225-\xi$.

For example take $D=x^{0.587}$ and convolve prime indicators
on $(x^b/2,x^b]$ with the nine lengths
\begin{equation*}
 0.293,\quad 0.145,\quad 0.0745/2^j\quad(0\le j\le6).
\end{equation*}
These satisfy \eqref{eq:atoms} with two factors. The intervals
are disjoint for large $x$ and each polynomial is linear.
Here $\log_x S=0.587-0.0745/64+o(1)>24/41$ and
$\log_x H_2=0.145+o(1)$. Thus
$D^7 S H_2^9<x^{5.9999}$ whereas $D^8 H_2^9>x^6$.

\subsection{A choice when one factor is omitted in the second copy}

We record a limiting form of the last choice in
Lemma~\ref{lem:choice}. Take a sequence with $\varpi\to0$ and
pass to limits in $A_0,t$ and the finitely many lengths
in question. Denote limits by the same letters. We fix the
choices involving these finitely many factors along a subsequence.
We check $f\ge \varpi$ and $E_1\le-2\varpi$ on the actual lists before
passing to the limit.
Let $b=b_2$ or $b_3$ with $\mathcal C_2$ or $\mathcal C_3$,
respectively. For $b=b_2$ suppose also that $3b_1+b_2\ge1$
in the limit. Suppose an arithmetic subsum has limiting length
$\nu$ satisfying
\begin{equation}\label{eq:limitchoice}
               (1-b)/2\le\nu\le(1+2b)/3 .
\end{equation}
Then \eqref{eq:three} can be achieved with $\eta=\varpi/100$,
allowing $E_3^*$ when $3v+j\le1/2$.

Indeed \eqref{eq:limitchoice} gives $b\ge1/7$. We have
$b\le4/25<1/6$ since $5b\le3A_0-1$ for the second factor
and $4b\le A_0$ for the third. Hence
\begin{equation*}
       b\le1-3t/2-\xi\qquad\text{or}\qquad
                            7A_0+t+9b\le6-9\xi .
\end{equation*}
On the actual lists set $s=b+2\nu-1$, $\lambda=\max(\varpi,s+2\varpi)$.
Fill $Q$ greedily up to $\nu-\lambda$ but leave out $b$
even if it fits. The preceding factors all fit since their
total length is at most $A_0-2b<11/35$ and the limiting
capacity is $1-b-\nu>7/18$. Take $i=v$, $j=v-b$. Thus
$E_1=s-f\le-2\varpi$ and $f\ge \varpi$. Pass to a subsequence on
which $j$ converges.

If $j$ tends to zero, then in the limit $p=b$, $3v+j=3b<1/2$,
$f<v$ since $\nu<t$, and
\begin{equation*}
          E_3^*=b+f/2-\nu/2=(3b-t)/2\le-1/100,
\end{equation*}
since $b\le4/25$ and $t\ge1/2$. This also covers a nonempty
list of later rejections of total length tending to zero.

If $j$ has positive limit, the last rejection is greedy and
has length at most $j$. In the limit \eqref{eq:greedy} gives
$c\le A_0+s$, so
\begin{equation*}
        j\le A_0+\nu-1,\qquad f=\nu+b+j-t\le s+j .
\end{equation*}
The latter inequality implies $t\ge1-\nu\ge(2-2b)/3$.
This excludes $b\le1-3t/2-\xi$. Hence $7A_0+t+9b\le6-9\xi$
and $A_0\le(16-25b)/21$. Combining this with either of
the initial bounds on $b$ gives $b\le3/20$. Consequently
$j\le(2-11b)/21\le1/49$, $p=b+2j<1/4$ and $f\le s+j<b$.
Keeping $t$ in the formula for $f$ gives
\begin{align*}
 3v+j-f/2&=5b/2+7j/2-\nu/2+t/2\\
          &\le (7A_0+t+9b-5)/2\le1/2-9\xi/2,\\
 E_3&\le b+3j+3s/4-\nu/2\\
    &\le53b/12+3A_0-29/12\le(71b-11)/84\le-1/240 .
\end{align*}
These fixed margins and the bounds for $E_1,f$ on the
actual lists prove the assertion.

\subsection{A large first factor}

We first give a choice at level $3/5$ that allows the first factor
to exceed $4/15$. As in Lemma~\ref{lem:choice}, all products
below are products of whole factors. Put
\begin{equation*}
 U=4/15,\quad h=2/15,\quad g=1/15,\qquad
 B=b_1,\quad C=b_2,\quad D'=b_3 .
\end{equation*}

\begin{lemma}\label{lem:largefirst}
Take $A_0,\xi$ as above. Assume \eqref{eq:order},
$t\ge1/2-\varpi/10$ and $B>U$. Suppose that
\begin{equation*}
       3B+C\le1-\xi\qquad\text{or}\qquad \mathcal C_2 .
\end{equation*}
Then the conclusion of Lemma~\ref{lem:choice} holds for all
sufficiently small $\varpi>0$ depending only on $\eps$, with
$0.35$ in place of $0.34$ and with two further options.
We may use $E_3^*$ when $3v+j\le1/2$, or the conditions of
Corollary~\ref{cor:extra} for \eqref{eq:ratcondition}.
\end{lemma}

\begin{proof}
Suppose there is a sequence of exceptions with $\varpi\to0$.
Take limits of $A_0,t$, of the arithmetic lengths and of the first
four modulus lengths. We pass to further subsequences whenever
needed and use the same symbols for limits. The number of
arithmetic lengths is bounded. We may fix all decisions on
the first three factors for every subsum and work with the
shorter side when a subsum has limit $1/2$.

For a positive limiting subsum $\nu\le1/2$ use the greedy
choice with capacity $\nu-\varpi$. By \eqref{eq:greedy}, $c<A_0+\varpi$.
No sum $p$ from the two rejected lists can belong to
$[z,U]$, where $z=2c-1+\varpi<1/5$. Indeed, the last three
bounds in \eqref{eq:budget} follow by increasing $p,c$
to $U,A_0+\varpi$ and decreasing $t$ to $1/2-\varpi/10$.
Ignore $B$ when it is rejected and put $u=B+\nu$ in that
case, $u=\nu$ otherwise. We have $C<1/6$ and $D'<h$.

Decide whether $C>h$ before taking limits, passing to a
subsequence on which this decision is fixed. If $C>h$ and
$C$ is rejected, then $C<z$ and every further
rejection is $<z/2$, by using it twice. None exceeds $g$,
since adding it to $C$ would give a sum in $[z,U]$.
Starting with $C$ and adding both copies of the remaining
rejections gives $2(c-u)-C<z$. Thus $u\ge(1-C)/2$
in the limit.

In all other cases we claim $u\ge1/2$ in the limit. Every
remaining rejection is $<z/2$. Write $d_1\ge\cdots\ge d_m$
for those exceeding $g$, and $s$ for the sum of the others.
Adding the two copies of the small rejections to $2d_1$
gives $2d_1+2s<z$, with $d_1=0$ if $m=0$.
This proves the claim unless $m\ge2$. Then
$2d_m+d_{m-1}>U$ since it exceeds $3g>z$. If $m\ge3$,
\eqref{eq:order} gives
$A_0\ge B+d_1+d_{m-1}+2d_m>B+4U/3>3/5$.
If $m=2$, then $c-u=d_1+d_2+s<2c-1+\varpi$, so $u>2/5$
in the limit. The capacity after the decision on $B$ tends
to $u-B>1/10$. As $d_1<1/10$, some factor of length at
least $d_1$ between $B$ and $d_1$ must have been accepted.
This gives the same contradiction to \eqref{eq:order}.

Consequently every positive single arithmetic length, being
at most $0.35$, has $B$ rejected. It is of one of two types
\begin{equation*}
 1/2-B-C/2\le n\le C,\qquad 1/2-B\le w\le B ,
\end{equation*}
where the first type requires $C\ge h$.
In fact $n>7/60$, $w>1/5$. A pair of lengths of the first
type has sum in $(7/30,1/3)$ and must be of the second type,
by the same argument as for a single length. Pair until
at most one $n$ remains. If such an $n$ remains, every
$n+w$ lies in $(B,1/2)$, hence $n+w\ge(1-C)/2$. Therefore
$w\ge(1-3C)/2>1/4$. There must be three $w$'s since
$n+2B\le C+2B<1$. Now $3B+C\ge1$ and
\begin{equation*}
  (1-C)/2\le n+\min w\le(1+2C)/3 ,
\end{equation*}
so $C\ge1/7$. Since $3B+C\ge1$, the hypothesis gives
$\mathcal C_2$. Apply \eqref{eq:limitchoice} with $b=C$ and
$\nu=n+\min w$, a contradiction.

Four lengths of type $w$ remain. For each partition into two
pairs take the shorter length $\nu$. Since $\nu\ge1-2B>B$,
we have either $\nu=1/2$ or $\nu\le B+C$. At least one
partition gives $1/2$. Otherwise the six pair sums lie
at or below $B+C$ or at or above $1-B-C$.
Two pairs with a common member differ by at most $2B-1/2$,
strictly less than $1-2(B+C)$ by $B+2C\le A_0$ and
$B\le A_0/2$. Thus all six sums lie on the same side of
$1/2$, contrary to their mean.

Use $\nu\to1/2$, keeping $\nu\le1/2$ before taking the limit.
Write $a=t-1/2$ in the limit. Take the same greedy choice,
now with $i=j=v$, so that $E_1=2\nu-1-f\le-\varpi$. Before
taking limits $v\ge 0.9\varpi$. In the limit $v\le A_0-1/2<1/10$
and $f=v-a$. The limiting $E_2$ and the improved $E_3$ are
\begin{equation*}
 3v-f/2-1/4,\qquad 9v/4+f/2-1/4 ,
\end{equation*}
respectively. If $a=0$ the first suffices. Otherwise
$f<v$ and failure requires
\begin{equation*}
 v\ge R=\max\{(1-2a)/10,(1+2a)/11\}.
\end{equation*}
Hence $a<1/20$, $2a<R$ and $R\ge2/21$.
The same choice $i=j=v$ works for any complementary product
to $Q$ whose length tends to a point of $(a,R)$. In fact
$f$ then has a positive limit and $f<v$. Thus no such
subproduct can occur.

By \eqref{eq:order} the fourth length is less than $R$ in
the limit, since $B+4R>3/5$. All factors from the fourth
onward have lengths at most $a+o(1)$, and their limiting
sum is at most $a$. Otherwise add them until first exceeding
$a+\zeta$ for some sufficiently small fixed $\zeta>0$.
The resulting length is between $a+\zeta$ and $2a+\zeta+o(1)$,
a contradiction. Thus $B+C+D'\ge1/2$. Since
$B+C\le3A_0/4<9/20$, we have $D'>1/20>a$. Taking
the third factor alone as the complementary product shows that
$D'\ge R$. Hence
\begin{equation*}
       B+C\le A_0-2D'<3/5-4/21=43/105<5/12 .
\end{equation*}
The shorter sum $\nu$ in any partition into pairs exceeds
$B$. If $\nu<1/2$, then $C$ was rejected and
$(1-C)/2\le\nu\le B+C$, which is impossible since $C<1/6$.
Thus all pair sums are $1/2$, so each $w=1/4$.

Take one such $w$ for $\nu$, put just the second and third
factors into $Q$, and use the first factor for $i=B$, with
$j=0$. We have
\begin{equation*}
 1/2-B\le C+D'\le A_0-B-D'<5/21,\qquad
         1/84<f=1/4-C-D'\le B-1/4<B.
\end{equation*}
Since $t<11/20$ and $c=t+f<3/10+B$, the two expressions
in \eqref{eq:ratcondition} satisfy
\begin{align*}
 c+t-1-B/2 &<B/2-3/20<0,\\
 B+c/2+3t/2-3/2 &<3B/2-21/40<0 .
\end{align*}
Here $B\le A_0/2<3/10$, and $t+c+3\nu/2<2$.
All required inequalities have strict margins in the limit,
a contradiction.
\end{proof}

\subsection{The remaining first factors}

Suppose $b_1>4/15$. The upper sieve is already excluded.
For the restricted lower sieve we have
$b_2\le(A_0-b_1)/3<1/9$. Thus in every remaining case
Lemma~\ref{lem:largefirst} applies with a fixed $\xi>0$.

Now assume $b_1\le4/15$. In what follows a tilde denotes
multiplication by $15$, so that $\tilde b_i=15b_i$,
$\tilde t=15t$ and $\tilde\varpi=15\varpi$. We leave $A_0$ unchanged.
Put $A=9$ and $U=4$. For some fixed $\Delta>0$ in terms of
$\eps$ we have
\begin{equation}\label{eq:upperlengths}
 \begin{gathered}
 \tilde B_i+2\tilde b_i\le15A_0\le A-\Delta,\qquad \tilde b_1\le U,\\
 \tilde b_3/15\le y(A_0,\tilde t/15)-\xi .
 \end{gathered}
\end{equation}
In either part of the argument a variable longer than
$21/4$ in the enlarged units is free. As in \eqref{eq:longchoice},
fill $Q$ greedily up to $21/4-\Delta/2$.
The total length $\tilde t$ in these units is at least $7$ for
sufficiently small extraction parameters, so a rejection occurs.
By the square condition at the last rejection the remaining
length is at most $15/4-\Delta/2$. Thus Lemma~\ref{lem:free}
applies with a power saving since the total length plus the
remaining length is less than $15$. The margin covers the
small divisor and the truncation in Section~\ref{sec:conclusion}.

\subsection*{The rejected factors}

Suppose that neither \eqref{eq:budget} nor \eqref{eq:three}
can be secured with a uniform margin. Take a sequence of
failures with $\tilde\varpi\to0$ in the enlarged scale, $\tilde t\ge15/2-\tilde\varpi/10$
and required margin $\eta=\tilde\varpi/1500$ in the original units.
Pass to limits in $A_0,\tilde t$, the at most six arithmetic lengths
and the first nine modulus lengths, padding with zeros. Call the
modulus lengths with limit greater than $1$ large. By
\eqref{eq:upperlengths} there are at most seven such lengths. All others
are at most $1+o(1)$ each. We make the greedy choices in the
original lists. Passing to a subsequence, the decisions on
large entries are fixed for each of the finitely many arithmetic
subsets used below.

For a subsum of positive limiting length $\tilde\nu<15/2$ take the
modulus factors in decreasing order, placing an entry in $Q$
if it fits within $\tilde\nu-\tilde\varpi$. Write $\tilde q$ for the resulting length
and $\tilde c=\tilde t+\tilde\nu-\tilde q$. By \eqref{eq:upperlengths} at the last rejection we have
$\tilde c<A-\Delta+\tilde\varpi$. It suffices to find a sum
\begin{equation*}
                   2\tilde c-15+\tilde\varpi\le \tilde p\le U+o(1)
\end{equation*}
from two copies of the rejected entries. Indeed $\tilde p\ge2\tilde\varpi$ and
the larger of the two chosen sums is at least $\tilde\varpi$.
Upon division of lengths by $15$, the second inequality of
\eqref{eq:budget} has fixed slack by $A+3U/2=15$.
The last two expressions are nondecreasing in $c,p$ and
nonincreasing in $t$. At $(c,p,t)=(3/5,3/11,1/2)$ in the
original scale they equal $-153/7040,-41/7040$.

Henceforth use limiting values. Let $W$ be the sum of the
large rejections, and $P$ any sum from two copies of these,
including zero. Failure implies that no $P$ lies in $[3,U]$
and
\begin{equation}\label{eq:rejection}
                \tilde\nu+W-P/2\ge15/2\qquad(P<3).
\end{equation}
Indeed the threshold $2\tilde c-15+\tilde\varpi$ stays strictly below $3$.
If \eqref{eq:rejection} fails, add the smaller rejections from
both copies. Their total is $2(\tilde c-\tilde\nu-W)$ up to $o(1)$, so
the threshold is reached. The last increase costs at most
$1+o(1)$. Also, if $d$ is the last large rejection and $\tilde q_0$
the sum of entries accepted before it, then
\begin{equation}\label{eq:lastrejection}
         \tilde\nu\le \tilde q_0+d,\qquad \tilde q_0+W+d<9,\qquad \tilde\nu+W<9 .
\end{equation}
Here the second inequality follows from \eqref{eq:upperlengths} at $d$.
With no large rejection \eqref{eq:rejection} itself is impossible.

\subsection*{At most two entries of length at least two}

Suppose $\tilde b_3<2$. Each large rejection is either a length
$u\in(1,3/2)$ or a length $v\in(2,3)$, by using it once
or twice. Write $r,s$ for their respective counts. We have
$s\le2$, and every mixed pair has $u+v>4$.
For $r\ge1$ let $d$ be the smallest length of the first kind.
For $r\ge2$ let $d'$ be the next smallest. Using $d$ twice and
$d'$ once gives $2d+d'>4$. Since $d\le d'<3/2$, we obtain
\begin{equation*}
 d>5/4,\qquad d'>4/3,\qquad
                 \sum u+d>4(r+1)/3 .
\end{equation*}
In this count put $m=r+2s$. We have $m\le5$. Indeed $r\ge6$ violates
\eqref{eq:lastrejection}. For $s=1,r\ge4$ use $v>5/2$ and
$\sum u+d>20/3$. For $s=2,r\ge2$ use
$W+d>2(4-d)+3d>9$.

Consider a positive arithmetic single length $\tilde\nu\le21/4$.
In \eqref{eq:rejection} use a length $v$ once if present, and
otherwise a length $u$ twice. For $m=1$ this gives a contradiction.
For $m\ge2$ we have $W-P/2<3(m-1)/2$, giving
\begin{equation*}
                     \tilde\nu>3(6-m)/2.
\end{equation*}
Thus $m\ge3$. If $m=5$ then $r\ge1$ and $\tilde\nu>3/2>d$,
so $\tilde q_0\ge d$. Yet $W+2d>9$ in each case. For $s=0$ use
$\sum u+d>8$, for $s=1$ use $v>5/2$ and $\sum u+d>16/3$
and $d>5/4$, and for $s=2$ use $v>4-d$ twice.

For $m=4$ we have $\tilde\nu>3$. The first entry must have been
accepted, since a rejection of length at least $3$ suffices.
Two large rejections of the second kind would force $\tilde b_3\ge2$.
One such rejection and two of the first kind give
$\tilde q_0+W+d\ge \tilde b_1+v+\sum u+d>5+4$, also impossible.
Thus all four are of the first kind. Since
$W\ge d+3d'=\tfrac12(2d+d')+\tfrac52d'>16/3$,
\eqref{eq:lastrejection} gives
\begin{equation*}
              3<\tilde\nu<9-W<11/3.
\end{equation*}
Since $\sum u+d>20/3$, we have $\tilde q_0<7/3$. Two entries
accepted before $d$ would give $\tilde q_0\ge2d>5/2$, so only the
first entry was accepted there. It follows that
$\tilde b_1=\tilde q_0>3/2$. The first five lengths have sum
$\tilde q_0+W\ge\tilde\nu+W-d>7$, as the three largest $u$ have sum
greater than $4$. By \eqref{eq:upperlengths} there are no further
large entries. In particular all large entries exceed $5/4$.

For $m=3$ we have $W>4$, using either a mixed pair or three
lengths of the first kind. Thus $9/2<\tilde\nu<5$. The positive
single lengths lie in $(3,11/3)$ or $(9/2,5)$ and sum to
$15$, so there are four. Four lengths from the lower interval
sum to less than $44/3$, while two from the upper interval
and two others sum to more than $15$. Thus exactly three
belong to $(3,11/3)$ and one to $(9/2,5)$. Take for $\tilde\nu$ the sum
of the two largest of the first three. This gives
$20/3<\tilde\nu<22/3$. The preceding description of the five large
entries and \eqref{eq:lastrejection} allow at most one large rejection.
Using it once or twice in \eqref{eq:rejection} gives a contradiction
if it is of the first kind. A rejection of the second kind
would have to be $\tilde b_1<7/3$, which was accepted.

\subsection*{Three entries of length at least two}

Now let $B=\tilde b_1$, $C=\tilde b_2$, $E=\tilde b_3\ge2$. We have
$B+C+2E<9$, so $B<3$ and $C<5/2$.
For any later large length $u$ we have $B+C+E+2u<9$,
whence $3<B+u<4$ and likewise for $C,E$. Thus a rejection
among the first three excludes any later large rejection.

Consider an arithmetic subsum of length $0<\tilde\nu\le21/4$.
At least one of $B,C,E$ is rejected. A single rejection
among them is impossible by \eqref{eq:rejection}, taking it once.
If all three are rejected, use $P=B$ to get
\begin{equation*}
           7/4<15/2-B/2-C-E\le\tilde\nu\le E .
\end{equation*}
If two are rejected, the larger one used once gives $\tilde\nu>3$,
so $B$ is accepted. The other two then give
\begin{equation*}
          33/8<15/2-C/2-E\le\tilde\nu\le B+E<5 .
\end{equation*}
Indeed $2C+2E<9$ gives $C/2+E<27/8$, and $C+E\ge4$.

Pair the single lengths in the first interval until at most
one remains. Each pair has sum in $(7/2,9/2)$, since
$4E\le15A_0<9$. This sum is at most $21/4$ and exceeds $E$, so
it lies in the second interval. Four sums in the second
interval would exceed $15$, whereas three alone would fall
short of $15$. Two of them and one short length would sum
to less than $10+9/4$. Hence one short length $n$ and
three longer ones $w_1,w_2,w_3$ remain.
For $\tilde\nu=n+\min_i w_i$ we have
\begin{equation*}
 B+C<5<\tilde\nu\le(15+2E)/3 .
\end{equation*}
If $\tilde\nu\ge15/2-E/2$, return to the original units.
By the second line of \eqref{eq:upperlengths} we can apply the argument
following \eqref{eq:limitchoice} with $b=E/15$, arithmetic length
$\tilde\nu/15$ and parameter $\varpi=\tilde\varpi/15$.
The resulting margin $\eta=\varpi/100=\tilde\varpi/1500$
contradicts the assumed failure.

If $\tilde\nu<15/2-E/2$, accept $B,C$, omit $E$ and continue
greedily. With no later rejection $\tilde c=\tilde\nu+E<15/2+E/2<9$.
Otherwise $\tilde c\le A-\Delta$ in the limit as before.
A later large rejection pairs with $E$ to give a sum in $(3,4)$.
If there is none, use $P=E$ and the smaller factors as in
\eqref{eq:rejection}. In either case $\tilde p\le4+o(1)$ and
$\tilde c$ stays strictly below $9$, giving \eqref{eq:budget}.
This completes the choice of factors.

Apply Proposition~\ref{prop:type} or
Corollary~\ref{cor:extra} as in Section~\ref{sec:sievereduction}.
For \eqref{eq:upperatoms} sum as in Section~\ref{sec:conclusion},
with the small parameters of Proposition~\ref{prop:type}
chosen in terms of the fixed margins. Taking the minima of the
admissible $\kappa,\sigma$ over these cases completes the proof
of the refinements of Section~\ref{sec:refinements}.

\section{The lower linear sieve weight}\label{sec:lowersieve}

Take $\Theta=24/41$ for the lower weight and the union in
Corollary~\ref{cor:sieve}, and $\Theta=39/67$ for the square
tests alone. We may assume $0<\eps<10^{-3}$. Put
\begin{equation*}
 A_0=\Theta-\eps/3,\qquad \varpi=\min(10^{-9},\eps/10^5),
 \qquad \eta=\varpi/100 .
\end{equation*}
By \eqref{eq:sieveprefix} and the choice of $\rho$ we have
\eqref{eq:order}, with $t\ge1/2-\varpi/10$ for sufficiently small
$\delta_0$. At $\Theta=39/67$ use \eqref{eq:secondfactor}.
For the lower weight the cubic test at the second position
gives $4b_2\le b_1+3b_2\le A_0$, with zeros appended as
necessary. Thus $4A_0+9b_2/2\le41A_0/8<3-50\varpi$.

For the union we initially have $3\log_X p_1+\log_X p_2\le41T/24$
or $\log_X p_2\le T/4$. As in \eqref{eq:sieveprefix}, grouping and
reordering increase either length by at most $2\rho+o(1)$, and
removing the $d_i$ can only decrease the order statistics. Thus
\begin{equation*}
   3b_1+b_2\le41T/24+8\rho+o(1)
        \qquad\text{or}\qquad b_2\le T/4+2\rho+o(1),
\end{equation*}
giving \eqref{eq:fork} since $T\le24/41-\eps+o(1)$.

Lemma~\ref{lem:choice} now applies in every box. If a length
$\nu>0.34$ occurs, its variable is free. When $t<\nu-2\varpi$,
complete this variable alone as in Section~\ref{sec:complete}.
Its length is $W=X^{\nu+o(1)}$, and the moduli in the box are
bounded by $D_*\ll X^{t+\delta_0}$. Apart from an error with
arbitrary logarithmic saving, the cost is
\begin{equation*}
 \prec XD_*/W\ll X^{1-2\varpi+\delta_0+o(1)} .
\end{equation*}
This saves a fixed power since $\delta_0<\varpi$.

When $t\ge\nu-2\varpi$, the capacity $\nu-4\varpi$ is strictly below
the total length $t$. The greedy choice therefore rejects at
least one factor. We may now use \eqref{eq:longchoice} and the
subsequent truncation with $X,\delta_0$ in place of $x,\delta$.
For each copy of $d$ the rejected coefficient is common to the
accepted integers. The number of copies is bounded by a fixed
divisor power, so the saving in \eqref{eq:free} covers the
$X^{\delta_0+o(1)}$ choices of $d$, its copy and the retained
divisor.

If all lengths are at most $0.34$, use Proposition~\ref{prop:type}
as in Section~\ref{sec:sievereduction}. Summing the boxes proves
Theorem~\ref{thm:sieve} and Corollary~\ref{cor:sieve}.

\begin{samepage}
\section*{AI Use Disclosure}
The authors used AI tools in the preparation of the manuscript
and take full responsibility for its contents.\par
\end{samepage}

\section*{Acknowledgments}
Huixi Li is supported by the National Natural Science Foundation
of China (Grant No.~12561001).

\begingroup
\linespread{1.015}\small\raggedright
\setlength{\bibsep}{2pt plus 0.5pt minus 0.35pt}

\endgroup

\end{document}